\documentclass[11pt,reqno]{amsart}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{lmodern}
\usepackage{mathtools,amssymb,amsthm}
\usepackage[mathscr]{eucal}
\usepackage{microtype}
\DeclareMicrotypeSet[expansion]{bodytext}{encoding=T1,family={rm*,sf*}}
\UseMicrotypeSet[expansion]{bodytext}
\usepackage{etoolbox}

\ifdefined\newcounteralias\else
  \usepackage{aliascnt}
\fi
\usepackage[unicode,pdfusetitle,pdflang=en,colorlinks=false,pdfborder={0 0 1},
  linkbordercolor={1 0 0},citebordercolor={0 1 0},urlbordercolor={0 1 1}]{hyperref}
\usepackage{bookmark}
\DeclareMathAlphabet{\IshikiScript}{U}{eus}{m}{n}
\SetMathAlphabet{\IshikiScript}{bold}{U}{eus}{b}{n}
\newcommand*{\Z}{\mathbb{Z}}
\newcommand*{\R}{\mathbb{R}}
\newcommand*{\Nzero}{\Z_{\ge 0}}
\newcommand*{\EmptySet}{\emptyset}
\DeclareMathOperator{\Card}{Card}
\DeclarePairedDelimiter{\abs}{\lvert}{\rvert}
\DeclarePairedDelimiter{\norm}{\lVert}{\rVert}
\DeclarePairedDelimiter{\set}{\lbrace}{\rbrace}
\newcommand*{\yoopenball}[3]{\mathrm{U}(#1,#2;#3)}
\newcommand*{\yoclosedball}[3]{\mathrm{B}(#1,#2;#3)}
\DeclareMathOperator{\diam}{diam}
\DeclareMathOperator{\dist}{dist}
\DeclareMathOperator{\cl}{cl}
\newcommand*{\yotdim}[1]{\dim\nolimits_{\mathrm{T}}(#1)}
\DeclareMathOperator{\Met}{Met}
\DeclareMathOperator{\CPM}{CPM}
\newcommand*{\yocpmbd}[1]{\mathrm{BCPM}(#1)}
\newcommand*{\yometdis}[1]{\mathcal{D}_{#1}}
\newcommand*{\UMet}[2]{\mathrm{UMet}(#1;#2)}
\DeclareMathOperator{\umetdis}{\mathcal{UD}}
\newcommand*{\yopclq}[1]{\mathfrak{P}_{#1}}
\newcommand*{\yocclq}[1]{\mathfrak{C}(#1)}
\newcommand*{\youcclq}[2][R]{\mathfrak{C}^{#1}(#2)}
\newcommand*{\restr}{\mathord{\upharpoonright}}
\newcommand*{\MetricSpace}[2]{(#1,#2)}
\newcommand*{\MetricQuotient}[2]{[#1,#2]}
\newcommand*{\CompactHyperspace}{\IshikiScript{K}}
\newcommand*{\ProbabilityMeasures}{\operatorname{\IshikiScript{P}\!rob}}
\DeclareMathOperator{\supp}{supp}
\newcommand*{\DiracProbability}{\delta}
\newcommand*{\Pushforward}{_{*}}
\newcommand*{\yowassp}[1]{\mathrm{W}_{1}(#1)}
\newcommand*{\yowasdis}[1]{\mathrm{W}_{1}[#1]}

\newcommand*{\AnchorRestriction}{m}
\newcommand*{\AnchorGap}[1]{\yometdis{A}(#1,\AnchorRestriction)}
\newcommand*{\DistToA}{\eta}
\newcommand*{\RestrictionMap}{\operatorname{res}_A}
\newcommand*{\Retraction}{\rho}
\newcommand*{\MetricProperty}{\mathcal P}
\newcommand*{\PropertyFamily}{\mathcal S}
\newcommand*{\IndexSet}{\mathcal I}

\newcommand*{\MetricExt}{E}
\newcommand*{\PseudoExt}{T}
\newcommand*{\MetricPart}{F}
\newcommand*{\InitialExt}{\PseudoExt_0}
\newcommand*{\InitialPart}{\MetricPart_0}
\newcommand*{\DugundjiExt}{S}
\newcommand*{\Cb}{C_{\mathrm b}}
\newcommand*{\CollapseMetric}[1]{h_{#1}}
\newcommand*{\ZeroSymmetric}{\operatorname{Sym}_0}
\newcommand*{\BanakhBessagaExt}{\mathcal R}
\newcommand*{\PartialExt}{\Omega}
\newcommand*{\CollapsedSpace}{X_{/A}}
\newcommand*{\CollapseMap}{\pi_A}
\newcommand*{\QuotientDistance}{\Theta}
\newcommand*{\FactorExt}{\Xi}

\newcommand*{\SupNorm}[1]{\norm{#1}_\infty}
\newcommand*{\CoordSpace}[1]{\ell^\infty(#1)}
\newcommand*{\KuratowskiMap}{J_d}
\newcommand*{\InputCoord}[1]{k_{#1}}
\newcommand*{\CommonEmbedding}{I}
\newcommand*{\InputEmbedding}[1]{\iota_{#1}}
\newcommand*{\EmbeddingDiff}[1]{V_{#1}}
\newcommand*{\ExtendedMap}[1]{\Psi_{#1}}
\newcommand*{\PullbackPseudo}[1]{P_{#1}}
\newcommand*{\AnchorCutoff}[1]{t_{#1}}
\newcommand*{\TruncatedMetric}[1]{s_{#1}}
\newcommand*{\CutoffCoord}[1]{\Lambda_{#1}}
\newcommand*{\ProductEmbedding}[1]{\Phi_{#1}}
\newcommand*{\ConvexHull}{\operatorname{conv}}
\newcommand*{\PreservingExt}{\widehat{\MetricExt}}
\newcommand*{\ImprovedExt}{\MetricExt^+}
\newcommand*{\BoundedRealMetric}{q_{\mathrm b}}

\newcommand*{\FiniteSupportProbabilities}[1]{\ProbabilityMeasures_{\mathrm{fin}}(#1)}
\newcommand*{\SupportProduct}{\Sigma}
\newcommand*{\Couplings}{\Pi}
\newcommand*{\VariationDistance}{d_{\mathrm{TV}}}
\newcommand*{\WhitneyCover}{\mathcal O}
\newcommand*{\NagataCover}[1]{\mathcal V_{#1}}
\newcommand*{\PointMeasure}[1]{\mu_{#1}}
\newcommand*{\SupportBound}{c_\mu}
\newcommand*{\MeasureLip}{L_\mu}
\newcommand*{\GuardBound}{M_\mu}

\newcommand*{\BoundedTransform}{\vartheta}
\newcommand*{\SeparatorMetric}{\omega}
\newcommand*{\TransportExt}{H}
\newcommand*{\GuardExt}{G}
\newcommand*{\NagataExt}{\MetricExt^\sharp}
\newcommand*{\TBLocus}{\mathcal T}
\newcommand*{\TBDistance}{\sigma}
\newcommand*{\TBCutoff}{\tau}
\newcommand*{\BoundedTruncation}[1]{R_{#1}}
\newcommand*{\FourExt}{U}
\newcommand*{\FourPreservingExt}{\MetricExt'}
\newcommand*{\BoundedExt}{\FourExt_{\mathrm b}}
\newcommand*{\BoundedAnchorExt}{\MetricExt_d}
\newcommand*{\LayerMetric}[1]{\xi_{#1}}
\newcommand*{\LayerExt}{\MetricExt_M}
\newcommand*{\LayerTestMetric}{q_\ast}

\newcommand*{\DistanceClass}{\mathcal C}
\newcommand*{\RadialCorrection}[1]{g_{#1}}
\newcommand*{\ProductExt}{\PseudoExt_\times}
\newcommand*{\CandidateExt}{\PseudoExt_\ast}
\newcommand*{\CandidateBound}{M_\ast}

\newcommand*{\UltraCollapse}{\chi}
\newcommand*{\SeparatedExt}{\mathcal E_0}
\newcommand*{\NearestExt}{\mathcal N}
\newcommand*{\GluedExt}{\mathcal E}
\newcommand*{\LocalExt}{\mathcal L}
\newcommand*{\GlueRadius}[1]{r_{#1}}
\newcommand*{\BallTrace}[1]{A_{#1}}
\newcommand*{\MaxExt}{\mathcal M}
\newcommand*{\RangeInf}{\ell_R}
\newcommand*{\ProperAnchor}{d_{\ast}}
\newcommand*{\LocalBallExt}[2]{\LocalExt_{#1,#2}}
\newcommand*{\ProperExt}{\GluedExt_{\mathrm{pr}}}

\newcommand*{\InterpolationGap}{\Delta}
\newcommand*{\LocalGap}[1]{\InterpolationGap_{#1}}
\newcommand*{\RangeBound}[1]{b_R(#1)}
\newcommand*{\Interpolants}{\mathcal H}
\newcommand*{\PieceMetric}[1]{\kappa_{#1}}

\newcommand*{\PointHeight}[1]{\beta_{#1}}
\newcommand*{\PointSup}[1]{\mathcal A_{#1}}
\newcommand*{\NewPointDistance}[1]{\zeta_{#1}}
\newcommand*{\ExteriorBalls}{\mathcal B}
\newcommand*{\ThresholdMap}[1]{\theta_{#1}}
\newcommand*{\ExteriorBall}[1]{B_{#1}}
\newcommand*{\ComparisonMetric}[1]{\Gamma_{#1}}

\newenvironment{useofai}{\medskip\noindent\textbf{Use of AI.}\ }{\par}
\newcommand*{\NamedRef}[2]{\hyperref[#2]{#1~\ref*{#2}}}

\newenvironment{conditions}[1]{%
  \renewcommand{\theenumi}{\textup{(#1\arabic{enumi})}}%
  \begin{enumerate}}{\end{enumerate}}

\NewCommandCopy{\PaperProofStart}{\proof}
\RenewDocumentCommand{\proof}{O{\proofname}}{\PaperProofStart[\normalfont\bfseries #1]}
\theoremstyle{plain}
\newtheorem{theorem}{Theorem}[section]
\ifdefined\newcounteralias
  \newcommand{\sharedtheorem}[2]{\newtheorem{#1}[theorem]{#2}}
\else
  \newcommand{\sharedtheorem}[2]{%
    \newaliascnt{#1}{theorem}%
    \newtheorem{#1}[#1]{#2}%
    \aliascntresetthe{#1}}
\fi
\sharedtheorem{lemma}{Lemma}
\sharedtheorem{proposition}{Proposition}
\sharedtheorem{corollary}{Corollary}
\theoremstyle{definition}
\sharedtheorem{definition}{Definition}
\sharedtheorem{example}{Example}
\sharedtheorem{question}{Question}
\theoremstyle{remark}
\sharedtheorem{remark}{Remark}
\numberwithin{equation}{section}

\newcommand*{\HeadingRoom}[1]{%
  \par
  \ifdim\pagegoal<\maxdimen
    \ifdim\dimexpr\pagegoal-\pagetotal\relax<#1\baselineskip
      \ifdim\pagegoal>\pagetotal
        \newpage
      \else
        \penalty -500\relax
      \fi
    \fi
  \fi}
\pretocmd{\section}{\HeadingRoom{6}}{}{}
\newcommand*{\reserveheadingroom}[1]{\BeforeBeginEnvironment{#1}{\HeadingRoom{3}}}
\forcsvlist{\reserveheadingroom}{theorem,lemma,proposition,corollary,definition,example,question}

\title[Anchored extension operators for metrics]{Anchored Extension Operators for Metrics\protect\\
and Preservation of Metric Properties}
\author{Yoshito Ishiki}
\address{Department of Mathematical Sciences\\
Tokyo Metropolitan University\\
Minami-osawa, Hachioji, Tokyo 192-0397, Japan}
\email{ishiki-yoshito@tmu.ac.jp}
\date{}

\newcommand{\paperkeywords}{metric extension, extension operator, ultrametric, complete metric, proper metric, total boundedness, Nagata dimension}
\keywords{\paperkeywords}
\subjclass[2020]{Primary 54E35; Secondary 54C20, 54D45, 54E50, 51F30}
\hypersetup{pdftitle={Anchored Extension Operators for Metrics and Preservation of Metric Properties},pdfauthor={Yoshito Ishiki},pdfkeywords={\paperkeywords}}
\begin{document}
\raggedbottom
\begin{abstract}
Let $A$ be a nonempty closed subset of a metrizable space $X$. We study operators extending compatible metrics on $A$ to compatible metrics on $X$. We call a prescribed compatible metric $d$ on $X$ an \emph{anchor}. For each anchor $d$ we construct an extension operator that maps $d\restr A^2$ to $d$ and is $2$-Lipschitz for the extended supremum distance. Assume next that $X$ admits a proper compatible metric. An isometric extension operator preserving boundedness, total boundedness, completeness and properness simultaneously exists if and only if $X$ is compact or $A$ is noncompact. A Lipschitz extension operator preserving all four properties and fixing $d$ exists if and only if each of these properties of $\MetricSpace{A}{d\restr A^2}$ passes to $\MetricSpace{X}{d}$. For second countable locally compact Hausdorff spaces, the same compactness criterion answers the author's Question~5.4 on preserving boundedness, completeness and properness, even when $A$ is empty. For arbitrary metrizable spaces, every nonexpansive metric extension operator extends uniquely to an isometric extension operator for continuous pseudometrics. For compatible ultrametrics taking values in any prescribed subset of $[0,\infty)$ containing zero, we construct an operator fixing the anchor and preserving the extended non-Archimedean distance. We characterize when such an operator can preserve completeness or properness and determine the minimum displacement when interpolating ultrametrics on a discrete family of closed sets.
\end{abstract}
\maketitle
\tableofcontents
\clearpage
\part{Extension of ordinary metrics}\label{part:ordinary}
\begin{quote}
\small
\noindent\textbf{Abstract.}
Let $X$ be a metrizable space and let $A$ be a nonempty closed subset of $X$. Fix a compatible metric $d$ on $X$ as an anchor and put $\AnchorRestriction=d\restr A^2$. We construct a metric extension operator $\MetricExt$ satisfying $\MetricExt(\AnchorRestriction)=d$ that is $2$-Lipschitz for the extended supremum distance. We determine when we can preserve completeness and properness with this bound. Assume next that $X$ admits a proper compatible metric. We consider simultaneous preservation of boundedness, total boundedness, completeness and properness. Without prescribing an anchor, an isometric extension operator preserving all four properties exists if and only if $X$ is compact or $A$ is noncompact. Under the same condition we construct a $2$-Lipschitz operator fixing any prescribed proper anchor and preserving all four properties. For an arbitrary anchor $d$, a Lipschitz extension operator fixing $d$ and preserving all four properties exists if and only if every one of these properties that holds for $\MetricSpace{A}{\AnchorRestriction}$ also holds for $\MetricSpace{X}{d}$. On a countable discrete space with two layers we realize every $M\ge1$ as the optimal Lipschitz constant for such an operator. If $\MetricSpace{X}{d}$ is proper and has finite Nagata dimension, we can modify a prescribed operator fixing $d$ to preserve completeness and properness without increasing its Lipschitz constant, while retaining monotonicity and continuity for pointwise convergence whenever present. For a second countable locally compact Hausdorff space $X$ and a closed subset $A$, possibly empty, an isometric extension operator preserving boundedness, completeness and properness exists if and only if $X$ is compact or $A$ is noncompact. This answers the author's Question~5.4.
\par\smallskip
\noindent\textbf{Keywords.} Metric extension, isometric extension operator, complete metric, proper metric, total boundedness, Nagata dimension.\par
\noindent\textbf{2020 Mathematics Subject Classification.} Primary 54E35. Secondary 54C20, 54D45, 54E50, 51F30.\par
\end{quote}
\section{Introduction}
Let
$X$
be a metrizable space and let
$A$
be a closed subset of
$X$.
Can we choose an extension of each compatible metric on
$A$
to
$X$
so that the resulting operator is Lipschitz? If we prescribe a compatible metric
$d$
on
$X$,
can we require the extension of
$d\restr A^2$
to be
$d$
itself?

For a metrizable space
$Y$,
we call a finite-valued metric inducing the topology of
$Y$
a \emph{compatible metric}.
We denote the set of all such metrics by
$\Met(Y)$.
For
$q,r\in\Met(Y)$,
we define the \emph{extended supremum distance} by
\[
 \yometdis{Y}(q,r)=\sup_{u,v\in Y}\abs{q(u,v)-r(u,v)}\in[0,\infty].
\]
This distance can be infinite for unbounded metrics.
We denote the unique metric on the empty space by
$0_\EmptySet$
and take the supremum over the empty set in this formula to be
$0$.

A \emph{metric extension operator} is a map
$\MetricExt\colon\Met(A)\to\Met(X)$
such that
$\MetricExt(q)\restr A^2=q$
for every
$q\in\Met(A)$.
We call a prescribed metric
$d\in\Met(X)$
an \emph{anchor} and put
$\AnchorRestriction=d\restr A^2$.
We say that
$\MetricExt$
\emph{fixes the anchor}
$d$
if
$\MetricExt(\AnchorRestriction)=d$.
We seek a finite constant
$L\ge1$
and an operator such that for all
$q,r\in\Met(A)$
we have
\begin{equation}\label{eq:operator-bound}
 \yometdis{X}(\MetricExt(q),\MetricExt(r))\le L \yometdis{A}(q,r).
\end{equation}
If \eqref{eq:operator-bound} holds with
$L=1$,
we say that
$\MetricExt$
is \emph{nonexpansive}.
A metric extension operator is nonexpansive if and only if it is an isometric embedding of
$\MetricSpace{\Met(A)}{\yometdis{A}}$
into
$\MetricSpace{\Met(X)}{\yometdis{X}}$
(see the proof of \NamedRef{Proposition}{prop:unique-pseudometric-extension}).

Hausdorff proved that every compatible metric on a closed subspace of a metrizable space extends to a compatible metric on the whole space (see \cite[Theorem~I, p.~353]{HausdorffMetricExtension1930}).
Bessaga studied linear extension operators for pseudometrics (\NamedRef{Theorem}{lit:bessaga}).
Banakh and Bessaga constructed a linear operator extending pseudometrics on uniform spaces (\NamedRef{Theorem}{lit:banakh-bessaga}).
Tymchatyn and Zarichnyi considered simultaneous extension of partial pseudometrics on varying closed subsets of a compact metrizable space (\NamedRef{Theorem}{lit:partial}).
Banakh also constructed a regular linear operator taking compatible metrics on a closed subset with at least two points to compatible metrics on the ambient space (\NamedRef{Theorem}{lit:banakh}).
For preservation of total boundedness his theorem assumes in addition that the ambient space is separable and the complement of the closed subset has finite covering dimension.
Koshino studied the topology of the space of bounded compatible metrics under uniform convergence (see \cite{KoshinoMetricTopologies}).
The author constructed an operator preserving the extended supremum distance for closed subspaces of arbitrary metrizable spaces (\NamedRef{Theorem}{lit:isometric-extensor}).
In the present paper we estimate the constant in \eqref{eq:operator-bound} under the requirement that the operator fix the anchor
$d$.

\begin{theorem}\label{thm:anchored-two}
Let
$X$
be a metrizable space,
let
$A$
be a nonempty closed subset of
$X$,
and let
$d\in\Met(X)$.
Then there exists a metric extension operator
$\MetricExt\colon\Met(A)\to\Met(X)$
fixing
$d$
and satisfying,
for all
$q,r\in\Met(A)$,
\[
 \yometdis{X}(\MetricExt(q),\MetricExt(r))\le 2\yometdis{A}(q,r).
\]
\end{theorem}

In the proof of \NamedRef{Theorem}{lem:anchored-pseudometrics},
for each
$q\in\Met(A)$
with
$\AnchorGap{q}<\infty$
we embed
$\MetricSpace{A}{q}$
isometrically into
$\CoordSpace{A}$.
Composing these embeddings with a single isometric embedding
$\CoordSpace{A}\to\CoordSpace{X}$,
we obtain maps
$\InputEmbedding{q}$.
We apply a Dugundji operator to extend the difference
$\InputEmbedding{q}-\InputEmbedding{\AnchorRestriction}$
to
$X$.
In Section~\ref{subsec:proof-anchored-two} we adjoin a coordinate defined by a truncated metric to obtain a topological embedding
$\ProductEmbedding{q}$
of
$X$.
For any two such metrics
$q,r$,
the uniform distance between
$\ProductEmbedding{q}$
and
$\ProductEmbedding{r}$
equals
$\yometdis{A}(q,r)$.
The factor
$2$
arises because both endpoints move when we compare the distances between their images.

Let
$\MetricProperty$
be a property of metric spaces.
We say that
$\MetricExt$
\emph{preserves}
$\MetricProperty$
if for every
$q\in\Met(A)$
such that
$\MetricSpace{A}{q}$
has
$\MetricProperty$,
the space
$\MetricSpace{X}{\MetricExt(q)}$
has
$\MetricProperty$.
A metric is \emph{proper} if every closed ball is compact.
Boundedness,
total boundedness,
completeness and properness pass to closed subspaces.
For an operator to fix
$d$
and preserve
$\MetricProperty$,
it is necessary that whenever
$\MetricSpace{A}{\AnchorRestriction}$
has
$\MetricProperty$,
the space
$\MetricSpace{X}{d}$
have
$\MetricProperty$
as well.

\begin{theorem}\label{thm:general-preservation}
Let
$X$
be a metrizable space and let
$A$
be a nonempty closed subset of
$X$.
Take
$d\in\Met(X)$
and put
$\AnchorRestriction=d\restr A^2$.
Consider the following three cases.
\begin{conditions}{P}
\item\label{item:complete} Let
$\PropertyFamily=\set{\text{completeness}}$
and assume that
$X$
is completely metrizable.
\item\label{item:proper} Let
$\PropertyFamily=\set{\text{properness}}$
and assume that
$X$
admits a proper compatible metric.
\item\label{item:joint} Let
$\PropertyFamily=\set{\text{completeness},\text{properness}}$
and assume that
$X$
admits a proper compatible metric.
\end{conditions}
In each case there exists a metric extension operator
$\MetricExt\colon\Met(A)\to\Met(X)$
fixing
$d$,
preserving every property in
$\PropertyFamily$
and satisfying,
for all
$q,r\in\Met(A)$,
\[
 \yometdis{X}(\MetricExt(q),\MetricExt(r))\le 2\yometdis{A}(q,r)
\]
if and only if for every
$\MetricProperty\in\PropertyFamily$
the following implication holds.
If
$\MetricSpace{A}{\AnchorRestriction}$
has
$\MetricProperty$,
then
$\MetricSpace{X}{d}$
has
$\MetricProperty$.
\end{theorem}

On
$\Met(A)$
we define an equivalence relation
$\sim$
by
$q\sim r\iff\yometdis{A}(q,r)<\infty$.
Properness is constant on each equivalence class,
whereas completeness need not be (see \NamedRef{Corollary}{cor:proper-component} and \NamedRef{Example}{ex:finite-distance-completeness}).
In Section~\ref{subsec:proof-general-preservation},
for a complete input
$q\ne\AnchorRestriction$
in the class of
$\AnchorRestriction$,
we bound the output metric from below by a complete extension of
$q$
truncated at a positive height.
To preserve properness we choose an anchor for each class containing a proper metric.
In the class of
$\AnchorRestriction$
we use
$d$.
In each other such class we choose a proper extension of a representative.

In case \ref{item:joint},
assume that the criterion of \NamedRef{Theorem}{thm:general-preservation} holds for completeness and properness.
If a metric extension operator fixing
$d$
satisfies \eqref{eq:operator-bound} for some
$L\ge1$,
then we can choose one that also preserves completeness and properness with the same bound
$L$
(see \NamedRef{Corollary}{cor:transfer}).

Boundedness and properness cannot always be preserved simultaneously.
For example,
let
$X=\R$
and
$A=[0,1]$.
Every compatible metric on
$A$
is bounded and proper,
whereas
$X$
admits no bounded proper compatible metric.
When
$X$
admits a proper compatible metric,
the next theorem shows that simultaneous preservation fails precisely when
$A$
is compact and
$X$
is noncompact.

\begin{theorem}\label{thm:all-four}
Let
$\MetricSpace{X}{d}$
be a proper metric space and let
$A$
be a nonempty closed subset of
$X$.
Then the following conditions are equivalent.
\begin{conditions}{F}
\item\label{item:criterion} Either
$X$
is compact or
$A$
is noncompact.
\item\label{item:unanchored} There exists a metric extension operator
$\MetricPart\colon\Met(A)\to\Met(X)$
preserving boundedness,
total boundedness,
completeness and properness simultaneously and satisfying,
for all
$q,r\in\Met(A)$,
\[
 \yometdis{X}(\MetricPart(q),\MetricPart(r))=\yometdis{A}(q,r).
\]
\item\label{item:anchored} There exists a metric extension operator
$\MetricExt\colon\Met(A)\to\Met(X)$
fixing
$d$,
preserving all four properties and satisfying,
for all
$q,r\in\Met(A)$,
\[
 \yometdis{X}(\MetricExt(q),\MetricExt(r))\le 2\yometdis{A}(q,r).
\]
\item\label{item:existence} There exists a metric extension operator preserving boundedness and properness.
\end{conditions}
\end{theorem}

In \ref{item:unanchored} we do not prescribe an anchor for
$\MetricPart$.
In \ref{item:anchored} we require
$\MetricExt(d\restr A^2)=d$.
We construct the operators
$\MetricPart$
and
$\MetricExt$
in Section~\ref{subsec:proof-all-four}.
For each
$x\in X$
we choose a finitely supported probability measure
$\PointMeasure{x}$
on
$A$
such that every point
$b$
of its support satisfies
$d(x,b)\le 2\dist_d(x,A)$
(see \NamedRef{Lemma}{lem:local-probabilities}).
If the metric on
$A$
is complete,
then for any Cauchy sequence of finitely supported probability measures in the transport distance there is a single compact set meeting all their supports (\NamedRef{Lemma}{lem:compact-roots}).
We need no uniform bound on the cardinalities of the supports.
Since the extended supremum distance between a bounded and an unbounded metric is infinite,
we may use different extension formulas for these two cases.
We use finite Nagata dimension in \NamedRef{Theorem}{thm:calibrated-upgrade} to retain monotonicity and continuity for pointwise convergence when the original operator has these properties.

Now let
$X$
admit a proper compatible metric and prescribe an arbitrary compatible metric
$d$
as anchor.
The existence of an operator preserving the four properties and fixing
$d$
depends on which properties of
$\MetricSpace{A}{\AnchorRestriction}$
are shared by
$\MetricSpace{X}{d}$.

\begin{theorem}\label{thm:all-anchors}
Let
$X$
admit a proper compatible metric and let
$A$
be a nonempty closed subset of
$X$.
Take
$d\in\Met(X)$
and put
$\AnchorRestriction=d\restr A^2$.
Then the following conditions are equivalent.
\begin{conditions}{A}
\item\label{item:anchor-implications} For each of boundedness,
total boundedness,
completeness and properness,
if
$\MetricSpace{A}{\AnchorRestriction}$
has the property,
then
$\MetricSpace{X}{d}$
has it as well.
\item\label{item:anchor-finite-bound} There exist a constant
$1\le L<\infty$
and a metric extension operator
$\MetricExt\colon\Met(A)\to\Met(X)$
fixing
$d$,
preserving all four properties and satisfying,
for all
$q,r\in\Met(A)$,
\[
 \yometdis{X}(\MetricExt(q),\MetricExt(r))\le L\yometdis{A}(q,r).
\]
\end{conditions}
\end{theorem}

Under \ref{item:anchor-implications},
if
$\AnchorRestriction$
is unbounded or
$d$
is totally bounded,
then in \ref{item:anchor-finite-bound} we may take
$L=2$
(see \NamedRef{Corollary}{cor:anchor-two-cases}).
When
$\AnchorRestriction$
and
$d$
are bounded but neither is totally bounded,
in Section~\ref{subsec:proof-all-anchors} we use the diameter
$\diam_d(X)$
with respect to
$d$
and the extended supremum distance from
$\AnchorRestriction$
to the set of totally bounded continuous pseudometrics to determine a bound
$L$
(see \eqref{eq:bounded-anchor-cutoffs}).
In this case any
$M\ge1$
can occur as the smallest possible
$L$
on a countable discrete space consisting of two layers (\NamedRef{Example}{ex:bounded-lower-bound}).
In \NamedRef{Question}{qu:anchor-isometry} we ask whether every anchor can be fixed by an isometric extension operator if we impose no preservation conditions.

On a topological space
$Y$,
a \emph{continuous pseudometric} is a finite-valued pseudometric continuous on
$Y^2$.
We denote the set of all such pseudometrics by
$\CPM(Y)$
and for
$p,r\in\CPM(Y)$
put
$\yometdis{Y}(p,r)=\sup_{u,v\in Y}\abs{p(u,v)-r(u,v)}$.
In Section~\ref{subsec:proof-four-consequences} we strengthen conditions \ref{item:unanchored} and \ref{item:anchored} of \NamedRef{Theorem}{thm:all-four} as follows.
\begin{proposition}\label{prop:four-pseudometrics}
Let
$\MetricSpace{X}{d}$
be a proper metric space and let
$A$
be a nonempty closed subset of
$X$.
If
$X$
is compact or
$A$
is noncompact,
then there exists a map
$\FourExt\colon\CPM(A)\to\CPM(X)$
extending each input and satisfying,
for all
$p,r\in\CPM(A)$,
\[
 \yometdis{X}(\FourExt(p),\FourExt(r))=\yometdis{A}(p,r).
\]
Its restriction to
$\Met(A)$
is a metric extension operator preserving all four properties simultaneously.
\end{proposition}
By \NamedRef{Lemma}{lem:metric-image} and \NamedRef{Proposition}{prop:image-closed},
the image of the compatible metrics under
$\FourExt$
is precisely
$\FourExt(\CPM(A))\cap\Met(X)$.
This image is closed in
$\MetricSpace{\Met(X)}{\yometdis{X}}$.

\begin{corollary}\label{cor:four-transfer}
Let
$\MetricSpace{X}{d}$
be a proper metric space and let
$A$
be a nonempty closed subset of
$X$.
Assume that
$X$
is compact or
$A$
is noncompact.
Let
$1\le L<\infty$.
If a metric extension operator
$\MetricExt\colon\Met(A)\to\Met(X)$
fixes
$d$
and satisfies,
for all
$q,r\in\Met(A)$,
\[
 \yometdis{X}(\MetricExt(q),\MetricExt(r))\le L\yometdis{A}(q,r),
\]
then there exists a metric extension operator
$\FourPreservingExt\colon\Met(A)\to\Met(X)$
fixing
$d$,
preserving all four properties and satisfying,
for all
$q,r\in\Met(A)$,
\[
 \yometdis{X}(\FourPreservingExt(q),\FourPreservingExt(r))\le L\yometdis{A}(q,r).
\]
\end{corollary}

\medskip\noindent\textbf{Question (Ishiki \cite[Question~5.4, p.~33]{IshikiIsometricExtensor}).}
Let
$X$
be a second countable locally compact Hausdorff space and let
$A$
be a closed subset of
$X$.
Can we choose an isometric extension operator
$\MetricPart\colon\Met(A)\to\Met(X)$
as in \cite[Theorem~1.1]{IshikiIsometricExtensor} that preserves properness as well as boundedness and completeness?

Question~5.4 prescribes no anchor and allows
$A=\EmptySet$.
The operator must also extend isometrically to continuous pseudometrics and have the image properties in \cite[Theorem~1.1,
Proposition~4.9]{IshikiIsometricExtensor}.
We state all these requirements in \ref{item:q54-pseudometrics} of \NamedRef{Corollary}{cor:question-5-4}.

\begin{corollary}[Answer to Question~5.4]\label{cor:question-5-4}
Let
$X$
be a second countable locally compact Hausdorff space and let
$A$
be a closed subset of
$X$.
Then the following conditions are equivalent.
\begin{conditions}{C}
\item\label{item:q54-compactness} Either
$X$
is compact or
$A$
is noncompact.
\item\label{item:q54-metrics} There exists a metric extension operator
$\MetricPart\colon\Met(A)\to\Met(X)$
preserving boundedness,
completeness and properness and satisfying,
for all
$q,r\in\Met(A)$,
\[
 \yometdis{X}(\MetricPart(q),\MetricPart(r))\le\yometdis{A}(q,r).
\]
\item\label{item:q54-pseudometrics} There exists a map
$\PseudoExt\colon\CPM(A)\to\CPM(X)$
extending each input and satisfying,
for all
$p,r\in\CPM(A)$,
\[
 \yometdis{X}(\PseudoExt(p),\PseudoExt(r))=\yometdis{A}(p,r).
\]
The restriction
$\MetricPart=\PseudoExt\restr\Met(A)$
to compatible metrics satisfies \ref{item:q54-metrics}.
Moreover,
$\MetricPart(\Met(A))=\PseudoExt(\CPM(A))\cap\Met(X)$.
The image
$\MetricPart(\Met(A))$
is closed in
$\MetricSpace{\Met(X)}{\yometdis{X}}$.
\end{conditions}
\end{corollary}
By \NamedRef{Proposition}{prop:unique-pseudometric-extension},
each
$\MetricPart$
as in \ref{item:q54-metrics} extends uniquely to an isometric extension operator
$\PseudoExt$
on
$\CPM(A)$.
The image assertions in \ref{item:q54-pseudometrics} follow from \NamedRef{Lemma}{lem:metric-image} and \NamedRef{Proposition}{prop:image-closed}.

The space
$X$
is metrizable and has a countable cover by relatively compact open sets.
Hence it admits a proper compatible metric (\NamedRef{Theorem}{lit:proper}).
If
$A\ne\EmptySet$
and \ref{item:q54-compactness} holds,
then by condition \ref{item:unanchored} of \NamedRef{Theorem}{thm:all-four} we can choose
$\MetricPart$
to preserve total boundedness as well.
In Section~\ref{subsec:proof-question} we present \hyperlink{proof:q54}{a direct proof of Corollary~\ref*{cor:question-5-4}} by correcting distances from a base point.

In \NamedRef{Corollary}{cor:perturbations} a single operator from \NamedRef{Theorem}{thm:anchored-two} extends all perturbations of
$\AnchorRestriction$
simultaneously with a bound on the displacement from the anchor
$d$.
We compare this conclusion with the author's interpolation theorem for a single perturbation (\NamedRef{Theorem}{lit:metric-interpolation}).

\medskip\noindent\textbf{Organization.}
Section~\ref{sec:preparation} treats the extension of continuous pseudometrics.
In Section~\ref{sec:anchored} we construct an operator fixing the anchor.
We estimate transport costs for finitely supported probability measures in Section~\ref{sec:probabilities} and use these estimates in Section~\ref{sec:auxiliary} to construct an operator preserving completeness and properness and another for bounded inputs.
Combining the two constructions in Section~\ref{sec:assembly} yields the criteria for simultaneous preservation.
In Section~\ref{sec:radial} we answer Question~5.4 by modifying an isometric extension using distances from a base point.
Part~II opens in Section~\ref{sec:ultra-introduction} with the analogues of \NamedRef{Theorems}{thm:anchored-two} and \ref{thm:general-preservation} for ultrametrics.

\medskip\noindent\textbf{Conventions and notation.}
We include
$0$
among the natural numbers and index sequences by
$\Nzero$.
All metrics are finite-valued and compatible with the specified topology unless otherwise stated.
The extended supremum distance
$\yometdis{Y}$
may be infinite.
For an ambient metric
$d$
and a nonempty closed subset
$A$
we write
$\AnchorRestriction=d\restr A^2$
and
$\DistToA(x)=\dist_d(x,A)$.
We denote the open and closed balls with center
$x$
and radius
$r$
by
$\yoopenball{x}{r}{d}$
and
$\yoclosedball{x}{r}{d}$,
respectively.
We write
$\DiracProbability_a$
for the Dirac probability measure at
$a$.
A pseudometric is \emph{totally bounded} if it admits a finite net of every positive radius.
We do not require it to separate points.

\begin{useofai}
The author used OpenAI Codex to search the literature,
develop the construction fixing the anchor and the correction by distances from a base point,
examine the proofs concerning extension to continuous pseudometrics and preservation of metric properties,
revise the Japanese manuscript,
prepare the English text and typeset the paper in \LaTeX{}.
The mathematical arguments await verification by the author.
\end{useofai}
\section{Extension of compatible metrics and continuous pseudometrics}\label{sec:preparation}
To construct an extension fixing an anchor,
we shall first extend the input to a continuous pseudometric.
Taking the maximum with a truncated metric will then recover the topology of the ambient space.
We also extend nonexpansive operators on compatible metrics to all continuous pseudometrics and discuss positive linear operators and extensions by means of metric quotients.

\subsection{Operations on pseudometrics and extension of compatible metrics}\label{subsec:pseudo-operations}
We recall the extension and isometry conditions.
\begin{definition}\label{def:extensor}
Let
$A$
be a closed subset of a metrizable space
$X$.
A map
$\MetricExt\colon\Met(A)\to\Met(X)$
is a \emph{metric extension operator} if for each
$q\in\Met(A)$
we have
$\MetricExt(q)\restr A^2=q$.
We call a prescribed
$d\in\Met(X)$
an \emph{anchor} and put
$\AnchorRestriction=d\restr A^2$.
We say that
$\MetricExt$
\emph{fixes the anchor}
$d$
if
$\MetricExt(\AnchorRestriction)=d$.
We call
$\MetricExt$
an \emph{isometric extension operator} for metrics if for all
$q,r\in\Met(A)$
we have
$\yometdis{X}(\MetricExt(q),\MetricExt(r))=\yometdis{A}(q,r)$.
An \emph{isometric extension operator} for continuous pseudometrics is an isometric embedding
$\PseudoExt\colon\MetricSpace{\CPM(A)}{\yometdis{A}}\to\MetricSpace{\CPM(X)}{\yometdis{X}}$
extending each input.
\end{definition}
Fixing
$d$
is equivalent to
$d\in\MetricExt(\Met(A))$
(see the proof of \NamedRef{Proposition}{prop:image-closed}).

\begin{lemma}\label{lem:maximum}
Let
$Y$
be a topological space and let
$p_1,p_2\in\CPM(Y)$.
Then the pointwise maximum
$\max\set{p_1,p_2}$
belongs to
$\CPM(Y)$.
\end{lemma}
\begin{proof}
Put
$p_\vee=\max\set{p_1,p_2}$.
For each
$i\in\set{1,2}$
and all
$x,y,z\in Y$
we have
\[
 p_i(x,z)\leq p_i(x,y)+p_i(y,z)\leq p_\vee(x,y)+p_\vee(y,z).
\]
Taking the maximum on the left yields the triangle inequality for
$p_\vee$.
Taking the maximum also preserves symmetry,
vanishing on the diagonal and continuity.
\end{proof}

\begin{theorem}[{Compatibility, Ishiki \cite[Lemma~2.5]{IshikiBaire}}]\label{lit:compatible}
Let
$r$
be a compatible metric on a space
$Y$
and let
$p$
be a pseudometric continuous on
$Y^2$.
If the identity map
$\MetricSpace{Y}{p}\to\MetricSpace{Y}{r}$
is uniformly continuous,
then
$p$
is a compatible metric on
$Y$.
\end{theorem}

\begin{lemma}\label{lem:domination}
Let
$\MetricSpace{Y}{r}$
be a metric space and let
$p\in\CPM(Y)$.
If
$r\le p$,
then
$p$
is a metric inducing the same topology as
$r$.
\end{lemma}
\begin{proof}
Since
$r\le p$,
the identity map
$\MetricSpace{Y}{p}\to\MetricSpace{Y}{r}$
is
$1$-Lipschitz.
Thus \NamedRef{Theorem}{lit:compatible} applies.
\end{proof}

\begin{corollary}\label{cor:domination-preserves}
Let
$\MetricSpace{Y}{r}$
be a metric space and let
$p$
be a continuous pseudometric satisfying
$r\le p$.
Let
$\MetricProperty$
be either completeness or properness.
If
$\MetricSpace{Y}{r}$
has
$\MetricProperty$,
then
$\MetricSpace{Y}{p}$
has
$\MetricProperty$.
\end{corollary}
\begin{proof}
By \NamedRef{Lemma}{lem:domination},
the metrics
$p$
and
$r$
induce the same topology.
Assume that
$r$
is complete and let
$\set{y_n}_{n\in\Nzero}$
be a Cauchy sequence with respect to
$p$.
Since
$r\le p$,
the sequence
$\set{y_n}_{n\in\Nzero}$
is also Cauchy with respect to
$r$.
Thus for some
$y\in Y$
we have
$r(y_n,y)\to0$.
The equality of the topologies implies
$p(y_n,y)\to0$.
If
$r$
is proper,
then for each
$y\in Y$
and
$t\ge0$
the ball
$\yoclosedball{y}{t}{p}$
is compact as a closed subset of the compact ball
$\yoclosedball{y}{t}{r}$.
\end{proof}

\begin{lemma}\label{lem:max-estimate}
For all real numbers
$s_1,s_2,t_1,t_2$
we have
\[
 \abs{\max\set{s_1,s_2}-\max\set{t_1,t_2}}
 \le\max\set{\abs{s_1-t_1},\abs{s_2-t_2}}.
\]
\end{lemma}
\begin{proof}
Put
$\varepsilon=\max_{i=1,2}\abs{s_i-t_i}$.
For each
$i\in\set{1,2}$
we have
$s_i\le t_i+\varepsilon$,
and hence
$\max_i s_i\le\max_i t_i+\varepsilon$.
Interchanging the two pairs yields the opposite estimate.
\end{proof}

For continuous pseudometrics on a metrizable space
$Y$
we again put
$p\sim s\iff\yometdis{Y}(p,s)<\infty$.
We denote the class of
$p$
by
$\yopclq{p}=\set{s\in\CPM(Y)\mid\yometdis{Y}(p,s)<\infty}$.
The class of a compatible metric
$q$
in
$\Met(Y)$
is
$\yocclq{q}=\yopclq{q}\cap\Met(Y)$.

\begin{lemma}\label{lem:finite-distance}
Let
$Y$
be a metrizable space and let
$q,r\in\Met(Y)$.
If
$\yometdis{Y}(q,r)<\infty$,
then
$\MetricSpace{Y}{q}$
and
$\MetricSpace{Y}{r}$
have the same bounded subsets.
\end{lemma}
\begin{proof}
Put
$c=\yometdis{Y}(q,r)$.
Since
$q\le r+c$,
for every nonempty
$D\subseteq Y$
we have
$\diam_q(D)\le\diam_r(D)+c$.
Interchange
$q,r$
to obtain the converse.
\end{proof}

\begin{corollary}\label{cor:proper-component}
Let
$Y$
be a metrizable space and let
$q,r\in\Met(Y)$.
If
$\yometdis{Y}(q,r)<\infty$,
then
$\MetricSpace{Y}{q}$
is proper if and only if
$\MetricSpace{Y}{r}$
is proper.
\end{corollary}
\begin{proof}
A metric space is proper if and only if every closed bounded subset is compact.
The metrics induce the same topology and by \NamedRef{Lemma}{lem:finite-distance} they have the same bounded subsets.
\end{proof}

We use Dugundji's extension of functions with values in a Banach space and the author's isometric extension of continuous pseudometrics.

\begin{theorem}[{Dugundji \cite[{Section~4.3, Theorem~5.1 and the paragraph following it, pp.~359--360}]{DugundjiTietze}}]\label{lit:dugundji}\label{lem:dugundji}
Let
$A$
be a nonempty closed subset of a metrizable space
$X$
and let
$B$
be a Banach space.
Equip the spaces
$\Cb(A,B)$
and
$\Cb(X,B)$
of bounded continuous functions with the supremum norm.
Then there is a linear extension operator
$\DugundjiExt\colon\Cb(A,B)\to\Cb(X,B)$
of norm at most
$1$
such that for every
$f$
in its domain we have
$\DugundjiExt(f)\restr A=f$
and
$\DugundjiExt(f)(X)\subseteq\ConvexHull(f(A))$.
\end{theorem}

\begin{theorem}[{Isometric extension of metrics, Ishiki \cite[Theorem~1.1, Proposition~4.9]{IshikiIsometricExtensor}}]\label{lit:isometric-extensor}
Let
$X$
be a metrizable space and let
$A$
be a nonempty closed subset of
$X$.
Then there exists an isometric embedding
$\InitialExt\colon\CPM(A)\to\CPM(X)$
extending each input.
Its restriction
$\InitialPart=\InitialExt\restr \Met(A)$
is a metric extension operator preserving boundedness.
The image of
$\InitialPart$
equals
$\InitialExt(\CPM(A))\cap\Met(X)$
and is closed in
$\MetricSpace{\Met(X)}{\yometdis{X}}$.
If
$X$
is completely metrizable,
then by taking the auxiliary metrics on
$X$
and
$A$
to be complete we can arrange that the same operator
$\InitialPart$
preserves completeness as well.
\end{theorem}

\begin{lemma}\label{lem:isometric-input}
Let
$A$
be a closed subset of a metrizable space
$X$.
Then there exists an isometric extension operator
$\InitialExt\colon\CPM(A)\to\CPM(X)$
taking compatible metrics to compatible metrics and bounded compatible metrics to bounded compatible metrics.
If
$X$
is completely metrizable,
then we can choose
$\InitialExt$
to take complete compatible metrics to complete compatible metrics.
\end{lemma}
\begin{proof}
If
$A\ne\EmptySet$,
apply \NamedRef{Theorem}{lit:isometric-extensor}.
In Section~\ref{subsec:local-measures} we supply \hyperlink{proof:initial-completeness}{the details of the proof} that the operator preserves completeness.

If
$A=\EmptySet$,
then
$\Met(A)=\CPM(A)=\set{0_\EmptySet}$.
On
$X$
take a compatible metric
$e$.
If
$X$
is completely metrizable,
take
$e$
to be complete.
Put
$\InitialExt(0_\EmptySet)=\min\set{1,e}$.
This metric is bounded and induces the same topology as
$e$.
Its Cauchy sequences coincide with those for
$e$.
\end{proof}

The case
$u=\DistToA$
of the following construction is due to Hausdorff (see \cite[p.~354, Eq.~(0)]{HausdorffMetricExtension1930}).

\begin{lemma}\label{lem:collapse}
Let
$\MetricSpace{X}{d}$
be a metric space and let
$u\colon X\to[0,\infty)$
be a
$1$-Lipschitz
function.
For
$x,y\in X$
put
\[
 \CollapseMetric{u}(x,y)=\min\set{d(x,y),u(x)+u(y)}.
\]
Then
$\CollapseMetric{u}$
is a continuous pseudometric such that for all
$x,y\in X$
we have
$\abs{u(x)-u(y)}\le \CollapseMetric{u}(x,y)\le d(x,y)$.
In particular,
for a nonempty closed set
$A\subseteq X$
put
$\DistToA(x)=\dist_d(x,A)$.
Then for each
$a\in A$
and
$x\in X$
we have
$\CollapseMetric{\DistToA}(a,x)=\DistToA(x)$.
\end{lemma}
\begin{proof}
To prove the triangle inequality,
take
$x,y,z\in X$.
The sum
$\CollapseMetric{u}(x,y)+\CollapseMetric{u}(y,z)$
is the minimum of the four numbers
\[
 \begin{gathered}
 d(x,y)+d(y,z),\qquad u(x)+2u(y)+u(z),\\
 d(x,y)+u(y)+u(z),\qquad u(x)+u(y)+d(y,z)
 \end{gathered}.
\]
The first sum is at least
$d(x,z)$.
Since
$u(y)\ge0$,
$u(x)\le d(x,y)+u(y)$
and
$u(z)\le u(y)+d(y,z)$,
each of the other three sums is at least
$u(x)+u(z)$.
Thus the minimum is at least
$\CollapseMetric{u}(x,z)$.
Symmetry,
vanishing on the diagonal and continuity follow from the definition.
Since
$u$
is nonnegative and nonexpansive,
we obtain
$\abs{u(x)-u(y)}\le \CollapseMetric{u}(x,y)$.
The relations
$\DistToA(a)=0$
and
$\DistToA(x)\le d(a,x)$
imply
$\CollapseMetric{\DistToA}(a,x)=\DistToA(x)$.
\end{proof}

\begin{lemma}\label{lem:truncation}
Let
$p$
be a pseudometric on a set
$Y$.
Then for every
$s\ge0$
the function
$\min\set{s,p}$
is a pseudometric.
If
$s>0$,
then
$p$
and
$\min\set{s,p}$
induce the same uniformity.
\end{lemma}
\begin{proof}
For all
$v,w\ge0$
we have
$\min\set{s,v+w}\le\min\set{s,v}+\min\set{s,w}$,
so truncation preserves the triangle inequality.
If
$0<\varepsilon<s$,
then
$\min\set{s,p(x,y)}<\varepsilon$
is equivalent to
$p(x,y)<\varepsilon$.
Thus the open balls and the Cauchy conditions agree at sufficiently small scales.
\end{proof}

\subsection{Extensions to continuous pseudometrics and metric quotients}\label{subsec:continuation}
Before constructing an extension operator we establish two facts about the image of the compatible metrics.

\begin{lemma}\label{lem:metric-image}
Let
$A$
be a closed subset of a metrizable space
$X$.
If
$\PseudoExt\colon\CPM(A)\to\CPM(X)$
extends each input and maps
$\Met(A)$
into
$\Met(X)$,
then
\begin{equation}\label{eq:metric-image}
 \PseudoExt(\Met(A))=\PseudoExt(\CPM(A))\cap\Met(X).
\end{equation}
\end{lemma}
\begin{proof}
If
$q\in\Met(A)$,
then
$\PseudoExt(q)$
lies in
$\PseudoExt(\CPM(A))\cap\Met(X)$
by assumption.
Conversely,
take
$r=\PseudoExt(q)$
in this intersection.
Since
$q=r\restr A^2$
is the restriction of the compatible metric
$r$,
we have
$q\in\Met(A)$.
Thus
$r$
belongs to
$\PseudoExt(\Met(A))$.
\end{proof}

\begin{proposition}\label{prop:image-closed}
Let
$A$
be a closed subset of a metrizable space
$X$.
If a metric extension operator
$\MetricExt\colon\MetricSpace{\Met(A)}{\yometdis{A}}\to\MetricSpace{\Met(X)}{\yometdis{X}}$
is continuous,
then
$\MetricExt(\Met(A))$
is closed in
$\MetricSpace{\Met(X)}{\yometdis{X}}$.
\end{proposition}
\begin{proof}
Define the restriction map
$\RestrictionMap\colon\Met(X)\to\Met(A)$
by
$\RestrictionMap(r)=r\restr A^2$.
For any metric extension operator
$\MetricExt$
we have
\[
 \MetricExt(\Met(A))=\set{r\in\Met(X)\mid\MetricExt(\RestrictionMap(r))=r}.
\]
Indeed,
if
$r=\MetricExt(q)$,
then
$\RestrictionMap(r)=q$.
Conversely,
if
$\MetricExt(\RestrictionMap(r))=r$,
then
$r$
belongs to the image of
$\MetricExt$.
In particular,
for every anchor
$d$
we have
$d\in\MetricExt(\Met(A))$
if and only if
$\MetricExt(d\restr A^2)=d$.

For
$r,s\in\Met(X)$
we have
$\yometdis{A}(\RestrictionMap(r),\RestrictionMap(s))\le\yometdis{X}(r,s)$,
so
$\RestrictionMap$
is continuous.
By assumption
$\MetricExt\circ\RestrictionMap$
is also continuous.
Hence
$\MetricExt(\Met(A))$
is closed as the fixed point set of a continuous self-map of the Hausdorff space
$\MetricSpace{\Met(X)}{\yometdis{X}}$.
\end{proof}
We can extend a nonexpansive metric extension operator to the entire space of continuous pseudometrics.

\begin{theorem}[{Spaces of continuous pseudometrics, Ishiki \cite[Theorem~1.3, Lemma~2.4]{IshikiBaire}}]\label{lit:completion}
Let
$Y$
be a metrizable space.
Then
$\MetricSpace{\CPM(Y)}{\yometdis{Y}}$
is the completion of
$\MetricSpace{\Met(Y)}{\yometdis{Y}}$.
Namely,
$\CPM(Y)$
is complete and
$\cl_{\CPM(Y)}(\Met(Y))=\CPM(Y)$.
\end{theorem}

\begin{proposition}\label{prop:unique-pseudometric-extension}
Let
$X$
be a metrizable space and let
$A$
be a closed subset of
$X$.
If a metric extension operator
$\MetricPart\colon\Met(A)\to\Met(X)$
is nonexpansive with respect to
$\yometdis{A},\yometdis{X}$,
then
$\MetricPart$
extends uniquely to an isometric extension operator
$\PseudoExt\colon\CPM(A)\to\CPM(X)$
for continuous pseudometrics.
\end{proposition}
\begin{proof}
Define
$\RestrictionMap\colon\CPM(X)\to\CPM(A)$
by
$\RestrictionMap(s)=s\restr A^2$.
Since
$\RestrictionMap\circ\MetricPart$
is the identity and both
$\RestrictionMap$
and
$\MetricPart$
are nonexpansive,
for all
$q,r\in\Met(A)$
we have
\[
 \yometdis{A}(q,r)
 \le\yometdis{X}(\MetricPart(q),\MetricPart(r))
 \le\yometdis{A}(q,r).
\]
Thus
$\MetricPart$
is an isometric embedding.

Take
$p\in\CPM(A)$.
Applying \NamedRef{Theorem}{lit:completion} to
$A$,
choose a sequence
$\set{q_n}_{n\in\Nzero}$
in
$\Met(A)$
such that
$\yometdis{A}(q_n,p)\to0$.
By isometry,
$\set{\MetricPart(q_n)}_{n\in\Nzero}$
is a Cauchy sequence with respect to
$\yometdis{X}$.
Applying \NamedRef{Theorem}{lit:completion} to
$X$,
put
$\PseudoExt(p)=\lim_{n\to\infty}\MetricPart(q_n)\in\CPM(X)$.
Interleaving the images of any two sequences converging to
$p$
also produces a Cauchy sequence.
Hence the limit is independent of the choice.
For
$p\in\Met(A)$
the constant sequence yields
$\PseudoExt(p)=\MetricPart(p)$.

By the continuity of
$\RestrictionMap$
we have
\[
 \RestrictionMap(\PseudoExt(p))=\lim_{n\to\infty}\RestrictionMap(\MetricPart(q_n))=\lim_{n\to\infty} q_n=p.
\]
Take
$r\in\CPM(A)$.
If
$\yometdis{A}(p,r)<\infty$,
choose sequences
$\set{q_n}_{n\in\Nzero},\set{s_n}_{n\in\Nzero}$
of compatible metrics converging to
$p,r$,
respectively.
Then
\[
 \yometdis{X}(\PseudoExt(p),\PseudoExt(r))
 =\lim_{n\to\infty}\yometdis{X}(\MetricPart(q_n),\MetricPart(s_n))
 =\lim_{n\to\infty}\yometdis{A}(q_n,s_n)
 =\yometdis{A}(p,r).
\]
If
$\yometdis{A}(p,r)=\infty$,
restriction implies
$\infty\le\yometdis{X}(\PseudoExt(p),\PseudoExt(r))$.
Thus
$\PseudoExt$
is isometric.
Every isometric extension is continuous and hence uniquely determined by its values on the dense subspace
$\Met(A)$.
\end{proof}

We can also obtain operators preserving the extended supremum distance from positive linear operators and from metric quotients collapsing a closed subset to a point.
\begin{theorem}[{Bessaga \cite[the theorem in Section~2.3, p.~110]{BessagaPseudometrics}}]\label{lit:bessaga}
Let
$X$
be a metrizable space and let
$A$
be a closed subset containing at least two points.
For a set
$Y$,
denote by
$\ZeroSymmetric(Y)\subseteq\R^{Y^2}$
the space of real-valued symmetric functions vanishing on the diagonal.
If some neighborhood of
$A$
retracts onto
$A$,
then there exists a positive linear extension operator
$\ZeroSymmetric(A)\to\ZeroSymmetric(X)$
preserving pseudometrics,
continuous pseudometrics and compatible metrics.
The operator is continuous for both pointwise and uniform convergence.
\end{theorem}

A metric \emph{uniformly dominates} a uniformity if the identity map from the metric space to the uniform space is uniformly continuous.
\begin{theorem}[{Banakh and Bessaga \cite[Theorem~2]{BanakhBessaga}}]\label{lit:banakh-bessaga}
Let
$X$
be a metrizable uniform space and let
$A$
be a closed subspace containing at least two points.
Then there exists a positive linear extension operator
$\BanakhBessagaExt\colon\R^{A^2}\to\R^{X^2}$
preserving constants,
bounded functions,
continuous functions,
pseudometrics and compatible metrics.
If the uniform space
$X$
is complete,
then the operator also preserves complete continuous metrics that uniformly dominate the given uniformity.
\end{theorem}

Positivity and preservation of constants imply the following equality for the extended supremum distance.

\begin{corollary}\label{cor:banakh-bessaga-isometry}
Let
$X$
be a metrizable uniform space,
let
$A$
be a closed subspace containing at least two points,
and let
$\BanakhBessagaExt\colon\R^{A^2}\to\R^{X^2}$
be the operator in \NamedRef{Theorem}{lit:banakh-bessaga}.
Then for each
$q,r\in\Met(A)$
we have
$\yometdis{X}(\BanakhBessagaExt(q),\BanakhBessagaExt(r))=\yometdis{A}(q,r)$.
\end{corollary}
\begin{proof}
For
$q,r\in\Met(A)$
put
$c=\yometdis{A}(q,r)$.
Since
$\BanakhBessagaExt$
extends each input,
we have
$c\le\yometdis{X}(\BanakhBessagaExt(q),\BanakhBessagaExt(r))$.
Equality holds if
$c=\infty$.
If
$c<\infty$,
apply
$\BanakhBessagaExt$
to the inequalities
$-c\le q-r\le c$
on
$A^2$.
By positivity,
linearity and preservation of constants,
on
$X^2$
we obtain
$-c\le \BanakhBessagaExt(q)-\BanakhBessagaExt(r)\le c$.
Hence
$\yometdis{X}(\BanakhBessagaExt(q),\BanakhBessagaExt(r))\le c$.
\end{proof}

\begin{theorem}[{Banakh \cite[Theorem~3.1, metrizable case]{BanakhRegular}}]\label{lit:banakh}
Let
$A$
be a closed subset of a metrizable space
$X$
and assume that
$A$
contains at least two points.
Then there exists a positive linear extension operator
$\R^{A^2}\to\R^{X^2}$
preserving constants,
bounded functions,
continuous functions,
pseudometrics and compatible metrics.
Moreover,
we may prescribe either of the following two additional requirements.
\begin{conditions}{B}
\item\label{item:banakh-complete} If
$X$
is completely metrizable and
$A$
is compact,
then the operator preserves complete compatible metrics.
\item\label{item:banakh-totally-bounded} If
$X$
is separable and
$X\setminus A$
has finite covering dimension
$\yotdim{X\setminus A}$,
then the operator preserves totally bounded pseudometrics.
\end{conditions}
\end{theorem}

\begin{theorem}[{Tymchatyn and Zarichnyi \cite[Theorem~4.6]{TymchatynZarichnyiPartial}}]\label{lit:partial}
Let
$X$
be a compact metrizable space with at least two points.
Then to every pair consisting of a nonempty closed subset
$A\subseteq X$
and a continuous pseudometric
$p$
on it one can assign a continuous pseudometric
$\PartialExt(A,p)$
on
$X$
extending
$p$
and satisfying
$\sup_{x,y\in X}\PartialExt(A,p)(x,y)=\sup_{a,b\in A}p(a,b)$.
For each
$A$
the map
$\PartialExt(A,\cdot)$
is additive and positively homogeneous.
Identify
$p$
with its graph and use the Vietoris topology on the hyperspace
$\CompactHyperspace(X^2\times\R)$
of nonempty compact sets.
Then
$\PartialExt$
is continuous for the topology of uniform convergence on the target.
\end{theorem}

\begin{theorem}[{Metric quotients, Ishiki \cite[Proposition~2.6]{IshikiFactorization}}]\label{lit:quotient}
Let
$\MetricSpace{X}{d}$
be a metric space and let
$A$
be a nonempty closed subset of
$X$.
Collapse
$A$
to a point and denote the resulting set by
$\CollapsedSpace$
and the projection by
$\CollapseMap$.
Then for
$x,y\in X$
the formula
\[
 \QuotientDistance(d)(\CollapseMap(x),\CollapseMap(y))=\CollapseMetric{\DistToA}(x,y)=\min\set{d(x,y),\DistToA(x)+\DistToA(y)}
\]
defines a metric on
$\CollapsedSpace$.
The projection
$\CollapseMap$
is nonexpansive and its restriction to
$X\setminus A$
is a homeomorphism onto its image.
\end{theorem}

\begin{theorem}[{Embedding into a product, Ishiki \cite[Theorems~3.1 and 4.6(1)--(4)]{IshikiFactorization}}]\label{lit:factor}
Consider the metric quotient in \NamedRef{Theorem}{lit:quotient},
denoted by
$\MetricSpace{\CollapsedSpace}{\QuotientDistance(d)}$.
If
$\yotdim{X\setminus A}=0$,
then there exists a retraction
$\Retraction\colon X\to A$
such that
$x\mapsto(\Retraction(x),\CollapseMap(x))$
is a closed embedding of
$X$
into
$A\times \CollapsedSpace$.
For any fixed
$v\in\Met(\CollapsedSpace)$
the map
$\FactorExt\colon\Met(A)\to\Met(X)$
defined for
$q\in\Met(A)$
and
$x,y\in X$
by
\[
 \FactorExt(q)(x,y)=q(\Retraction(x),\Retraction(y))+v(\CollapseMap(x),\CollapseMap(y))
\]
is an isometric extension operator preserving the pointwise order and binary maxima.
\end{theorem}

\begin{corollary}\label{cor:compact-metric-quotient}
Let
$\MetricSpace{X}{d}$
be a noncompact metric space and let
$A$
be a nonempty closed subset of
$X$
with
$\yotdim{X\setminus A}=0$.
If
$\MetricSpace{\CollapsedSpace}{\QuotientDistance(d)}$
is compact,
then
$A$
is noncompact.
\end{corollary}
\begin{proof}
By \NamedRef{Theorem}{lit:factor} there is a retraction
$\Retraction\colon X\to A$
such that
$x\mapsto(\Retraction(x),\CollapseMap(x))$
is a closed embedding of
$X$
into
$A\times \CollapsedSpace$.
For the sake of contradiction,
suppose that
$A$
is compact.
Then
$\set{(\Retraction(x),\CollapseMap(x))\mid x\in X}$
is a closed subset of the compact product
$A\times\CollapsedSpace$.
Hence
$X$
is compact,
a contradiction.
\end{proof}

\begin{theorem}[{Ishiki \cite[Proposition~2.10]{IshikiFactorization}}]\label{lit:compact-quotient}
Let
$X$
be a locally compact
$\sigma$-compact
metrizable space and assume that
$X$
is noncompact.
Let
$A$
be a noncompact closed subset of
$X$.
On the one-point compactification of
$X$,
denoted by
$\alpha X$,
take a compatible metric
$d^\ast$
and put
$d=d^\ast\restr X^2$.
Then
$\MetricSpace{\CollapsedSpace}{\QuotientDistance(d)}$
is compact.
\end{theorem}

In the construction using the one-point compactification (see \cite[proof of Theorem~4.6(A2), pp.~115--116]{IshikiFactorization}),
applying \NamedRef{Theorem}{lit:compact-quotient} requires noncompactness of
$A$.
For instance,
for the discrete space
$X=\Nzero$
and
$A=\set{0}$,
the metric quotient is noncompact for every compatible metric
$d$
by \NamedRef{Corollary}{cor:compact-metric-quotient}.
\section{Lipschitz extensions fixing an anchor}\label{sec:anchored}
For the anchor
$d$
in \NamedRef{Theorem}{thm:anchored-two} put
$\AnchorRestriction=d\restr A^2$.
We first consider the class of metrics at finite extended supremum distance from
$\AnchorRestriction$,
namely
\[
 \yocclq{\AnchorRestriction}=\set{q\in\Met(A)\mid \AnchorGap{q}<\infty}.
\]
For each
$q$
in this class we isometrically embed
$\MetricSpace{A}{q}$
into
$\CoordSpace{A}$.
We then compose with one isometric embedding
$\CoordSpace{A}\to\CoordSpace{X}$
to recover the distance coordinates of the anchor
$d$
when
$q=\AnchorRestriction$.
The following envelope occurs in the coordinates indexed by points of
$X\setminus A$.

\begin{theorem}[{Pasch--Hausdorff envelope, Hausdorff's theorem as stated by Gutev \cite[Theorem~2.1]{GutevLipschitz}}]\label{lit:envelope}
Let
$\MetricSpace{Y}{s}$
be a nonempty metric space and let
$f\colon Y\to\R$
be bounded below.
Then for each
$\kappa>0$
the function defined for
$y\in Y$
by
\[
 f_\kappa(y)=\inf_{z\in Y}\set{f(z)+\kappa s(z,y)}
\]
is
$\kappa$-Lipschitz.
\end{theorem}

\begin{theorem}[Isometric embeddings into a common Banach space]\label{lem:anchored-pseudometrics}
Let
$\MetricSpace{X}{d}$
be a metric space,
let
$A$
be a nonempty closed subset of
$X$,
and put
$\AnchorRestriction=d\restr A^2$.
Fix
$x_0\in X$.
For
$x,z\in X$
define the map
$\KuratowskiMap\colon X\to\CoordSpace{X}$
by
$\KuratowskiMap(x)(z)=d(x,z)-d(x_0,z)$.
Fix a linear extension operator
$\DugundjiExt\colon\Cb(A,\CoordSpace{X})\to\Cb(X,\CoordSpace{X})$
as in \NamedRef{Theorem}{lit:dugundji}.
Then there exists a family of isometric embeddings
$\set{\InputEmbedding{q}\colon\MetricSpace{A}{q}\to\CoordSpace{X}}_{q\in\yocclq{\AnchorRestriction}}$
with the following properties.
We have
$\InputEmbedding{\AnchorRestriction}=\KuratowskiMap\restr A$
and for each
$q\in\yocclq{\AnchorRestriction}$
the function
$\EmbeddingDiff{q}=\InputEmbedding{q}-\InputEmbedding{\AnchorRestriction}$
is bounded and continuous.
Put
$\ExtendedMap{q}=\KuratowskiMap+\DugundjiExt(\EmbeddingDiff{q})$.
Then
$\ExtendedMap{q}\restr A=\InputEmbedding{q}$,
$\ExtendedMap{\AnchorRestriction}=\KuratowskiMap$,
and
$q\mapsto\ExtendedMap{q}-\KuratowskiMap$
is an isometric embedding of
$\MetricSpace{\yocclq{\AnchorRestriction}}{\yometdis{A}}$
into
$\Cb(X,\CoordSpace{X})$
equipped with the supremum norm.
For
$q\in\yocclq{\AnchorRestriction}$
and
$x,y\in X$
put
$\PullbackPseudo{q}(x,y)=\SupNorm{\ExtendedMap{q}(x)-\ExtendedMap{q}(y)}$.
Then
$\PullbackPseudo{q}$
is a continuous pseudometric extending
$q$
and
$\PullbackPseudo{\AnchorRestriction}=d$.
For all
$q,r\in\yocclq{\AnchorRestriction}$
we have
\[
 \yometdis{X}(\PullbackPseudo{q},\PullbackPseudo{r})\le 2\yometdis{A}(q,r).
\]
\end{theorem}
\begin{proof}
The map
$\KuratowskiMap$
is the Kuratowski isometric embedding (see \cite[Theorem~2.6]{IshikiMetricInterpolation}).
For
$q\in\yocclq{\AnchorRestriction}$
and
$a,b\in A$
put
\[
 \InputCoord{q}(a)(b)=q(a,b)-d(x_0,b).
\]
Since
$\InputCoord{\AnchorRestriction}(a)=\KuratowskiMap(a)\restr A$
and
$\abs{\InputCoord{q}(a)(b)-\InputCoord{\AnchorRestriction}(a)(b)}\le\AnchorGap{q}$,
we have
$\InputCoord{q}(a)\in \CoordSpace{A}$.
The triangle inequality yields
$\SupNorm{\InputCoord{q}(a)-\InputCoord{q}(b)}\le q(a,b)$,
with equality at the coordinate indexed by
$a$.
Thus
$\InputCoord{q}$
is an isometric embedding.

We next construct an isometric embedding
$\CommonEmbedding\colon \CoordSpace{A}\to \CoordSpace{X}$
satisfying
$\CommonEmbedding\circ \InputCoord{\AnchorRestriction}=\KuratowskiMap\restr A$.
For each
$u\in\CoordSpace{A}$
we define a real-valued function on
$X$,
denoted by
$\CommonEmbedding(u)$.
Put
$\CommonEmbedding(u)\restr A=u$
and for
$z\in X\setminus A$
put
\[
 \CommonEmbedding(u)(z)=\inf_{b\in A}\bigl(u(b)+d(x_0,b)+d(b,z)\bigr)-d(x_0,z).
\]
The infimum is finite since
$u$
is bounded and
$A$
is nonempty.
Take
$u,v\in\CoordSpace{A}$.
For each
$b\in A$
we have
$u(b)\le v(b)+\SupNorm{u-v}$.
For
$z\in X\setminus A$,
adding
$d(x_0,b)+d(b,z)$
to both sides and taking the infimum over
$b$
yields
\[
 \CommonEmbedding(u)(z)\le\CommonEmbedding(v)(z)+\SupNorm{u-v}.
\]
Interchanging
$u,v$
yields the opposite estimate.
Since the coordinates on
$A$
are unchanged,
we obtain
\[
 \sup_{z\in X}\abs{\CommonEmbedding(u)(z)-\CommonEmbedding(v)(z)}=\SupNorm{u-v}\qquad(u,v\in \CoordSpace{A}).
\]
Fix
$a\in A$.
For
$z\notin A$
the triangle inequality and equality at
$b=a$
imply
\[
 \CommonEmbedding(\InputCoord{\AnchorRestriction}(a))(z)
 =\inf_{b\in A}\bigl(d(a,b)+d(b,z)\bigr)-d(x_0,z)
 =\KuratowskiMap(a)(z).
\]
For
$z\in A$
we also have
$\InputCoord{\AnchorRestriction}(a)(z)=\KuratowskiMap(a)(z)$.
Hence
$\CommonEmbedding(\InputCoord{\AnchorRestriction}(a))=\KuratowskiMap(a)$.
In particular,
for every
$u\in\CoordSpace{A}$,
\[
 \sup_{z\in X}\abs{\CommonEmbedding(u)(z)}
 \le \SupNorm{u-\InputCoord{\AnchorRestriction}(a)}+\SupNorm{\KuratowskiMap(a)}<\infty.
\]
Thus
$\CommonEmbedding$
is an isometric embedding into
$\CoordSpace{X}$.

For each
$q\in\yocclq{\AnchorRestriction}$
the composite
$\InputEmbedding{q}=\CommonEmbedding\circ \InputCoord{q}$
is an isometric embedding of
$\MetricSpace{A}{q}$
into
$\CoordSpace{X}$
and
$\InputEmbedding{\AnchorRestriction}=\KuratowskiMap\restr A$.
By the isometry of
$\CommonEmbedding$
and the definition of
$\InputCoord{q}$,
for
$q,r\in\yocclq{\AnchorRestriction}$
we have
\begin{equation}\label{eq:coordinate-cost}
 \sup_{a\in A}\SupNorm{\InputEmbedding{q}(a)-\InputEmbedding{r}(a)}
 =\sup_{a,b\in A}\abs{q(a,b)-r(a,b)}=\yometdis{A}(q,r).
\end{equation}
In particular,
$\EmbeddingDiff{q}=\InputEmbedding{q}-\InputEmbedding{\AnchorRestriction}$
is bounded.
Since both embeddings are isometric,
for
$a,b\in A$
we have
\begin{equation}\label{eq:correction-continuity}
 \SupNorm{\EmbeddingDiff{q}(a)-\EmbeddingDiff{q}(b)}\le q(a,b)+\AnchorRestriction(a,b).
\end{equation}
Since
$q$
and
$\AnchorRestriction$
induce the topology of
$A$,
it follows from \eqref{eq:correction-continuity} that
$\EmbeddingDiff{q}\in\Cb(A,\CoordSpace{X})$.

For all
$q\in\yocclq{\AnchorRestriction}$
we use the fixed operator
$\DugundjiExt$
to define
\begin{equation}\label{eq:distance-embedding}
 \ExtendedMap{q}=\KuratowskiMap+\DugundjiExt(\EmbeddingDiff{q}).
\end{equation}
Then
$\ExtendedMap{q}\restr A=\InputEmbedding{q}$
and
$\ExtendedMap{\AnchorRestriction}=\KuratowskiMap$.
Since
$\DugundjiExt$
is nonexpansive and
$\DugundjiExt(v)\restr A=v$
for every
$v$
in its domain,
it is isometric.
By linearity of
$\DugundjiExt$
and by \eqref{eq:coordinate-cost},
for
$q,r\in\yocclq{\AnchorRestriction}$
we obtain
\[
 \SupNorm{\ExtendedMap{q}-\ExtendedMap{r}}
 =\SupNorm{\DugundjiExt(\EmbeddingDiff{q}-\EmbeddingDiff{r})}
 =\SupNorm{\EmbeddingDiff{q}-\EmbeddingDiff{r}}
 =\yometdis{A}(q,r).
\]
Thus
$q\mapsto \ExtendedMap{q}-\KuratowskiMap$
is an isometric embedding into
$\Cb(X,\CoordSpace{X})$.

Pulling the metric of
$\CoordSpace{X}$
back by
$\ExtendedMap{q}$,
we obtain a continuous pseudometric
$\PullbackPseudo{q}$.
Since
$\ExtendedMap{q}\restr A$
and
$\ExtendedMap{\AnchorRestriction}$
are isometric embeddings,
we have
$\PullbackPseudo{q}\restr A^2=q$
and
$\PullbackPseudo{\AnchorRestriction}=d$.
Finally,
for all
$q,r\in\yocclq{\AnchorRestriction}$
and
$x,y\in X$
we have
\[
 \abs{\PullbackPseudo{q}(x,y)-\PullbackPseudo{r}(x,y)}
 \le \SupNorm{\ExtendedMap{q}(x)-\ExtendedMap{r}(x)}+\SupNorm{\ExtendedMap{q}(y)-\ExtendedMap{r}(y)}
 \le 2\yometdis{A}(q,r).
\]
Taking the supremum over
$X^2$
proves the assertion.
\end{proof}

For
$q\in\yocclq{\AnchorRestriction}$
and
$z\in X\setminus A$,
the function on
$A$
defined by
$a\mapsto\InputEmbedding{q}(a)(z)+d(x_0,z)$
is the Pasch--Hausdorff envelope on
$\MetricSpace{A}{q}$
of the function
$d(\cdot,z)$
(see \NamedRef{Theorem}{lit:envelope} with
$\kappa=1$).
Hausdorff also defined an auxiliary function by an infimum (see \cite[p.~356, Eq.~(3)]{HausdorffMetricExtension1930}).
For a real-valued Lipschitz function
$f$
we obtain the infimum formula by applying McShane's supremum formula to
$-f$
and changing the sign of the resulting function (see \cite{McShane1934} and \cite[Theorem~2.3, Remark~2.4]{GutevLipschitz}).
Here we do not require
$d(\cdot,z)$
to be Lipschitz with respect to
$q$.

For
$x,y\in X$
we have
$\PullbackPseudo{q}(x,y)=0$
precisely when
$\ExtendedMap{q}(x)=\ExtendedMap{q}(y)$.
Thus
$[x]\mapsto\ExtendedMap{q}(x)$
is an isometry from the metric quotient of
$\PullbackPseudo{q}$
onto
$\ExtendedMap{q}(X)$.

\subsection{Proof of Theorem~\ref*{thm:anchored-two} (an upper bound for the Lipschitz constant)}\label{subsec:proof-anchored-two}
For
$q\in\yocclq{\AnchorRestriction}$
the restriction
$\ExtendedMap{q}\restr A$
is an isometric embedding.
To separate points and recover the topology on all of
$X$
we construct a second coordinate from a truncated metric.
\begin{proof}[Proof of \NamedRef{Theorem}{thm:anchored-two}]
For the operator
$\InitialExt$
of \NamedRef{Lemma}{lem:isometric-input} put
$\InitialPart=\InitialExt\restr\Met(A)$.
For
$q\in\yocclq{\AnchorRestriction}$
and
$x\in X$
define
\[
 \AnchorCutoff{q}=\min\set{1,\AnchorGap{q}},\qquad
 \TruncatedMetric{q}=\min\set{\AnchorCutoff{q},\InitialPart(q)},\qquad \CutoffCoord{q}(x)=\TruncatedMetric{q}(x,\cdot).
\]
Since
$\TruncatedMetric{q}$
is a bounded pseudometric,
$\CutoffCoord{q}(x)\in \CoordSpace{X}$.
For
$x,y\in X$
the triangle inequality and evaluation at the coordinate indexed by
$x$
yield
$\SupNorm{\CutoffCoord{q}(x)-\CutoffCoord{q}(y)}=\TruncatedMetric{q}(x,y)$.

Using the map
$\ExtendedMap{q}$
of \NamedRef{Theorem}{lem:anchored-pseudometrics},
put
$\ProductEmbedding{q}=(\ExtendedMap{q},\CutoffCoord{q})\colon X\to \CoordSpace{X}\times \CoordSpace{X}$.
We equip the product with the maximum norm
$\SupNorm{\cdot}$
and pull back its metric.
For
$x,y\in X$
put
\[
 \MetricExt(q)(x,y)=\SupNorm{\ProductEmbedding{q}(x)-\ProductEmbedding{q}(y)}=\max\set{\PullbackPseudo{q}(x,y),\TruncatedMetric{q}(x,y)}.
\]
Since
$\ProductEmbedding{\AnchorRestriction}=(\KuratowskiMap,0)$,
we have
$\MetricExt(\AnchorRestriction)=d$.
If
$q\ne \AnchorRestriction$,
then
$\AnchorCutoff{q}>0$,
so \NamedRef{Lemma}{lem:truncation} implies that
$\TruncatedMetric{q}$
is a compatible metric.
In this case
$\CutoffCoord{q}$
is a topological embedding and
$\ExtendedMap{q}$
is continuous,
so
$\ProductEmbedding{q}$
is a topological embedding.
Thus
$\MetricExt(q)$
is compatible.
On
$A^2$
we have
$\PullbackPseudo{q}=q$
and
$\TruncatedMetric{q}\le q$,
so the output extends
$q$.

Let
$q,r\in\yocclq{\AnchorRestriction}$.
The map
$q\mapsto \AnchorCutoff{q}$
is nonexpansive and
$\InitialPart$
is isometric.
By nonexpansiveness of the minimum we have
$\SupNorm{\CutoffCoord{q}-\CutoffCoord{r}}=\yometdis{X}(\TruncatedMetric{q},\TruncatedMetric{r})\le\yometdis{A}(q,r)$.
Consequently,
by \NamedRef{Theorem}{lem:anchored-pseudometrics},
\[
 \SupNorm{\ProductEmbedding{q}-\ProductEmbedding{r}}
 =\max\set{\SupNorm{\ExtendedMap{q}-\ExtendedMap{r}},\SupNorm{\CutoffCoord{q}-\CutoffCoord{r}}}
 =\yometdis{A}(q,r).
\]
For all
$x,y\in X$
the triangle inequality for the norm yields
\[
 \abs{\MetricExt(q)(x,y)-\MetricExt(r)(x,y)}
 \le 2\SupNorm{\ProductEmbedding{q}-\ProductEmbedding{r}}
 = 2\yometdis{A}(q,r).
\]
Taking the supremum over
$X^2$
yields \eqref{eq:operator-bound} with
$L=2$.
Outside
$\yocclq{\AnchorRestriction}$
put
$\MetricExt(q)=\InitialPart(q)$.
If both inputs lie outside
$\yocclq{\AnchorRestriction}$,
use the isometry of
$\InitialPart$.
If exactly one belongs to
$\yocclq{\AnchorRestriction}$,
the distance between the inputs is infinite.
Thus the bound holds on the entire domain.
\end{proof}

A single operator allows us to extend all perturbations of
$\AnchorRestriction$
simultaneously and to estimate the distance between any two extensions so obtained.

\begin{corollary}\label{cor:perturbations}
Let
$\MetricSpace{X}{d}$
be a metric space,
let
$A$
be a nonempty closed subset of
$X$,
and put
$\AnchorRestriction=d\restr A^2$.
Then there exists a metric extension operator
$\MetricExt\colon\Met(A)\to\Met(X)$
fixing
$d$
such that for all
$q,r\in\Met(A)$
we have
$\yometdis{X}(\MetricExt(q),\MetricExt(r))\le2\yometdis{A}(q,r)$.
Moreover,
for every
$\varepsilon\ge0$
and every
$q\in\Met(A)$
with
$\AnchorGap{q}\le\varepsilon$
we have
$\yometdis{X}(\MetricExt(q),d)\le2\varepsilon$.
\end{corollary}
\begin{proof}
Fix the operator
$\MetricExt$
of \NamedRef{Theorem}{thm:anchored-two}.
Fix
$\varepsilon\ge0$
and
$q\in\Met(A)$.
If
$\AnchorGap{q}\le\varepsilon$,
then
$\yometdis{X}(\MetricExt(q),d)=\yometdis{X}(\MetricExt(q),\MetricExt(\AnchorRestriction))\le2\AnchorGap{q}\le2\varepsilon$.
\end{proof}

A family
$\set{A_i}_{i\in\IndexSet}$
of closed subsets of a space
$X$
is \emph{discrete} if each point of
$X$
has a neighborhood meeting at most one
$A_i$.
When we prescribe one metric on each
$A_i$,
the following interpolation theorem applies.

\begin{theorem}[{Interpolation of metrics, Ishiki \cite[Theorem~1.1(1) and (2)]{IshikiMetricInterpolation}}]\label{lit:metric-interpolation}
Let
$\MetricSpace{X}{d}$
be a metric space,
let
$\set{A_i}_{i\in\IndexSet}$
be a nonempty discrete family of closed subsets of
$X$,
and for each
$i\in\IndexSet$
take
$q_i\in\Met(A_i)$.
Then there exists
$p\in\Met(X)$
satisfying
$p\restr A_i^2=q_i$
for every
$i\in\IndexSet$
and
\[
 \yometdis{X}(p,d)=\sup_{i\in\IndexSet}\yometdis{A_i}(q_i,d\restr A_i^2).
\]
\end{theorem}

For a single metric on
$A$,
say
$q$,
by \NamedRef{Theorem}{lit:metric-interpolation} there exists an extension
$p$
satisfying
$\yometdis{X}(p,d)=\AnchorGap{q}$.
In \NamedRef{Corollary}{cor:perturbations} we choose extensions for all inputs by one operator and estimate the distance between the extensions of any two inputs.

The original statement (see \cite[end of Theorem~1.1]{IshikiMetricInterpolation}) also asserts that if
$X$
is completely metrizable and each
$q_i$
is complete,
the interpolating metric
$p$
can be chosen complete.
For zero displacement there is an exception,
as shown in \NamedRef{Example}{ex:metric-zero-displacement}.
\subsection{Proof of Theorem~\ref*{thm:general-preservation} (preservation of completeness and properness)}\label{subsec:proof-general-preservation}
In Section~\ref{subsec:proof-anchored-two} we truncated a metric at a positive level to prove compatibility.
The same device preserves completeness.
For properness we use the fact that if two compatible metrics are at finite extended supremum distance and one is proper,
then so is the other (\NamedRef{Corollary}{cor:proper-component}).

To choose an anchor in each equivalence class containing a proper metric,
we use the following existence and extension theorems.

\begin{theorem}[{Vaughan, proof by Williamson and Janos \cite[Theorem~1]{WilliamsonJanos}}]\label{lit:proper}
Let
$X$
be a metrizable space.
If
$X$
is locally compact and
$\sigma$-compact,
then
$X$
admits a proper compatible metric.
\end{theorem}

\begin{theorem}[{Ishiki \cite[Theorem~3.9, metrizable case]{IshikiExtendingProper}}]\label{lem:proper-extension}
Let
$X$
be a locally compact
$\sigma$-compact
metrizable space and let
$A$
be a nonempty closed subset of
$X$.
If
$q_0\in\Met(A)$
is proper,
then
$q_0$
extends to a proper compatible metric on
$X$.
\end{theorem}

\begin{proof}[Proof of \NamedRef{Theorem}{thm:general-preservation}]
Necessity follows from
$\MetricExt(\AnchorRestriction)=d$.
To prove sufficiency,
assume that for each
$\MetricProperty\in\PropertyFamily$,
if
$\MetricSpace{A}{\AnchorRestriction}$
has
$\MetricProperty$,
then
$\MetricSpace{X}{d}$
has
$\MetricProperty$.

We first consider completeness in \ref{item:complete}.
In the construction of \NamedRef{Theorem}{thm:anchored-two},
choose
$\InitialExt$
in \NamedRef{Lemma}{lem:isometric-input} to preserve completeness and put
$\InitialPart=\InitialExt\restr\Met(A)$.
If
$q\in\yocclq{\AnchorRestriction}$
is complete and
$q\ne \AnchorRestriction$,
then
$\MetricExt(q)$
dominates the complete compatible metric
$\TruncatedMetric{q}=\min\set{\AnchorCutoff{q},\InitialPart(q)}$
and hence is complete by \NamedRef{Corollary}{cor:domination-preserves} and \NamedRef{Lemma}{lem:truncation}.
If
$q=\AnchorRestriction$
is complete,
then
$\MetricExt(\AnchorRestriction)=d$
is complete by hypothesis.
If
$q\notin\yocclq{\AnchorRestriction}$,
then
$\MetricExt(q)=\InitialPart(q)$,
so the choice of
$\InitialPart$
ensures preservation of completeness.

We next consider properness in \ref{item:proper}.
Choose a proper compatible metric
$p$
on
$X$.
Fix
$o\in A$.
Since
$X=\bigcup_{n\in\Nzero}\yoclosedball{o}{n}{p}$
and each closed ball is compact,
$X$
is
$\sigma$-compact
and locally compact.
By \NamedRef{Corollary}{cor:proper-component},
every member of an equivalence class containing a proper metric is proper.
On
$\yocclq{\AnchorRestriction}$
we use the operator in \NamedRef{Theorem}{thm:anchored-two} fixing
$d$.
If a metric
$q$
in this class is proper,
then
$\AnchorRestriction$
is proper by \NamedRef{Corollary}{cor:proper-component} and
$d$
is proper by hypothesis.
Since
$\yometdis{X}(\MetricExt(q),d)\le 2\AnchorGap{q}<\infty$,
another application of \NamedRef{Corollary}{cor:proper-component} shows that
$\MetricExt(q)$
is proper.

From each equivalence class other than
$\yocclq{\AnchorRestriction}$
containing a proper metric,
choose a representative
$q_0$.
By \NamedRef{Theorem}{lem:proper-extension},
extend
$q_0$
to a proper metric
$d_0$
on
$X$.
On
$\yocclq{q_0}$
define
$\MetricExt$
by applying \NamedRef{Theorem}{thm:anchored-two} with anchor
$d_0$.
For every
$q\in\yocclq{q_0}$
we have
\[
 \yometdis{X}(\MetricExt(q),d_0)
 =\yometdis{X}(\MetricExt(q),\MetricExt(q_0))
 \le 2\yometdis{A}(q,q_0)<\infty.
\]
Thus
$\MetricExt(q)$
is proper by \NamedRef{Corollary}{cor:proper-component}.
On each class outside
$\yocclq{\AnchorRestriction}$
containing no proper metric,
use
$\InitialPart$
from \NamedRef{Lemma}{lem:isometric-input}.
Since inputs in distinct classes are at infinite distance,
\eqref{eq:operator-bound} holds on all of
$\Met(A)$
with
$L=2$.

In \ref{item:joint} the existence of a proper compatible metric implies that
$X$
is completely metrizable.
On
$\yocclq{\AnchorRestriction}$
use the completeness-preserving operator constructed in \ref{item:complete}.
It fixes the anchor
$d$
and satisfies \eqref{eq:operator-bound} with
$L=2$,
so the argument in \ref{item:proper} shows that it also preserves properness.
Outside
$\yocclq{\AnchorRestriction}$
use the anchor
$d_0$
on each class containing a proper metric.
The outputs are proper and hence complete.
On each class containing no proper metric,
choose
$\InitialPart$
to preserve completeness.
This proves simultaneous preservation.
\end{proof}

The estimate in \NamedRef{Theorem}{thm:general-preservation} allows us to modify a previously chosen operator to preserve both properties.

\begin{corollary}\label{cor:transfer}
Assume that
$X$
admits a proper compatible metric.
Let
$A$
be a nonempty closed subset of
$X$,
let
$d\in\Met(X)$
and put
$\AnchorRestriction=d\restr A^2$.
Assume that if
$\AnchorRestriction$
is complete,
then
$d$
is complete,
and that if
$\AnchorRestriction$
is proper,
then
$d$
is proper.
If a metric extension operator
$\MetricExt$
fixing
$d$
satisfies \eqref{eq:operator-bound} for some
$L\ge1$,
then there exists a metric extension operator fixing
$d$
that preserves completeness and properness with the same bound
$L$.
\end{corollary}
\begin{proof}
By \NamedRef{Theorem}{thm:general-preservation} \ref{item:joint},
choose a
$2$-Lipschitz
extension operator
$\PreservingExt$
fixing
$d$
and preserving completeness and properness.
For each
$q\in\Met(A)$
define
\begin{equation}\label{eq:general-transfer}
 \ImprovedExt(q)=\max\set{\MetricExt(q),\PreservingExt(q)/2}.
\end{equation}
Then
$\ImprovedExt(q)\restr A^2=\max\set{q,q/2}=q$
and
$\ImprovedExt(\AnchorRestriction)=\max\set{d,d/2}=d$.
By \NamedRef{Lemmas}{lem:maximum} and \ref{lem:domination},
the metric
$\ImprovedExt(q)$
is compatible.
For all
$q,r\in\Met(A)$,
it follows from \NamedRef{Lemma}{lem:max-estimate} that
\[
 \yometdis{X}(\ImprovedExt(q),\ImprovedExt(r))
 \le\max\set{\yometdis{X}(\MetricExt(q),\MetricExt(r)),
              \tfrac12\yometdis{X}(\PreservingExt(q),\PreservingExt(r))}
 \le L\yometdis{A}(q,r).
\]
Multiplication by a positive constant preserves completeness and properness.
Since
$\PreservingExt(q)/2\le\ImprovedExt(q)$,
it follows from \NamedRef{Corollary}{cor:domination-preserves} that
$\ImprovedExt$
also preserves both properties.
\end{proof}

\begin{example}\label{ex:finite-distance-completeness}
There exist two metrics compatible with the usual topology of
$\R$
at finite extended supremum distance from each other,
exactly one of which is complete.
\end{example}
\begin{proof}
For
$x,y\in\R$
define
\begin{align*}
 \BoundedRealMetric(x,y)&=\min\set{1,\abs{x-y}},\\
 r(x,y)&=\BoundedRealMetric(\arctan x,\arctan y).
\end{align*}
Both metrics are compatible and
$\yometdis{\R}(\BoundedRealMetric,r)\le1$.
By \NamedRef{Lemma}{lem:truncation},
the metric
$\BoundedRealMetric$
is complete.
For
$n\in\Nzero$
put
$x_n=n$.
Then
$\arctan x_n\to\pi/2$,
so
$\set{x_n}_{n\in\Nzero}$
is a Cauchy sequence with respect to
$r$.
It has no limit since
$\pi/2\notin\arctan(\R)$.
\end{proof}

\begin{example}[Zero displacement]\label{ex:metric-zero-displacement}
Even if
$X$
is completely metrizable and a prescribed compatible metric
$q$
on a nonempty closed subset
$A$
is complete,
there need not exist a complete extension satisfying the equality in \NamedRef{Theorem}{lit:metric-interpolation}.
\end{example}
\begin{proof}
Let
$X=\R$.
Take as anchor
$d$
the incomplete metric
$r$
defined in the proof of \NamedRef{Example}{ex:finite-distance-completeness}.
Put
$A=\set{0,1}$
and
$q=d\restr A^2$.
The usual metric on
$X$
is complete,
and since
$A$
is finite,
$q$
is complete as well.
Every extension
$p$
satisfying the interpolation equality must satisfy
\[
 \yometdis{X}(p,d)=\yometdis{A}(q,d\restr A^2)=0.
\]
Hence
$p=d$
and
$p$
is incomplete.
\end{proof}
\section{Finitely supported probability measures and transport costs}\label{sec:probabilities}
Let
$A$
be a nonempty metrizable space.
We use a family of probability measures on
$A$
independent of the input pseudometric.
For a general proper metric space it suffices to control the distance from each point of the complement to the points in the support of the corresponding measure.
In finite Nagata dimension we also obtain a Lipschitz estimate for the map into the space of probability measures.

\subsection{Transport costs and tightness of probability measures}\label{subsec:transport}
We denote by
$\ProbabilityMeasures(A)$
the set of all Radon probability measures on
$A$
and by
$\FiniteSupportProbabilities{A}$
the subset of finitely supported measures.
For
$\mu\in\FiniteSupportProbabilities{A}$
and
$a\in A$
we write
$\mu(a)=\mu(\set{a})$.
For
$\mu,\nu\in\FiniteSupportProbabilities{A}$
put
$\SupportProduct=\supp(\mu)\times\supp(\nu)$.
A \emph{transport plan} between
$\mu$
and
$\nu$
is a nonnegative matrix on
$\SupportProduct$
whose row indexed by
$a\in\supp(\mu)$
has sum
$\mu(a)$
and whose column indexed by
$b\in\supp(\nu)$
has sum
$\nu(b)$.
We denote the set of all such plans by
$\Couplings(\mu,\nu)$.
For each
$q\in\CPM(A)$
define the \emph{transport cost} by
\[
 \yowasdis{q}(\mu,\nu)=\inf_{\gamma\in\Couplings(\mu,\nu)}
              \sum_{(a,b)\in\SupportProduct}q(a,b)\gamma(a,b).
\]
In \NamedRef{Lemma}{lem:transport} we show that the infimum is attained.

More generally,
let
$\MetricSpace{Y}{s}$
be a nonempty complete separable metric space.
Fix
$o\in Y$.
We denote by
$\yowassp{Y}$
the set of Borel probability measures
$\mu$
on
$Y$
such that
$\int_Y s(o,y)\,d\mu(y)<\infty$.
The triangle inequality shows that this condition is independent of
$o$.
For
$\mu,\nu\in\yowassp{Y}$
the \emph{Wasserstein distance of order $1$},
denoted by
$\yowasdis{s}(\mu,\nu)$,
is the infimum,
over all Borel probability measures
$\gamma$
on
$Y^2$
with marginals
$\mu,\nu$
in this order,
of the integral
$\int_{Y^2}s(x,y)\,d\gamma(x,y)$.
For finitely supported measures every
$\gamma$
is concentrated on the product of the two supports,
so this definition agrees with the matrix formulation of the transport cost.

\begin{theorem}[{Wasserstein spaces, Villani \cite[Theorem~6.18, Remark~6.19]{VillaniTransport}}]\label{lit:wasserstein}
Let
$\MetricSpace{Y}{s}$
be a nonempty compact metric space.
Then
$\yowassp{Y}=\ProbabilityMeasures(Y)$
and
$\MetricSpace{\ProbabilityMeasures(Y)}{\yowasdis{s}}$
is a compact metric space.
\end{theorem}

Let
$q\in\CPM(A)$.
Denote by
$A_q$
the set obtained by identifying points
$a,b$
satisfying
$q(a,b)=0$
and let
$Q\colon A\to A_q$
be the projection.
We call this set equipped with the metric defined by
$\bar q(Qa,Qb)=q(a,b)$
the \emph{metric quotient} and write
$\MetricQuotient{A}{q}=\MetricSpace{A_q}{\bar q}$.
\begin{lemma}\label{lem:transport}
Let
$q\in\CPM(A)$
and let
$Q\colon A\to A_q$
be the projection onto the metric quotient.
Then for all
$\mu,\nu\in\FiniteSupportProbabilities{A}$
we have
\[
 \min_{\gamma\in\Couplings(\mu,\nu)}
 \sum_{(a,b)\in\SupportProduct}q(a,b)\gamma(a,b)
 =\yowasdis{q}(\mu,\nu)
 =\yowasdis{\bar q}(Q\Pushforward\mu,Q\Pushforward\nu).
\]
In particular,
$\yowasdis{q}$
is a pseudometric, and for all
$a,b\in A$
we have
$\yowasdis{q}(\DiracProbability_a,\DiracProbability_b)=q(a,b)$.
\end{lemma}
\begin{proof}
Fix
$\mu,\nu\in\FiniteSupportProbabilities{A}$.
The set
$\Couplings(\mu,\nu)$
contains the product measure
$\mu\otimes\nu$.
The equations for the row and column sums define a closed subset of the finite-dimensional cube
$[0,1]^{\SupportProduct}$.
Thus the linear cost function attains its minimum on
$\Couplings(\mu,\nu)$.

For each
$\gamma\in\Couplings(\mu,\nu)$,
the measure
$(Q\times Q)\Pushforward\gamma$
is a transport plan between
$Q\Pushforward\mu$
and
$Q\Pushforward\nu$
with the same cost since
$\bar q(Qa,Qb)=q(a,b)$.
Conversely,
take
$\bar\gamma\in\Couplings(Q\Pushforward\mu,Q\Pushforward\nu)$.
For
$(a,b)\in\SupportProduct$
put
\[
 \gamma(a,b)=\bar\gamma(Qa,Qb)\,
 \frac{\mu(a)}{(Q\Pushforward \mu)(Qa)}\,\frac{\nu(b)}{(Q\Pushforward \nu)(Qb)}.
\]
The denominators are positive and the ratios on each fiber sum to
$1$.
Thus the row and column sums of
$\gamma$
are
$\mu,\nu$,
respectively,
and
$(Q\times Q)\Pushforward \gamma=\bar\gamma$.
The costs coincide since
$q(a,b)=\bar q(Qa,Qb)$.
Taking minima,
we obtain
$\yowasdis{q}(\mu,\nu)=\yowasdis{\bar q}(Q\Pushforward \mu,Q\Pushforward \nu)$.
Take any
$\mu,\nu,\lambda\in\FiniteSupportProbabilities{A}$.
The union of the supports of
$Q\Pushforward\mu,Q\Pushforward\nu,Q\Pushforward\lambda$
is finite.
Restricting to this union leaves all three costs unchanged.
By \NamedRef{Theorem}{lit:wasserstein},
the triangle inequality holds for
$\yowasdis{\bar q}$,
so its pullback
$\yowasdis{q}$
is a pseudometric.
If
$\yowasdis{q}(\mu,\nu)=0$,
then
$Q\Pushforward\mu=Q\Pushforward\nu$.
If in addition
$q$
is a metric,
then
$Q$
is injective and hence
$\mu=\nu$.
The unique transport plan between
$\DiracProbability_a$
and
$\DiracProbability_b$
places all its mass at
$(a,b)$,
so
$\yowasdis{q}(\DiracProbability_a,\DiracProbability_b)=q(a,b)$.
\end{proof}

\begin{lemma}\label{lem:cost-matrix}
Let
$\mu,\nu\in\FiniteSupportProbabilities{A}$
and put
$\SupportProduct=\supp(\mu)\times\supp(\nu)$.
Then for all
$q,r\in\CPM(A)$
we have
\[
 \min_{(a,b)\in \SupportProduct}(q-r)(a,b)\le \yowasdis{q}(\mu,\nu)-\yowasdis{r}(\mu,\nu)
 \le\max_{(a,b)\in \SupportProduct}(q-r)(a,b).
\]
In particular,
$q\mapsto\yowasdis{q}(\mu,\nu)$
is monotone and continuous for pointwise convergence.
For all
$q,r\in\CPM(A)$
we have
\begin{equation}\label{eq:transport-parameter}
 \abs{\yowasdis{q}(\mu,\nu)-\yowasdis{r}(\mu,\nu)}\le \yometdis{A}(q,r).
\end{equation}
Moreover,
for every
$q\in\CPM(A)$
we have
$\yowasdis{q}(\mu,\nu)\le\diam_q(A)$.
\end{lemma}
\begin{proof}
Fix
$q,r\in\CPM(A)$.
Let
$\gamma$
be an optimal plan for
$r$.
Since
$\gamma$
has total mass
$1$,
we have
\[
 \yowasdis{q}(\mu,\nu)-\yowasdis{r}(\mu,\nu)
 \le \sum_{(a,b)\in\SupportProduct}(q-r)(a,b)\gamma(a,b)
 \le\max_{\SupportProduct}(q-r).
\]
Interchanging
$q,r$,
we obtain the lower bound.
If
$q\le r$,
then the upper bound is nonpositive.
If
$r=0$,
then it is at most
$\diam_q(A)$.
The two estimates bound the absolute difference of the costs by
$\max_{(a,b)\in\SupportProduct}\abs{q(a,b)-r(a,b)}$.
This proves \eqref{eq:transport-parameter} and,
since
$\SupportProduct$
is finite,
continuity for pointwise convergence.
\end{proof}

\begin{lemma}\label{lem:prob-totally-bounded}
Let
$q\in\CPM(A)$.
If
$\MetricSpace{A}{q}$
is totally bounded,
then so is
$\MetricSpace{\FiniteSupportProbabilities{A}}{\yowasdis{q}}$.
\end{lemma}
\begin{proof}
Since the metric quotient
$\MetricQuotient{A}{q}$
is totally bounded,
its completion
$\MetricSpace{K}{s}$
is compact.
Regard
$A_q$
as a subspace of
$K$.
Let
$\widehat Q\colon A\to K$
be the quotient map followed by the inclusion of
$A_q$
in
$K$.
For
$\mu,\nu\in\FiniteSupportProbabilities{A}$
every transport plan between their images in
$K$
is concentrated on the product of the two finite supports.
Hence by \NamedRef{Lemma}{lem:transport} we have
\[
 \yowasdis{q}(\mu,\nu)=\yowasdis{s}(\widehat Q\Pushforward\mu,\widehat Q\Pushforward\nu).
\]
By \NamedRef{Theorem}{lit:wasserstein},
the space
$\MetricSpace{\ProbabilityMeasures(K)}{\yowasdis{s}}$
is compact.
Thus the image of the pushforward map is totally bounded and hence so is
$\MetricSpace{\FiniteSupportProbabilities{A}}{\yowasdis{q}}$.
\end{proof}

\begin{theorem}[{Gibbs and Su \cite[Theorem~4, finite case]{GibbsSuProbabilityMetrics}}]\label{lit:variation}
For any two probability measures
$\mu,\nu$
on a finite metric space
$\MetricSpace{D}{s}$
we have
\[
 \yowasdis{s}(\mu,\nu)\le(\diam_s(D))\,\VariationDistance(\mu,\nu),
 \qquad \VariationDistance(\mu,\nu)=\tfrac12\sum_{a\in D}\abs{\mu(a)-\nu(a)}.
\]
\end{theorem}

\begin{lemma}\label{lem:finite-mass}
Let
$q\in\CPM(A)$
and
$\mu,\nu\in\FiniteSupportProbabilities{A}$.
Let
$D\subseteq A$
be a finite set containing
$\supp(\mu)\cup\supp(\nu)$.
Then
\begin{equation}\label{eq:finite-mass-change}
 \yowasdis{q}(\mu,\nu)\le \tfrac12\diam_q(D)\sum_{a\in D}\abs{\mu(a)-\nu(a)}.
\end{equation}
\end{lemma}
\begin{proof}
Let
$Q\colon D\to D_q$
be the projection onto the metric quotient.
For each
$u\in D_q$
we have
\[
 \abs{(Q\Pushforward\mu)(u)-(Q\Pushforward\nu)(u)}
 \le\sum_{a\in Q^{-1}(\set{u})}\abs{\mu(a)-\nu(a)}.
\]
Summing over
$u\in D_q$
shows that the pushforward does not increase the total variation distance.
Passing to the quotient preserves the diameter and,
by \NamedRef{Lemma}{lem:transport},
the transport cost.
Applying \NamedRef{Theorem}{lit:variation} to
$\MetricSpace{D_q}{\bar q}$,
we obtain \eqref{eq:finite-mass-change}.
\end{proof}

Even on a complete metric space,
the space of finitely supported probability measures need not be complete in the transport distance.
In the proof of the extension theorem we use a single compact set meeting the supports of all measures in a Cauchy sequence.

\begin{theorem}[{Uniform tightness, Villani \cite[Lemma~6.14, $p=1$]{VillaniTransport}}]\label{lit:tightness}
Let
$\MetricSpace{Y}{s}$
be a nonempty complete separable metric space.
Let
$\set{\mu_i}_{i\in\Nzero}$
be a sequence in
$\yowassp{Y}$.
If
$\set{\mu_i}_{i\in\Nzero}$
is Cauchy with respect to
$\yowasdis{s}$,
then for every
$\varepsilon>0$
there exists a compact set
$K\subseteq Y$
such that for all
$i$
we have
$\mu_i(Y\setminus K)\le\varepsilon$.
\end{theorem}

\begin{lemma}\label{lem:compact-roots}
Let
$q$
be a complete metric on
$A$
and let
$\set{\mu_i}_{i\in\Nzero}$
be a Cauchy sequence in
$\FiniteSupportProbabilities{A}$
with respect to
$\yowasdis{q}$.
Then for every
$0<\varepsilon<1$
there exists a compact subset
$K$
of
$\MetricSpace{A}{q}$
such that for all
$i$
we have
$\mu_i(K)\ge1-\varepsilon$.
\end{lemma}
\begin{proof}
The space
$Y=\cl_{\MetricSpace{A}{q}}\bigl(\bigcup_{i\in\Nzero}\supp(\mu_i)\bigr)$
is separable as the closure of a countable set and complete as a closed subspace of
$\MetricSpace{A}{q}$.
Each
$\mu_i$
has finite support and hence a finite moment of order
$1$.
For
$i,j\in\Nzero$,
every plan between
$\mu_i$
and
$\mu_j$
is concentrated on
$\supp(\mu_i)\times\supp(\mu_j)\subseteq Y^2$.
Hence
$\yowasdis{q\restr Y^2}(\mu_i,\mu_j)=\yowasdis{q}(\mu_i,\mu_j)$,
where on the left we regard the measures as measures on
$Y$.
Thus \NamedRef{Theorem}{lit:tightness} applies and we obtain the required compact set
$K\subseteq Y$.
\end{proof}

\begin{corollary}\label{lem:dominant-roots}
Let
$\MetricSpace{A}{q}$
be a metric space and let
$N\ge1$
be an integer.
Let
$\set{\mu_j}_{j\in\Nzero}$
be a Cauchy sequence in
$\FiniteSupportProbabilities{A}$
with respect to
$\yowasdis{q}$.
If each support contains at most
$N$
points,
then for every choice of
$\set{a_j}_{j\in\Nzero}$
satisfying
$\mu_j(a_j)\ge1/N$
the set
$\set{a_j\mid j\in\Nzero}$
is totally bounded.
\end{corollary}
\begin{proof}
Since each
$\mu_j$
has total mass
$1$,
we can choose a point
$a_j$
of mass at least
$1/N$.
In the completion of
$\MetricSpace{A}{q}$
apply \NamedRef{Lemma}{lem:compact-roots} with
$0<\varepsilon<1/N$
to obtain a compact set
$K$
such that for all
$j$
we have
$\mu_j(K)\ge1-\varepsilon$.
If
$a_j\notin K$,
then
$\mu_j(a_j)\le1-\mu_j(K)<1/N$.
Thus every
$a_j$
belongs to
$K$
and hence
$\set{a_j\mid j\in\Nzero}$
is totally bounded.
\end{proof}

\subsection{Probability measures supported on a closed subset}\label{subsec:local-measures}
We first construct a partition of unity outside
$A$
and use the values of its functions as masses at points of
$A$.
\begin{theorem}[{Whitney--Dugundji partition, Ishiki \cite[Theorem~3.2, $k=0$]{IshikiIsometricExtensor}}]\label{lit:whitney}
Let
$\MetricSpace{X}{d}$
be a metric space and let
$A$
be a nonempty closed subset of
$X$.
Put
$\DistToA(x)=\dist_d(x,A)$.
On
$X\setminus A$
there exist a locally finite open cover
$\WhitneyCover$
and a continuous partition of unity
$\set{\varphi_O}_{O\in\WhitneyCover}$
such that for each
$O$
we can choose
$y_O\in X\setminus A$
and
$a_O\in A$
satisfying
\[
 O\subseteq \yoopenball{y_O}{\DistToA(y_O)/4}{d},\qquad
 d(y_O,a_O)\le 5\DistToA(y_O)/4.
\]
For each
$O$
we have
$\set{x\in X\setminus A\mid\varphi_O(x)>0}\subseteq O$.
\end{theorem}

\begin{lemma}\label{lem:local-probabilities}
Let
$\MetricSpace{X}{d}$
be a metric space and let
$A$
be a nonempty closed subset of
$X$.
Put
$\DistToA(x)=\dist_d(x,A)$.
Then there exists a map
$X\to\FiniteSupportProbabilities{A}$,
$x\mapsto\PointMeasure{x}$,
such that
$\PointMeasure{a}=\DiracProbability_a$
for every
$a\in A$.
For all
$x\in X$
and
$b\in\supp(\PointMeasure{x})$
the following estimate holds with
$\SupportBound=2$.
\begin{equation}\label{eq:support-locality}
 d(x,b)\leq \SupportBound\DistToA(x).
\end{equation}
On
$X\setminus A$
the measure
$\PointMeasure{x}$
is locally a convex combination of finitely many fixed Dirac measures with continuous weights.
For every
$q\in\CPM(A)$
the map
$x\mapsto\PointMeasure{x}$
is continuous with respect to
$\yowasdis{q}$.
\end{lemma}
\begin{proof}
For
$a\in A$
put
$\PointMeasure{a}=\DiracProbability_a$.
If
$A=X$,
this defines the required map.
Otherwise take the partition
$\set{\varphi_O}_{O\in\WhitneyCover}$
and the points
$y_O,a_O$
of \NamedRef{Theorem}{lit:whitney}.
For
$x\in X\setminus A$
put
\[
 \PointMeasure{x}=\sum_{O\in\WhitneyCover}\varphi_O(x)\DiracProbability_{a_O}.
\]
If
$\varphi_O(x)>0$,
then by \NamedRef{Theorem}{lit:whitney} we have
$d(x,y_O)<\DistToA(y_O)/4$
and
$d(y_O,a_O)\le5\DistToA(y_O)/4$.
Since
$\DistToA(x)>3\DistToA(y_O)/4$,
we obtain
$d(x,a_O)\le2\DistToA(x)$.

Fix
$q\in\CPM(A)$.
Continuity on
$X\setminus A$
follows from local finiteness and \eqref{eq:finite-mass-change}.
As
$x\to a\in A$,
for every
$b\in\supp(\PointMeasure{x})$
we have
$d(a,b)\le d(a,x)+\SupportBound\DistToA(x)$.
By continuity of
$q(a,\cdot)$,
the maximum of
$q(a,b)$
over the support tends to zero.
Using the unique transport plan,
we obtain
\[
 \yowasdis{q}(\DiracProbability_a,\PointMeasure{x})=\sum_{b\in\supp(\PointMeasure{x})}q(a,b)\PointMeasure{x}(b)
 \le\max_{b\in\supp(\PointMeasure{x})}q(a,b)\longrightarrow0.
\]
Thus
$x\mapsto\PointMeasure{x}$
is continuous at
$a$
as well.
\end{proof}

We now use \NamedRef{Lemmas}{lem:compact-roots} and \ref{lem:local-probabilities} to prove that the operator in \NamedRef{Theorem}{lit:isometric-extensor} can preserve completeness.
\begin{proof}[\hypertarget{proof:initial-completeness}{}Proof of \NamedRef{Theorem}{lit:isometric-extensor} (completeness)]
Assume that
$X$
is completely metrizable and let
$q\in\Met(A)$
be complete.
In the construction in \cite[Section~4, pp.~22--24, p.~31]{IshikiIsometricExtensor},
let
$w$
be the complete compatible metric on
$X$
chosen for the equivalence class containing
$q$.
For
$x\in X$
put
$\DistToA(x)=\dist_w(x,A)$.
Use the partition in that construction to define
$\PointMeasure{x}$
as in the proof of \NamedRef{Lemma}{lem:local-probabilities} with
$d=w$.
Thus
$\PointMeasure{x}$
is the measure denoted by
$H(x,0)$
in the cited paper.
The output metric
$\InitialPart(q)$
is a sum of nonnegative terms.
For each
$k\in\Nzero$
the term indexed by
$k$
has weight
$2^{-k-1}$.
The term with
$k=0$
therefore yields,
for all
$x,y\in X$,
\[
 \tfrac12\yowasdis{q}(\PointMeasure{x},\PointMeasure{y})\le \InitialPart(q)(x,y).
\]

Take a sequence
$\set{x_i}_{i\in\Nzero}$
that is Cauchy with respect to
$\InitialPart(q)$.
If
$\liminf_{i\to\infty}\DistToA(x_i)>0$,
then by discarding finitely many initial terms we may assume that
$\inf_i\DistToA(x_i)>0$.
By \cite[proof of Proposition~4.9,
Case~1,
p.~30]{IshikiIsometricExtensor},
the sequence is Cauchy with respect to
$w$.
It converges in
$\MetricSpace{X}{w}$
and hence also in
$\MetricSpace{X}{\InitialPart(q)}$,
since the metrics induce the same topology.

If
$\liminf_{i\to\infty}\DistToA(x_i)=0$,
take a subsequence
$\set{x_{i_j}}_{j\in\Nzero}$
such that
$\DistToA(x_{i_j})\to0$.
Since
$\yowasdis{q}(\PointMeasure{x_i},\PointMeasure{x_j})\le 2\InitialPart(q)(x_i,x_j)\to0$
as
$i,j\to\infty$,
the sequence
$\set{\PointMeasure{x_i}}_{i\in\Nzero}$
is Cauchy with respect to
$\yowasdis{q}$.
Apply \NamedRef{Lemma}{lem:compact-roots} with
$\varepsilon=1/2$
to obtain a compact set
$K\subseteq A$
meeting every support
$\supp(\PointMeasure{x_i})$.
For each
$j$
choose
$b_j\in K\cap\supp(\PointMeasure{x_{i_j}})$.
By \eqref{eq:support-locality} we have
\[
 w(x_{i_j},b_j)\le 2\DistToA(x_{i_j})\to0.
\]
The set
$K$
is compact for
$w\restr A^2$
since
$q$
and
$w\restr A^2$
induce the same topology.
Choose a subsequence
$\set{b_{j_k}}_{k\in\Nzero}$
converging to
$b\in K$.
Then
\[
 w(x_{i_{j_k}},b)\le w(x_{i_{j_k}},b_{j_k})+w(b_{j_k},b)\to0.
\]
By compatibility,
$\InitialPart(q)(x_{i_{j_k}},b)\to0$.
Since
$\set{x_i}_{i\in\Nzero}$
is Cauchy for
$\InitialPart(q)$,
we conclude that
$\InitialPart(q)(x_i,b)\to0$.
\end{proof}

We use the following covering property to obtain a uniform bound on the cardinalities of the supports.

\begin{definition}[{Lang and Schlichenmaier, \cite[Definition~1.1]{LangSchlichenmaier}}]\label{def:nagata}
Let
$n\ge0$
be an integer.
We say that a metric space
$\MetricSpace{X}{d}$
has \emph{Nagata dimension} at most
$n$
if there exists
$c>0$
such that for each
$s>0$
the space
$\MetricSpace{X}{d}$
admits a cover by sets of diameter at most
$cs$
such that every subset of diameter at most
$s$
meets at most
$n+1$
members of the cover.
We call
$c$
a \emph{covering constant} and a cover satisfying these two conditions a \emph{Nagata cover} at scale
$s$.
\end{definition}

\begin{theorem}[{Whitney cover, Basso \cite[Proposition~3.1, $r=2$]{BassoExplicit}}]\label{lit:basso}
Let
$\MetricSpace{X}{d}$
be a metric space and let
$A$
be a nonempty closed subset of
$X$.
Put
$\AnchorRestriction=d\restr A^2$.
If
$\MetricSpace{A}{\AnchorRestriction}$
has Nagata dimension at most
$n$
with covering constant
$c$,
then there exists a cover
$\set{B_i}_{i\in\IndexSet}$
of
$X\setminus A$
such that,
putting
$r_i=\dist_d(B_i,A)>0$,
we have
\[
 \diam_d(B_i)\le 6(1+c)r_i,\qquad
 \sup_{x\in B_i}\DistToA(x)\le 9r_i/4,
\]
and for each
$x\in X\setminus A$
the inequality
$\dist_d(x,B_i)<r_i/16$
holds for at most
$3(n+1)$
indices
$i$.
\end{theorem}

\begin{theorem}[{Lang and Schlichenmaier \cite[Theorem~1.4]{LangSchlichenmaier}}]\label{lit:lang}
Let
$n\in\Nzero$,
let
$\MetricSpace{X}{d}$
be a metric space of Nagata dimension at most
$n$
and let
$\MetricSpace{Y}{e}$
be a nonempty complete metric space.
Assume that for every integer
$0\le k<n$
there exists a constant
$c_k>0$
such that for every
$L\ge0$
each
$L$-Lipschitz
map from the unit sphere
$\mathbb{S}^k$
into
$Y$
extends to a
$c_k L$-Lipschitz
map on the closed unit ball
$\mathbb{B}^{k+1}$.
Then there exists a constant
$C>0$
with the following property.
For every
$Z\subseteq X$
and
$L\ge0$,
each
$L$-Lipschitz
map
$Z\to Y$
extends to a
$CL$-Lipschitz
map on
$X$.
\end{theorem}

In \NamedRef{Theorem}{lit:basso} the covering constant pertains to the closed subset.
In the next proposition we use a covering constant
$c\ge1$
for the ambient space.
Following the decomposition into annuli in the proof of \NamedRef{Theorem}{lit:lang} (\cite[proof of Theorem~1.4]{LangSchlichenmaier}),
we estimate the size and location of the supports and the transport distance.

\begin{proposition}\label{prop:probability-map}
Let
$\MetricSpace{X}{d}$
be a proper metric space of Nagata dimension at most
$n$
with covering constant
$c\ge1$.
Let
$A$
be a nonempty closed subset of
$X$
and put
$\AnchorRestriction=d\restr A^2$
and
$\DistToA(x)=\dist_d(x,A)$.
Then there exists a map
$X\to\FiniteSupportProbabilities{A}$,
$x\mapsto\PointMeasure{x}$,
with the following properties,
where the constants are
\[
 N=2(n+1),\qquad \SupportBound=\frac{8c+17}{7},\qquad
 \MeasureLip=\max\set{96N(\SupportBound+1),17\SupportBound+1}.
\]

\begin{conditions}{N}
\item\label{item:nagata-dirac} For
$a\in A$
we have
$\PointMeasure{a}=\DiracProbability_a$.
\item\label{item:nagata-support} For every
$x\in X$
we have
$\Card(\supp(\PointMeasure{x}))\le N$,
and for every
$a\in\supp(\PointMeasure{x})$
we have
$d(x,a)\le \SupportBound\DistToA(x)$.
\item\label{item:nagata-lip} For all
$x,y\in X$
we have
$\yowasdis{\AnchorRestriction}(\PointMeasure{x},\PointMeasure{y})\le \MeasureLip d(x,y)$.
\item\label{item:nagata-continuous} On
$X\setminus A$
the measure
$\PointMeasure{x}$
is locally a convex combination of finitely many fixed Dirac measures with continuous weights.
For every
$q\in\CPM(A)$
the map
$x\mapsto\PointMeasure{x}$
is continuous with respect to
$\yowasdis{q}$.
\end{conditions}
\end{proposition}
\begin{proof}
If
$A=X$,
put
$\PointMeasure{x}=\DiracProbability_x$.
Assume that
$A\ne X$.
For each
$j\in\Z$
choose a Nagata cover
$\NagataCover{j}$
at scale
$2^j$.
For
$j\in\Z$
and
$W\in\NagataCover{j}$
put
\[
 D_{(j,W)}=W\cap\set{x\in X\mid 2^j\le\DistToA(x)\le2^{j+1}}.
\]
Let
$\IndexSet$
be the set of pairs
$(j,W)$
for which
$D_{(j,W)}\ne\EmptySet$.
For each
$i=(j,W)\in\IndexSet$
write
$s=2^j$
and put
$O_i=\set{x\in X\mid\dist_d(x,D_i)<s/8}$.
Since
$\DistToA$
is
$1$-Lipschitz,
for
$x\in O_i$
we have
\[
 7s/8<\DistToA(x)<17s/8.
\]
Since
$17/7<4$,
at most two scales contribute at any point
$x$.
At a fixed scale a ball of radius
$s/8$
meets at most
$n+1$
of the sets
$O_i$.
Indeed,
if the center is
$u$
and
$O_i\cap\yoopenball{u}{s/8}{d}\ne\EmptySet$,
then
$D_i$
meets
$\yoopenball{u}{s/4}{d}$.
The open ball of radius
$s/4$
has diameter at most
$s/2$
and hence meets at most
$n+1$
members of
$\NagataCover{j}$.
Thus the multiplicity over all scales is at most
$N$.
Near each point outside
$A$
only finitely many scales occur.
At each scale
$s$
an open ball of radius
$s/8$
meets only finitely many sets
$O_i$.
Hence the open cover
$\set{O_i}_{i\in\IndexSet}$
is locally finite on
$X\setminus A$.

For
$x\in X$
and
$i\in\IndexSet$
put
$\psi_i(x)=\dist_d(x,X\setminus O_i)$
and
$\psi(x)=\sum_{i\in\IndexSet}\psi_i(x)$.
Each
$x\notin A$
belongs to some
$D_i$
at a scale satisfying
$s\le\DistToA(x)\le2s$,
so
$\psi(x)\ge s/8\ge\DistToA(x)/16$.
For each
$D_i$
take
$z_i\in D_i$
and use properness to choose a point
$a_i\in A$
nearest to
$z_i$.
For each
$i\in\IndexSet$
put
$\varphi_i=\psi_i/\psi$
on
$X\setminus A$.
For
$x\in X\setminus A$
and
$a\in A$
define
\[
 \PointMeasure{x}=\sum_{i\in\IndexSet}\varphi_i(x)\DiracProbability_{a_i},\qquad \PointMeasure{a}=\DiracProbability_a.
\]
If
$x\in O_i$,
then
$\diam_d(D_i)\le cs$
implies
$d(x,a_i)\le(c+17/8)s\le \SupportBound\DistToA(x)$.
The multiplicity bound implies
$\Card(\supp(\PointMeasure{x}))\le N$.
This proves \ref{item:nagata-dirac} and \ref{item:nagata-support}.

We prove \ref{item:nagata-continuous}.
Let
$q\in\CPM(A)$.
On
$X\setminus A$
local finiteness implies that
$\PointMeasure{x}$
is locally a sum of finitely many fixed atoms with continuous weights.
By \eqref{eq:finite-mass-change} the map
$x\mapsto\PointMeasure{x}$
is continuous with respect to
$\yowasdis{q}$.
As
$x\to a\in A$,
for every
$b\in\supp(\PointMeasure{x})$
we have
$d(a,b)\le(1+\SupportBound)d(a,x)$.
Thus by continuity of
$q(a,\cdot)$
we obtain
\[
 \yowasdis{q}(\PointMeasure{x},\DiracProbability_a)
 \le\max_{b\in\supp(\PointMeasure{x})}q(a,b)\longrightarrow0.
\]

Finally we prove \ref{item:nagata-lip}.
Take distinct points
$x,y\in X$
and put
$t=d(x,y)$.
If
$t\le\DistToA(x)/8$,
then
$x,y\notin A$
and at most
$2N$
weights are positive at one or both of
$x,y$.
For each
$i\in\IndexSet$
write
$\varphi_i(x)-\varphi_i(y)$
as
\[
 \frac{\psi_i(x)-\psi_i(y)}{\psi(x)}
 +\varphi_i(y)\frac{\psi(y)-\psi(x)}{\psi(x)}.
\]
Since
$\sum_{i\in\IndexSet}\varphi_i(y)=1$
and each
$\psi_i$
is
$1$-Lipschitz,
we have
\[
 \sum_{i\in\IndexSet}\abs{\varphi_i(x)-\varphi_i(y)}
 \le \frac{2}{\psi(x)}\sum_{i\in\IndexSet}\abs{\psi_i(x)-\psi_i(y)}
 \le \frac{64Nt}{\DistToA(x)}.
\]
By
$\DistToA(y)\le9\DistToA(x)/8$
and the support estimate,
the union of the two supports has diameter at most
$3(\SupportBound+1)\DistToA(x)$.
Combining the weights corresponding to the same point
$a_i$
does not increase the sum of the absolute differences of the masses.
Hence \eqref{eq:finite-mass-change} implies
$\yowasdis{\AnchorRestriction}(\PointMeasure{x},\PointMeasure{y})\le96N(\SupportBound+1)t$.

If
$t>\DistToA(x)/8$,
then
$\DistToA(x)<8t$
and
$\DistToA(y)<9t$.
For any
$a\in\supp(\PointMeasure{x})$
and
$b\in\supp(\PointMeasure{y})$
the triangle inequality yields
$d(a,b)\le\SupportBound\DistToA(x)+t+\SupportBound\DistToA(y)\le(17\SupportBound+1)t$.
Since every transport plan has total mass
$1$,
we obtain
$\yowasdis{\AnchorRestriction}(\PointMeasure{x},\PointMeasure{y})\le(17\SupportBound+1)t$.
The larger of the two bounds is
$\MeasureLip t$.
\end{proof}
\section{Auxiliary operators preserving metric properties}\label{sec:auxiliary}
Let
$\MetricSpace{X}{d}$
be a proper metric space and let
$A$
be a nonempty closed subset of
$X$.
Fix the probability measures in \NamedRef{Lemma}{lem:local-probabilities}.
If
$\MetricSpace{X}{d}$
has finite Nagata dimension,
we may also use the measures in \NamedRef{Proposition}{prop:probability-map}.
In either case denote the constant in \eqref{eq:support-locality} by
$\SupportBound$
and put
$\AnchorRestriction=d\restr A^2$.
We say that an operator
$\PseudoExt$
is \emph{monotone} if
$q\le r$
pointwise implies
$\PseudoExt(q)\le \PseudoExt(r)$
pointwise.
We say that it is \emph{pointwise continuous} if it is continuous when the spaces of pseudometrics carry the topologies of pointwise convergence on
$A^2$
and
$X^2$,
respectively.

The probability measures control the behavior near
$A$.
To separate points outside the set,
we use a pseudometric for which the complement of a large closed ball has small diameter.
We add a bounded term depending on the distance to
$A$.
Both terms are totally bounded.
For
$t\ge0$
put
$\BoundedTransform(t)=t/(1+t)$.

\begin{lemma}\label{lem:exterior-separation}
Let
$\MetricSpace{X}{d}$
be a proper metric space and let
$A$
be a nonempty closed subset of
$X$.
Then there exists a bounded continuous pseudometric
$\SeparatorMetric$
on
$X$
such that
$\MetricSpace{X}{\SeparatorMetric}$
is totally bounded,
$\SeparatorMetric\restr A^2=0$
and for all
$x,y\in X$
we have
\[
 \abs{\BoundedTransform(\DistToA(x))-\BoundedTransform(\DistToA(y))}\leq \SeparatorMetric(x,y)\leq2d(x,y).
\]
For distinct points
$x,y$
at least one of which lies outside
$A$,
we have
$\SeparatorMetric(x,y)>0$.
For each
$x\notin A$
there exists
$r_x>0$
such that for every
$y\in X$,
if
$\SeparatorMetric(x,y)<r_x$,
then
$d(x,y)\le \SeparatorMetric(x,y)$.
\end{lemma}
\begin{proof}
Fix
$o\in A$.
For
$x,y\in X$
use the notation of \NamedRef{Lemma}{lem:collapse} and put
\[
 u(x)=\min\set{\DistToA(x),(2+d(o,x))^{-1}},\quad
 \SeparatorMetric(x,y)=\CollapseMetric{u}(x,y)+\abs{\BoundedTransform(\DistToA(x))-\BoundedTransform(\DistToA(y))}.
\]
The function
$u$
is the minimum of two
$1$-Lipschitz
functions and hence is
$1$-Lipschitz.
By \NamedRef{Lemma}{lem:collapse},
the function
$\CollapseMetric{u}$
is a continuous pseudometric satisfying
$\CollapseMetric{u}\le d$
and
$\CollapseMetric{u}\le1$.
Since
$u$
vanishes on
$A$
and is positive elsewhere,
$\CollapseMetric{u}$
vanishes on
$A^2$
and separates any two distinct points at least one of which lies outside
$A$.
Since
$\BoundedTransform$
takes values in
$[0,1)$
and both
$\BoundedTransform$
and
$\DistToA$
are nonexpansive,
$\abs{\BoundedTransform(\DistToA(x))-\BoundedTransform(\DistToA(y))}\le\min\set{1,d(x,y)}$.
This proves the bounds for
$\SeparatorMetric$.

For each
$t\ge0$
the closed ball
$\yoclosedball{o}{t}{d}$
is compact and its complement has diameter at most
$2/(2+t)$
with respect to
$\CollapseMetric{u}$.
Thus
$\MetricSpace{X}{\CollapseMetric{u}}$
is totally bounded.
The pullback under
$x\mapsto(x,\BoundedTransform(\DistToA(x)))$
of the sum pseudometric on
$\MetricSpace{X}{\CollapseMetric{u}}\times[0,1]$
is
$\SeparatorMetric$,
so
$\MetricSpace{X}{\SeparatorMetric}$
is totally bounded as well.

Let
$x\notin A$.
For
$y\in X$,
if
$\SeparatorMetric(x,y)<u(x)$,
then
$\CollapseMetric{u}(x,y)<u(x)\le u(x)+u(y)$
and hence
$\CollapseMetric{u}(x,y)=d(x,y)\le \SeparatorMetric(x,y)$.
Thus we may take
$r_x=u(x)$.
\end{proof}

Fix
$\SeparatorMetric$
as in \NamedRef{Lemma}{lem:exterior-separation}.
For
$q\in\CPM(A)$
and
$x,y\in X$
define
\begin{equation}\label{eq:probability-extensor}
 \TransportExt_q(x,y)=\yowasdis{q}(\PointMeasure{x},\PointMeasure{y})+\SeparatorMetric(x,y).
\end{equation}

\begin{proposition}\label{prop:probability-extensor}
The map
$\TransportExt\colon\MetricSpace{\CPM(A)}{\yometdis{A}}\to\MetricSpace{\CPM(X)}{\yometdis{X}}$,
$q\mapsto \TransportExt_q$,
is a monotone pointwise continuous isometric embedding extending each input and taking compatible metrics to compatible metrics.
\end{proposition}
\begin{proof}
Fix
$q\in\CPM(A)$.
Both terms in \eqref{eq:probability-extensor} are continuous pseudometrics.
For the transport cost this follows from continuity of
$x\mapsto\PointMeasure{x}$
and the triangle inequality for
$\yowasdis{q}$.
By \NamedRef{Lemma}{lem:transport},
for
$a,b\in A$
we have
$\TransportExt_q(a,b)=\yowasdis{q}(\DiracProbability_a,\DiracProbability_b)=q(a,b)$.
For all
$q,r\in\CPM(A)$
the term
$\SeparatorMetric$
cancels in the difference
$\TransportExt_q-\TransportExt_r$.
Thus by \eqref{eq:transport-parameter} we have
$\yometdis{X}(\TransportExt_q,\TransportExt_r)\le\yometdis{A}(q,r)$.
Restriction to
$A^2$
proves the reverse inequality.
Equality holds even when the inputs are at infinite distance.
For fixed
$x,y\in X$
the value of
$\yowasdis{q}(\PointMeasure{x},\PointMeasure{y})$
depends on only finitely many costs,
so monotonicity and pointwise continuity follow from \NamedRef{Lemma}{lem:cost-matrix}.

Let
$q\in\Met(A)$.
Two distinct points of
$A$
are separated by the restriction
$q$,
and any two distinct points at least one of which lies outside
$A$
are separated by
$\SeparatorMetric$.
By continuity of
$\TransportExt_q$,
every sequence converging with respect to
$d$
converges to the same point with respect to
$\TransportExt_q$.
Conversely,
take
$x\in X$
and a sequence
$\set{x_i}_{i\in\Nzero}$
such that
$\TransportExt_q(x,x_i)\to0$.
If
$x\notin A$,
then
$\SeparatorMetric(x,x_i)\to0$.
By \NamedRef{Lemma}{lem:exterior-separation},
for all sufficiently large
$i$
we have
$d(x,x_i)\le \SeparatorMetric(x,x_i)$
and hence
$d(x,x_i)\to0$.

Next let
$x=a\in A$.
For each
$y\in X$
choose a point
$b$
minimizing
$q(a,\cdot)$
on the finite set
$\supp(\PointMeasure{y})$.
The minimum is at most the average with respect to
$\PointMeasure{y}$
and
$b$
satisfies \eqref{eq:support-locality}.
Thus
\begin{equation}\label{eq:least-cost-root}
 q(a,b)\le \yowasdis{q}(\DiracProbability_a,\PointMeasure{y})\le \TransportExt_q(a,y),
 \qquad d(y,b)\le \SupportBound\DistToA(y).
\end{equation}
For
$y=x_i$
denote the chosen point by
$a_i$.
Since
$\TransportExt_q(a,x_i)\to0$,
we have
$q(a,a_i)\to0$
and hence by compatibility of
$q$
we obtain
$d(a_i,a)\to0$.
Moreover,
$\BoundedTransform(\DistToA(x_i))\le\SeparatorMetric(a,x_i)\le\TransportExt_q(a,x_i)$
implies
$\DistToA(x_i)\to0$.
Thus
\[
 d(x_i,a)\le \SupportBound\DistToA(x_i)+d(a_i,a)\longrightarrow0.
\]
This proves that
$\TransportExt_q$
is a compatible metric.
\end{proof}

\begin{corollary}\label{cor:probability-bounded}
The operator
$\TransportExt$
in \eqref{eq:probability-extensor} preserves boundedness and total boundedness.
\end{corollary}
\begin{proof}
Let
$q\in\CPM(A)$.
By \NamedRef{Lemma}{lem:cost-matrix} the cost is at most
$\diam_q(A)$
and by the definition of
$\SeparatorMetric$
we have
$\SeparatorMetric\le 2$.
Hence
$\TransportExt_q\le\diam_q(A)+2$.
If
$q$
is totally bounded,
then by \NamedRef{Lemmas}{lem:prob-totally-bounded} and \ref{lem:exterior-separation} both
$\MetricSpace{\FiniteSupportProbabilities{A}}{\yowasdis{q}}$
and
$\MetricSpace{X}{\SeparatorMetric}$
are totally bounded.
The pullback of the sum pseudometric on the product under
$x\mapsto(\PointMeasure{x},x)$
is
$\TransportExt_q$.
Thus
$\MetricSpace{X}{\TransportExt_q}$
is totally bounded.
\end{proof}

We next take the pointwise maximum of
$\TransportExt_q$
and
$\CollapseMetric{\DistToA}$
of \NamedRef{Lemma}{lem:collapse}.
For
$x\in X$
and
$a\in A$
we have
$\CollapseMetric{\DistToA}(x,a)=\DistToA(x)$.
Thus the maximum controls the distance to
$A$.

\begin{proposition}\label{prop:complete-proper-guard}
For
$q\in\CPM(A)$
put
$\GuardExt_q=\max\set{\TransportExt_q,\CollapseMetric{\DistToA}}$.
Then the map
$\GuardExt\colon\MetricSpace{\CPM(A)}{\yometdis{A}}\to\MetricSpace{\CPM(X)}{\yometdis{X}}$,
$q\mapsto \GuardExt_q$,
is a monotone pointwise continuous isometric embedding extending each input.
Its restriction to
$\Met(A)$
is a metric extension operator preserving completeness and properness.
\end{proposition}
\begin{proof}
Fix
$q\in\CPM(A)$.
Since
$\CollapseMetric{\DistToA}\restr A^2=0$,
we have
$\GuardExt_q\restr A^2=q$.
Taking the maximum with the fixed pseudometric
$\CollapseMetric{\DistToA}$
preserves the monotonicity and pointwise continuity in \NamedRef{Proposition}{prop:probability-extensor}.
For all
$q,r\in\CPM(A)$,
by restriction to
$A^2$
and by \NamedRef{Lemma}{lem:max-estimate} we obtain
\[
 \yometdis{A}(q,r)\le\yometdis{X}(\GuardExt_q,\GuardExt_r)
 \le\yometdis{X}(\TransportExt_q,\TransportExt_r)=\yometdis{A}(q,r).
\]
Thus
$\GuardExt$
is isometric.
If
$q\in\Met(A)$,
then
$\GuardExt_q\ge\TransportExt_q$
and \NamedRef{Lemma}{lem:domination} imply that
$\GuardExt_q$
is a compatible metric.

We first establish an estimate for closed balls used in both preservation arguments.
Fix
$a\in A$.
Let
$D\subseteq X$
and
$t\ge0$.
Assume that a compact set
$K\subseteq A$
satisfies the following conditions for every
$x\in D$.
\[
 \DistToA(x)\le t,\qquad \supp(\PointMeasure{x})\cap K\ne\EmptySet.
\]
Choose
$t_0\ge0$
such that
$K\subseteq\yoclosedball{a}{t_0}{d}$.
For each
$x\in D$
choose
$b\in\supp(\PointMeasure{x})\cap K$.
By \eqref{eq:support-locality} we have
\begin{equation}\label{eq:guard-near-compact}
 d(a,x)\le d(a,b)+d(b,x)\le t_0+\SupportBound\DistToA(x)\le t_0+\SupportBound t.
\end{equation}
Thus
$D\subseteq\yoclosedball{a}{t_0+\SupportBound t}{d}$
and this closed ball is compact by properness of
$d$.

Let
$q\in\Met(A)$
be complete and take a Cauchy sequence
$\set{x_n}_{n\in\Nzero}$
with respect to
$\GuardExt_q$.
Since
$\abs{\DistToA(x_n)-\DistToA(x_j)}\le \CollapseMetric{\DistToA}(x_n,x_j)\le \GuardExt_q(x_n,x_j)$,
the sequence
$\set{\DistToA(x_n)}_{n\in\Nzero}$
is Cauchy and hence
$t=\sup_{n\in\Nzero}\DistToA(x_n)<\infty$.
Moreover,
$\yowasdis{q}(\PointMeasure{x_n},\PointMeasure{x_j})\le \GuardExt_q(x_n,x_j)$.
Applying \NamedRef{Lemma}{lem:compact-roots} with
$\varepsilon=1/2$,
we obtain a compact set
$K\subseteq A$
such that for all
$n$
we have
$\PointMeasure{x_n}(K)\ge1/2$.
Thus
$K$
meets the support of each
$\PointMeasure{x_n}$.
By \eqref{eq:guard-near-compact},
the set
$D=\set{x_n\mid n\in\Nzero}$
lies in a compact closed ball.
Hence some subsequence
$\set{x_{n_j}}_{j\in\Nzero}$
converges with respect to
$d$
to a point
$x\in X$.
By compatibility,
$\GuardExt_q(x_{n_j},x)\to0$.
By the Cauchy condition and the inequality
\[
 \GuardExt_q(x_n,x)\le\GuardExt_q(x_n,x_{n_j})+\GuardExt_q(x_{n_j},x),
\]
we obtain
$\GuardExt_q(x_n,x)\to0$.

Next let
$q\in\Met(A)$
be proper.
Let
$t\ge0$
and put
$D=\yoclosedball{a}{t}{\GuardExt_q}$
and
$K=\yoclosedball{a}{t}{q}$.
Then
$K$
is compact.
For each
$x\in D$
we have
$\DistToA(x)=\CollapseMetric{\DistToA}(a,x)\le t$.
By \eqref{eq:least-cost-root} there exists a point
$b$
satisfying
\[
 q(a,b)\le\TransportExt_q(a,x)\le\GuardExt_q(a,x)\le t.
\]
Here
$b\in\supp(\PointMeasure{x})$.
Thus
$b\in K$.
By \eqref{eq:guard-near-compact},
the set
$D$
lies in a compact closed ball in
$\MetricSpace{X}{d}$.
Since
$d$
and
$\GuardExt_q$
induce the same topology,
$D$
is closed and hence compact.
For every
$x\in X$
and
$s\ge0$
the triangle inequality implies
\[
 \yoclosedball{x}{s}{\GuardExt_q}
 \subseteq \yoclosedball{a}{\GuardExt_q(a,x)+s}{\GuardExt_q}.
\]
The ball on the left is a closed subset of the compact ball on the right.
Hence
$\GuardExt_q$
is proper.
\end{proof}

\subsection{Proof of Theorem~\ref*{thm:calibrated-upgrade} (finite Nagata dimension)}\label{subsec:proof-calibrated}
If
$\MetricSpace{X}{d}$
has finite Nagata dimension,
we can choose the measures so that the image
$\GuardExt_{\AnchorRestriction}$
of the restriction
$\AnchorRestriction=d\restr A^2$
is bounded above by a constant multiple of the anchor
$d$.

\begin{lemma}\label{lem:guard-bound}
If we use the measures of \NamedRef{Proposition}{prop:probability-map},
then for
$\AnchorRestriction=d\restr A^2$
we have
\begin{equation}\label{eq:guard-anchor-bound}
 \GuardExt_{\AnchorRestriction}\le \GuardBound d,\qquad \GuardBound=\MeasureLip+2.
\end{equation}
\end{lemma}
\begin{proof}
For all
$x,y\in X$
we have
$\yowasdis{\AnchorRestriction}(\PointMeasure{x},\PointMeasure{y})\le \MeasureLip d(x,y)$.
Since
$\SeparatorMetric\le2d$,
it follows that
$\TransportExt_{\AnchorRestriction}\le(\MeasureLip+2)d$.
Moreover,
$\CollapseMetric{\DistToA}\le d$,
so
$\GuardExt_{\AnchorRestriction}=\max\set{\TransportExt_{\AnchorRestriction},\CollapseMetric{\DistToA}}\le \GuardBound d$.
\end{proof}

By \eqref{eq:guard-anchor-bound} we have
$\GuardBound^{-1}\GuardExt_{\AnchorRestriction}\le d$.
This allows us to modify a prescribed operator fixing the anchor
$d$
so that it preserves completeness and properness.

\begin{theorem}\label{thm:calibrated-upgrade}
Let
$\MetricSpace{X}{d}$
be a proper metric space of finite Nagata dimension and let
$A$
be a nonempty closed subset of
$X$.
Let
$\GuardExt$
and
$\GuardBound$
be as in \NamedRef{Lemma}{lem:guard-bound}.
If a metric extension operator
$\MetricExt$
fixing
$d$
satisfies \eqref{eq:operator-bound} for some
$L\ge1$,
then the map defined for
$q\in\Met(A)$
by
\[
 \NagataExt(q)=\max\set{\MetricExt(q),\GuardBound^{-1}\GuardExt_q}
\]
is a metric extension operator fixing
$d$
and preserving completeness and properness with the same bound
$L$.
Moreover,
if
$\MetricExt$
is monotone,
then so is
$\NagataExt$,
and if
$\MetricExt$
is pointwise continuous,
then so is
$\NagataExt$.
\end{theorem}
\begin{proof}
Fix
$q\in\Met(A)$.
The inequality
$\GuardBound\ge1$
and the fact that
$\GuardExt_q$
extends
$q$
imply
$\NagataExt(q)\restr A^2=\max\set{q,\GuardBound^{-1}q}=q$.
By
$\NagataExt(q)\ge\MetricExt(q)$
and \NamedRef{Lemma}{lem:domination},
the metric
$\NagataExt(q)$
is compatible.
By \eqref{eq:guard-anchor-bound} we have
$\NagataExt(\AnchorRestriction)=\max\set{d,\GuardBound^{-1}\GuardExt_{\AnchorRestriction}}=d$.
Since
$\GuardExt$
is isometric,
it follows from \NamedRef{Lemma}{lem:max-estimate} that for all
$q,r\in\Met(A)$
we have
\[
 \yometdis{X}(\NagataExt(q),\NagataExt(r))
 \le \max\set{L,\GuardBound^{-1}}\yometdis{A}(q,r)=L\yometdis{A}(q,r).
\]
By \NamedRef{Proposition}{prop:complete-proper-guard} the map
$q\mapsto\GuardBound^{-1}\GuardExt_q$
preserves completeness and properness.
Since
$\NagataExt(q)\ge\GuardBound^{-1}\GuardExt_q$,
it follows from \NamedRef{Corollary}{cor:domination-preserves} that
$\NagataExt$
also preserves completeness and properness.
Moreover,
$\GuardExt$
is monotone and pointwise continuous.
Multiplication by a positive constant and the maximum operation are continuous and preserve order.
Thus if
$\MetricExt$
is monotone,
then so is
$\NagataExt$,
and if
$\MetricExt$
is pointwise continuous,
then so is
$\NagataExt$.
\end{proof}
\subsection{Bounded metrics and preservation of total boundedness}\label{subsec:bounded-inputs}
Let
$\MetricSpace{X}{d}$
be a proper metric space and let
$A$
be a noncompact closed subspace.
No bounded complete compatible metric on
$A$
can be totally bounded.
We use this fact to choose a truncation level depending on the distance from the input to the set of totally bounded pseudometrics.

Denote by
$\yocpmbd{A}$
the set of bounded members of
$\CPM(A)$
and by
$\TBLocus$
the set of all
$q\in\yocpmbd{A}$
for which
$\MetricSpace{A}{q}$
is totally bounded.
The zero pseudometric belongs to
$\TBLocus$.

\begin{lemma}\label{lem:tb-locus}
The set
$\TBLocus$
is closed in
$\MetricSpace{\yocpmbd{A}}{\yometdis{A}}$.
\end{lemma}
\begin{proof}
Let
$q\in\cl(\TBLocus)$
and take
$\varepsilon>0$.
Choose
$r\in\TBLocus$
such that
$\yometdis{A}(q,r)<\varepsilon/2$
and take a finite
$\varepsilon/2$-net
$F$
in
$\MetricSpace{A}{r}$.
For each
$a\in A$
choose
$b\in F$
such that
$r(a,b)<\varepsilon/2$.
Then
$q(a,b)\le r(a,b)+\yometdis{A}(q,r)<\varepsilon$.
Thus
$F$
is a finite
$\varepsilon$-net
in
$\MetricSpace{A}{q}$
and hence
$q\in\TBLocus$.
\end{proof}

For a bounded input
$q\in\yocpmbd{A}$
define the distance to
$\TBLocus$
and the truncation level by
\begin{equation}\label{eq:tb-cutoff}
 \TBDistance(q)=\dist_{\yometdis{A}}(q,\TBLocus),\qquad \TBCutoff(q)=\min\set{1,\TBDistance(q)}.
\end{equation}
Both
$\TBDistance$
and
$\TBCutoff$
are
$1$-Lipschitz
and by \NamedRef{Lemma}{lem:tb-locus} we have
$\TBCutoff(q)=0$
if and only if
$q\in\TBLocus$.

Take
$\TransportExt$
as in \NamedRef{Proposition}{prop:probability-extensor}.
Since
$d$
is proper and hence complete,
we may choose an isometric extension operator
$\InitialExt$
as in \NamedRef{Lemma}{lem:isometric-input} preserving completeness of compatible metrics.
For each
$q\in\yocpmbd{A}$
define
\begin{equation}\label{eq:bounded-operator}
 \BoundedExt(q)=\max\set{\TransportExt_q,\min\set{\TBCutoff(q),\InitialExt(q)}}.
\end{equation}
The inner minimum truncates the values of
$\InitialExt(q)$
at the single number
$\TBCutoff(q)$.

\begin{proposition}\label{prop:bounded-operator}
The map
$\BoundedExt\colon\yocpmbd{A}\to\yocpmbd{X}$
in \eqref{eq:bounded-operator} is an isometric embedding extending each input.
It takes bounded compatible metrics to compatible metrics and preserves boundedness,
total boundedness,
completeness and properness.
\end{proposition}
\begin{proof}
For each
$q\in\yocpmbd{A}$
put
$\BoundedTruncation{q}=\min\set{\TBCutoff(q),\InitialExt(q)}$.
By \NamedRef{Lemma}{lem:truncation} and \NamedRef{Proposition}{prop:probability-extensor},
both
$\BoundedTruncation{q}$
and
$\TransportExt_q$
are continuous pseudometrics.
On
$A^2$
we have
$\BoundedTruncation{q}\le q=\TransportExt_q$,
so
$\BoundedExt(q)\restr A^2=q$.
The output is bounded since
$\BoundedExt(q)\le\max\set{\diam_q(A)+2,1}$.
If
$q$
is a compatible metric,
then so is
$\TransportExt_q$.
By
$\BoundedExt(q)\ge\TransportExt_q$
and \NamedRef{Lemma}{lem:domination} we conclude that
$\BoundedExt(q)$
is a compatible metric.

The minimum of two real numbers is a
$1$-Lipschitz
function of the pair with respect to the maximum norm.
Thus for
$q,r\in\yocpmbd{A}$
we have
\begin{equation}\label{eq:bounded-truncation}
 \yometdis{X}(\BoundedTruncation{q},\BoundedTruncation{r})\leq\max\set{\abs{\TBCutoff(q)-\TBCutoff(r)},\yometdis{X}(\InitialExt(q),\InitialExt(r))}\leq \yometdis{A}(q,r).
\end{equation}
Estimating the difference of the maxima in \eqref{eq:bounded-operator} by \eqref{eq:bounded-truncation} and \NamedRef{Proposition}{prop:probability-extensor},
we obtain
\[
 \yometdis{X}(\BoundedExt(q),\BoundedExt(r))\le\yometdis{A}(q,r).
\]
Restricting
$\BoundedExt(q)$
and
$\BoundedExt(r)$
to
$A^2$
proves the reverse inequality.

If
$q$
is totally bounded,
then
$\TBCutoff(q)=0$
and hence
$\BoundedExt(q)=\TransportExt_q$
is totally bounded by \NamedRef{Corollary}{cor:probability-bounded}.
If
$q$
is a complete compatible metric,
then noncompactness of
$A$
precludes total boundedness of
$q$.
Thus
$\TBCutoff(q)>0$.
By \NamedRef{Lemma}{lem:truncation},
the metric
$\BoundedTruncation{q}$
is complete and compatible.
By
$\BoundedExt(q)\ge\BoundedTruncation{q}$
and \NamedRef{Corollary}{cor:domination-preserves},
the metric
$\BoundedExt(q)$
is complete as well.
For a bounded proper compatible metric,
$A$
itself would be a compact closed ball.
Since
$A$
is noncompact,
it admits no such metric.
\end{proof}
\section{Simultaneous preservation of four metric properties}\label{sec:assembly}
We now combine the operators
$\BoundedExt$
and
$\GuardExt$
of Section~\ref{sec:auxiliary}.
We use
$\BoundedExt$
for bounded inputs and
$\GuardExt$
to preserve completeness and properness for unbounded inputs.
To fix an arbitrary anchor we must also control the extension of its restriction to
$A$.

\subsection{Proof of Theorem~\ref*{thm:all-four} (the case of a proper metric space)}\label{subsec:proof-all-four}
We prove that \ref{item:existence} implies \ref{item:criterion} and construct the two operators in \ref{item:unanchored} and \ref{item:anchored} under \ref{item:criterion}.
\begin{proof}[Proof of \NamedRef{Theorem}{thm:all-four}]
Each of \ref{item:unanchored} and \ref{item:anchored} implies \ref{item:existence}.
Assume \ref{item:existence}.
If
$A$
is compact,
then a bounded proper compatible metric on
$A$
extends to a bounded proper compatible metric on
$X$.
Thus
$X$
is compact.
This proves \ref{item:criterion}.

Conversely,
assume \ref{item:criterion}.
If
$X$
is compact,
then so is the closed subset
$A$.
All compatible input and output metrics have the four properties.
Thus for \ref{item:unanchored} we can use the restriction of
$\TransportExt$
in \NamedRef{Proposition}{prop:probability-extensor} and for \ref{item:anchored} we can use the operator of \NamedRef{Theorem}{thm:anchored-two}.

In the remaining case
$X$
is noncompact.
By \ref{item:criterion},
the set
$A$
is also noncompact.
We first prove \ref{item:unanchored}.
Using the operators of \NamedRef{Propositions}{prop:bounded-operator} and \ref{prop:complete-proper-guard},
for each
$q\in\CPM(A)$
define
\begin{equation}\label{eq:unanchored-branches}
 \FourExt(q)=
 \begin{cases}
 \BoundedExt(q),& q\text{ is bounded},\\
 \GuardExt_q,& q\text{ is unbounded}
 \end{cases}.
\end{equation}
Both
$\BoundedExt$
and
$\GuardExt$
are isometric.
If
$q$
is bounded and
$r$
is unbounded,
then restriction to
$A^2$
implies
$\infty=\yometdis{A}(q,r)\le\yometdis{X}(\BoundedExt(q),\GuardExt_r)$.
Thus
$\FourExt$
is isometric on
$\CPM(A)$.
Preservation of all four properties for bounded compatible metrics follows from \NamedRef{Proposition}{prop:bounded-operator}.
For unbounded compatible metrics,
preservation of completeness and properness follows from \NamedRef{Proposition}{prop:complete-proper-guard}.
Thus
$\MetricPart=\FourExt\restr\Met(A)$
satisfies \ref{item:unanchored}.

We next prove \ref{item:anchored}.
Since
$\AnchorRestriction=d\restr A^2$
is a proper metric on a noncompact closed subspace,
it is unbounded.
Let
$1\le L<\infty$
and take any
$L$-Lipschitz
extension operator
$\MetricExt$
fixing
$d$.
By \NamedRef{Corollary}{cor:transfer} we obtain an operator
$\ImprovedExt$
fixing
$d$
and preserving completeness and properness with the same bound
$L$.
For each
$q\in\Met(A)$
define
\begin{equation}\label{eq:four-anchored-branches}
 \FourPreservingExt(q)=
 \begin{cases}
  \BoundedExt(q),& q\text{ is bounded},\\
  \ImprovedExt(q),& q\text{ is unbounded}
 \end{cases}.
\end{equation}
Then
$\FourPreservingExt(\AnchorRestriction)=\ImprovedExt(\AnchorRestriction)=d$.
For bounded inputs we apply \NamedRef{Proposition}{prop:bounded-operator}.
Unbounded inputs cannot be totally bounded,
so preservation of completeness and properness by
$\ImprovedExt$
ensures that
$\FourPreservingExt$
preserves all four properties.
Since
$\BoundedExt$
is isometric and the distance between a bounded input and an unbounded one is infinite,
$\FourPreservingExt$
satisfies \eqref{eq:operator-bound} with constant
$L$.
Choosing by \NamedRef{Theorem}{thm:anchored-two} an operator
$\MetricExt$
with
$L=2$,
we obtain \ref{item:anchored}.
\end{proof}

\subsection{Proof of Theorem~\ref*{thm:all-anchors} (arbitrary anchors)}\label{subsec:proof-all-anchors}
When the anchor
$d$
and the input
$q$
are totally bounded,
we need to show that
$\ExtendedMap{q}(X)$
is totally bounded.
The following theorem applies to the correction term
$\DugundjiExt(\EmbeddingDiff{q})$
in \eqref{eq:distance-embedding}.
\begin{theorem}[{Mazur \cite[pp.~7--9]{MazurConvexHull}}]\label{lit:mazur}
Let
$B$
be a Banach space.
Then for each compact subset
$K$
of
$B$
the closed convex hull
$\cl_B(\ConvexHull(K))$
is compact.
\end{theorem}

\begin{proof}[Proof of \NamedRef{Theorem}{thm:all-anchors}]
Assume \ref{item:anchor-finite-bound}.
The operator
$\MetricExt$
fixes
$d$
and preserves all four properties.
In particular,
$\MetricExt(\AnchorRestriction)=d$.
Thus each of the four properties of
$\MetricSpace{A}{\AnchorRestriction}$
passes to
$\MetricSpace{X}{d}$,
proving \ref{item:anchor-implications}.
Conversely,
assume \ref{item:anchor-implications}.
If
$A$
is compact,
then
$\AnchorRestriction$
is bounded and proper.
Hence
$d$
is bounded and proper,
so
$X$
is compact.
If
$X$
is compact,
we can apply \NamedRef{Theorem}{thm:anchored-two}.
Thus we may assume that both
$A$
and
$X$
are noncompact.
To construct the auxiliary operators
$\BoundedExt$
and
$\GuardExt$,
choose a proper compatible metric
$p$
on
$X$.
The anchor to be fixed is the originally prescribed metric
$d$.

We first consider the case where
$\AnchorRestriction$
is unbounded.
By \ref{item:anchor-implications} and \NamedRef{Theorem}{thm:general-preservation} \ref{item:joint},
take a
$2$-Lipschitz
extension operator
$\PreservingExt$
fixing
$d$
and preserving completeness and properness.
Define
$\MetricExt(q)=\BoundedExt(q)$
for bounded
$q\in\Met(A)$
by \NamedRef{Proposition}{prop:bounded-operator} and
$\MetricExt(q)=\PreservingExt(q)$
for unbounded
$q\in\Met(A)$.
Since
$\AnchorRestriction$
is unbounded,
$\MetricExt(\AnchorRestriction)=\PreservingExt(\AnchorRestriction)=d$.
The two sets of inputs are at infinite distance from each other.
Thus the resulting operator preserves all four properties and satisfies \eqref{eq:operator-bound} with
$L=2$.

We now assume that
$\AnchorRestriction$
is bounded.
By \ref{item:anchor-implications},
the metric
$d$
is bounded as well.
For an unbounded input
$q$
use
$\GuardExt_q$
of \NamedRef{Proposition}{prop:complete-proper-guard} to preserve completeness and properness.
For each bounded compatible metric
$q$
we have
$\AnchorGap{q}<\infty$,
so we can use
$\PullbackPseudo{q}$
in \NamedRef{Theorem}{lem:anchored-pseudometrics}.
The construction of the extension
$\BoundedAnchorExt(q)$
from
$\PullbackPseudo{q}$
and
$\BoundedExt(q)$
depends on whether the anchor
$d$
is totally bounded.

First assume that
$d$
is totally bounded.
For each bounded
$q\in\Met(A)$
put
$\AnchorCutoff{q}=\min\set{1,\AnchorGap{q}}$
and define
\begin{equation}\label{eq:tb-anchor-repair}
 \TruncatedMetric{q}=\min\set{\AnchorCutoff{q},\BoundedExt(q)},\qquad
 \BoundedAnchorExt(q)=\max\set{\PullbackPseudo{q},\TruncatedMetric{q}}.
\end{equation}
For
$x\in X$
put
$\CutoffCoord{q}(x)=\TruncatedMetric{q}(x,\cdot)$
and
$\ProductEmbedding{q}=(\ExtendedMap{q},\CutoffCoord{q})$.
By \NamedRef{Proposition}{prop:bounded-operator},
the operator
$\BoundedExt$
is an isometric extension operator for bounded compatible metrics.
Thus in the proof of \NamedRef{Theorem}{thm:anchored-two} we may replace
$\InitialPart$
by
$\BoundedExt$.
Thus
$\BoundedAnchorExt(q)$
is a compatible metric extending
$q$,
and
$\BoundedAnchorExt(\AnchorRestriction)=d$.
For all bounded
$q,r\in\Met(A)$
we have
$\yometdis{X}(\BoundedAnchorExt(q),\BoundedAnchorExt(r))\le2\yometdis{A}(q,r)$.
Consequently
$\yometdis{X}(\BoundedAnchorExt(q),d)\le2\AnchorGap{q}<\infty$
and
$\BoundedAnchorExt(q)$
is bounded.
If
$q$
is complete,
then by noncompactness of
$A$
the metric
$q$
cannot be totally bounded.
It differs from the totally bounded metric
$\AnchorRestriction$,
so
$\AnchorCutoff{q}>0$.
By \NamedRef{Proposition}{prop:bounded-operator} and \NamedRef{Lemma}{lem:truncation},
the metric
$\TruncatedMetric{q}$
is complete.
By
$\BoundedAnchorExt(q)\ge\TruncatedMetric{q}$
and \NamedRef{Corollary}{cor:domination-preserves},
the metric
$\BoundedAnchorExt(q)$
is also complete.

If
$q$
is totally bounded,
then the images
$\InputEmbedding{q}(A)$
and
$\InputEmbedding{\AnchorRestriction}(A)$
under the isometric embeddings of \NamedRef{Theorem}{lem:anchored-pseudometrics} are both totally bounded.
The map
$(u,v)\mapsto u-v$
is Lipschitz on
$\CoordSpace{X}\times\CoordSpace{X}$.
Its image of
$\InputEmbedding{q}(A)\times\InputEmbedding{\AnchorRestriction}(A)$
is therefore totally bounded and contains
$\EmbeddingDiff{q}(A)$,
since
\[
 \EmbeddingDiff{q}(A)\subseteq
 \set{u-v\mid u\in\InputEmbedding{q}(A),\ v\in\InputEmbedding{\AnchorRestriction}(A)}.
\]
Thus in the complete space
$\CoordSpace{X}$
the closure
$K=\cl_{\CoordSpace{X}}(\EmbeddingDiff{q}(A))$
is compact.
By \eqref{eq:distance-embedding} and \NamedRef{Theorem}{lit:dugundji} we have
\[
 \ExtendedMap{q}(X)\subseteq \KuratowskiMap(X)+\DugundjiExt(\EmbeddingDiff{q})(X)
 \subseteq \KuratowskiMap(X)+\cl_{\CoordSpace{X}}(\ConvexHull(K)).
\]
The set
$\KuratowskiMap(X)$
is totally bounded since
$\MetricSpace{X}{d}$
is totally bounded.
By \NamedRef{Theorem}{lit:mazur} the closed convex hull of
$K$
is compact.
Addition is Lipschitz,
so
$\ExtendedMap{q}(X)$
is totally bounded.
For all
$x,y\in X$
we have
$\SupNorm{\CutoffCoord{q}(x)-\CutoffCoord{q}(y)}=\TruncatedMetric{q}(x,y)\le \BoundedExt(q)(x,y)$.
Hence
$\CutoffCoord{q}(X)$
is totally bounded by \NamedRef{Proposition}{prop:bounded-operator}.
Thus
$\ProductEmbedding{q}(X)$
is totally bounded as a subspace of the totally bounded product
$\ExtendedMap{q}(X)\times \CutoffCoord{q}(X)$.
Since
$\ProductEmbedding{q}$
is an isometry from
$\MetricSpace{X}{\BoundedAnchorExt(q)}$
onto
$\ProductEmbedding{q}(X)$,
the metric
$\BoundedAnchorExt(q)$
is totally bounded.

Finally assume that
$d$
is bounded but fails to be totally bounded.
By hypothesis,
total boundedness of
$\MetricSpace{A}{\AnchorRestriction}$
would imply total boundedness of
$\MetricSpace{X}{d}$.
Thus
$\AnchorRestriction$
lies outside the closed set
$\TBLocus$
of \NamedRef{Lemma}{lem:tb-locus}.
Hence the function
$\TBDistance$
in \eqref{eq:tb-cutoff} satisfies
$\TBDistance(\AnchorRestriction)>0$.
Both
$q\mapsto\AnchorGap{q}$
and
$\TBDistance$
are
$1$-Lipschitz.
Put
$b=\diam_d(X)$
and
$\lambda=1+2b/\TBDistance(\AnchorRestriction)$.
For a bounded compatible metric
$q$
define
\begin{equation}\label{eq:bounded-anchor-cutoffs}
 \BoundedAnchorExt(q)=\max\set[\big]{\min\set{\lambda\TBDistance(q),\PullbackPseudo{q}},
                  \min\set{\lambda \AnchorGap{q},\BoundedExt(q)}}.
\end{equation}
Since the zero pseudometric belongs to
$\TBLocus$,
we have
$\TBDistance(\AnchorRestriction)\le\diam_{\AnchorRestriction}(A)\le b$
and in particular
$\lambda\ge2$.
Put
$v=\max\set{\TBDistance(q),\AnchorGap{q}}$.
By the triangle inequality we have
$\TBDistance(\AnchorRestriction)\le\TBDistance(q)+\AnchorGap{q}\le2v$.
Thus
$v\ge \AnchorGap{q}$
and
$2v/\TBDistance(\AnchorRestriction)\ge1$
imply
\[
 \lambda v=v+2bv/\TBDistance(\AnchorRestriction)\ge \AnchorGap{q}+b\ge\diam_q(A).
\]
Since
$\PullbackPseudo{q}$
and
$\BoundedExt(q)$
both restrict to
$A^2$
as
$q$,
we have
\[
 \BoundedAnchorExt(q)\restr A^2=\min\set{\lambda v,q}=q.
\]
For
$q=\AnchorRestriction$
the second truncation level is zero and the first satisfies
$\lambda \TBDistance(\AnchorRestriction)\ge b$.
Hence
$\BoundedAnchorExt(\AnchorRestriction)=\PullbackPseudo{\AnchorRestriction}=d$.
Since
$q\mapsto\PullbackPseudo{q}$
is
$2$-Lipschitz
and
$\BoundedExt$
is isometric,
both minima in \eqref{eq:bounded-anchor-cutoffs} are
$\lambda$-Lipschitz
in
$q$.
By \NamedRef{Lemma}{lem:max-estimate},
for bounded
$q,r$
we obtain
$\yometdis{X}(\BoundedAnchorExt(q),\BoundedAnchorExt(r))\le\lambda\yometdis{A}(q,r)$.

Both truncation levels in \eqref{eq:bounded-anchor-cutoffs} are finite,
so
$\BoundedAnchorExt(q)$
is bounded.
If
$q=\AnchorRestriction$
is complete,
then by \ref{item:anchor-implications} so is
$\BoundedAnchorExt(\AnchorRestriction)=d$.
If
$q\ne\AnchorRestriction$,
then
\[
 \BoundedAnchorExt(q)\ge\min\set{\lambda\AnchorGap{q},\BoundedExt(q)},\qquad
 \lambda\AnchorGap{q}>0.
\]
By \NamedRef{Proposition}{prop:bounded-operator} and \NamedRef{Lemma}{lem:truncation} the minimum on the right is a compatible metric and it is complete whenever
$q$
is complete.
By \NamedRef{Lemma}{lem:domination} and \NamedRef{Corollary}{cor:domination-preserves},
the metric
$\BoundedAnchorExt(q)$
has the same properties.
If
$q$
is totally bounded,
then
$\TBDistance(q)=0$,
so
$\BoundedAnchorExt(q)=\min\set{\lambda\AnchorGap{q},\BoundedExt(q)}$
is totally bounded.

The noncompact space
$A$
admits no bounded proper compatible metric.
Thus whether or not
$d$
is totally bounded,
the operator
$\BoundedAnchorExt$
preserves all four properties for bounded inputs.
Combining it with
$\GuardExt$
for unbounded inputs,
we obtain \eqref{eq:operator-bound} with
$L=2$
in the first case and
$L=\lambda$
in the second.
\end{proof}

The least possible Lipschitz constant in \NamedRef{Theorem}{thm:all-anchors} can be arbitrarily large even on a countable discrete space.
\begin{example}\label{ex:bounded-lower-bound}
For every
$M\ge1$
there exist a countable discrete space
$X$,
a nonempty closed subset
$A$
and a bounded anchor
$d\in\Met(X)$
satisfying \ref{item:anchor-implications} of \NamedRef{Theorem}{thm:all-anchors} with the following property.
Every metric extension operator
$\MetricExt\colon\Met(A)\to\Met(X)$
fixing
$d$
and preserving total boundedness has Lipschitz constant at least
$M$,
and one such operator preserving all four properties attains this bound.
\end{example}
\begin{proof}
Let
$X$
be the disjoint union of
$A=\set{a_i\mid i\in\Nzero}$
and
$\set{b_i\mid i\in\Nzero}$.
For distinct
$i,j\in\Nzero$
put
$d(a_i,a_j)=1$
and set the distance between all other distinct points equal to
$M$.
If at least one of three distinct vertices lies outside
$A$,
then at least two edges have length
$M$.
Thus the triangle inequality holds.
Both
$d$
and its restriction
$\AnchorRestriction$
are bounded and complete,
and both fail to be proper or totally bounded.
Thus the four implications hold.
The discrete space
$X$
also admits a proper compatible metric obtained by pulling back the usual metric under a bijection onto the nonnegative integers.

For
$i\in\Nzero$
put
$\LayerTestMetric(a_i,a_i)=0$
and for distinct
$i,j\in\Nzero$
put
$\LayerTestMetric(a_i,a_j)=\max\set{2^{-i},2^{-j}}$.
In this compatible ultrametric the diameter of
$\set{a_i\mid i\ge n}$
tends to zero as
$n\to\infty$.
Hence
$\LayerTestMetric$
is totally bounded.
For distinct
$i,j\in\Nzero$,
the difference
$\AnchorRestriction(a_i,a_j)-\LayerTestMetric(a_i,a_j)=1-\max\set{2^{-i},2^{-j}}$
lies in
$[0,1)$
and tends to
$1$
as
$\min\set{i,j}\to\infty$.
Thus
$\AnchorGap{\LayerTestMetric}=1$.
If
$\MetricExt$
fixes
$d$
and is
$L$-Lipschitz,
then for
$i\ne j$
we have
\[
 \MetricExt(\LayerTestMetric)(b_i,b_j)\geq d(b_i,b_j)-\yometdis{X}(\MetricExt(\LayerTestMetric),d)\geq M-L.
\]
If the output
$\MetricExt(\LayerTestMetric)$
is totally bounded,
then the infimum of the distances between distinct points
$b_i,b_j$
is zero.
Hence
$L\ge M$.

We next construct an
$M$-Lipschitz
extension operator preserving all four properties.
Define
$\Retraction\colon X\to A$
by
$\Retraction(a_i)=\Retraction(b_i)=a_i$
for each
$i\in\Nzero$.
For
$q\in\Met(A)$
define a symmetric function
$\LayerMetric{q}$
on
$X^2$
to be zero on
$A^2$
and
$M$
on pairs from distinct layers.
For
$i,j\in\Nzero$
put
\[
 \LayerMetric{q}(b_i,b_j)=M\min\set{1,q(a_i,a_j)}.
\]
The metric on the second layer is a multiple of a truncated metric and has diameter at most
$M$.
For three points meeting both layers,
two edges have length
$M$
and the remaining edge has length at most
$M$.
Thus
$\LayerMetric{q}$
is a pseudometric.
For
$x,y\in X$
define
\[
 \LayerExt(q)(x,y)=\max\set{q(\Retraction(x),\Retraction(y)),\LayerMetric{q}(x,y)}.
\]
Then
$\LayerExt(q)\restr A^2=q$
and
$\LayerExt(\AnchorRestriction)=d$.
For
$q,r\in\Met(A)$
we have
$\yometdis{X}(\LayerMetric{q},\LayerMetric{r})\le M\yometdis{A}(q,r)$
by truncation.
Since
$M\ge1$,
\NamedRef{Lemma}{lem:max-estimate} yields
$\yometdis{X}(\LayerExt(q),\LayerExt(r))\le M \yometdis{A}(q,r)$.

The distance between the layers is at least
$M$.
Identifying each layer with
$A$
by
$\Retraction$,
we see that the restriction of
$\LayerExt(q)$
to each layer lies between
$q$
and
$Mq$.
Hence
$\LayerExt(q)$
induces the discrete topology.
If
$q$
is bounded or totally bounded,
then both layers and hence their union have the corresponding property.
If
$q$
is complete,
then each layer is complete.
A Cauchy sequence with respect to
$\LayerExt(q)$
eventually lies in one layer and hence converges.
Finally assume that
$q$
is proper.
Since
$\Retraction$
is nonexpansive,
for
$x\in X$
and
$t\ge0$
we have
\[
 \Retraction\bigl(\yoclosedball{x}{t}{\LayerExt(q)}\bigr)
 \subseteq \yoclosedball{\Retraction(x)}{t}{q}.
\]
The ball on the right is a compact subset of the discrete space
$\MetricSpace{A}{q}$
and hence is finite.
The inverse image of each
$a_i$
is
$\set{a_i,b_i}$,
so the closed ball
$\yoclosedball{x}{t}{\LayerExt(q)}$
is finite as well.
Thus
$\LayerExt(q)$
is proper.
\end{proof}

\begin{corollary}\label{cor:anchor-two-cases}
Let
$X$
be a space admitting a proper compatible metric and let
$A$
be a nonempty closed subset of
$X$.
Assume that
$d\in\Met(X)$
and
$\AnchorRestriction=d\restr A^2$
satisfy the four implications of \NamedRef{Theorem}{thm:all-anchors}.
If
$\AnchorRestriction$
is unbounded or
$d$
is totally bounded,
then there exists a
$2$-Lipschitz
extension operator fixing
$d$
and preserving all four properties simultaneously.
\end{corollary}
\begin{proof}
In the proof of \NamedRef{Theorem}{thm:all-anchors},
when
$\AnchorRestriction$
is unbounded or
$d$
is totally bounded,
the operator is
$2$-Lipschitz
on each of the two sets of bounded and unbounded inputs.
For a totally bounded anchor
$d$
and bounded inputs see \eqref{eq:tb-anchor-repair}.
Since the distance between a bounded input and an unbounded one is infinite,
\eqref{eq:operator-bound} holds on the entire domain with
$L=2$.
\end{proof}

\subsection{Proofs of Proposition~\ref*{prop:four-pseudometrics} and Corollary~\ref*{cor:four-transfer}}\label{subsec:proof-four-consequences}
The operator in \ref{item:unanchored} is the restriction of an isometry on
$\CPM(A)$.
For \ref{item:anchored} we can retain the Lipschitz bound of any prescribed extension operator fixing
$d$.
\begin{proof}[Proof of \NamedRef{Proposition}{prop:four-pseudometrics}]
If
$X$
is compact,
take
$\TransportExt$
in \NamedRef{Proposition}{prop:probability-extensor}.
Otherwise take
$\FourExt$
in \eqref{eq:unanchored-branches}.
Both are isometric extension operators defined on all of
$\CPM(A)$.
In the proof of \NamedRef{Theorem}{thm:all-four} we showed that their restrictions to
$\Met(A)$
preserve all four properties.
\end{proof}

\begin{proof}[Proof of \NamedRef{Corollary}{cor:four-transfer}]
Let
$\MetricExt$
be the operator in the hypothesis.
If
$X$
is compact,
take
$\FourPreservingExt=\MetricExt$.
If
$X$
is noncompact,
use \eqref{eq:general-transfer} to construct
$\ImprovedExt$
from
$\MetricExt$
and define
$\FourPreservingExt$
by \eqref{eq:four-anchored-branches}.
As shown in the proof of \NamedRef{Theorem}{thm:all-four},
the operator
$\FourPreservingExt$
fixes
$d$,
preserves all four properties and satisfies,
for all
$q,r\in\Met(A)$,
the inequality
$\yometdis{X}(\FourPreservingExt(q),\FourPreservingExt(r))\le L\yometdis{A}(q,r)$.
\end{proof}
\section{Isometric extensions preserving properness and Question~5.4}\label{sec:radial}
To answer Question~5.4 we start with an isometric extension operator preserving boundedness and completeness.
Under condition \ref{item:q54-compactness} of \NamedRef{Corollary}{cor:question-5-4} we shall make the operator preserve properness as well by adding a continuous pseudometric.

\subsection{Proof of Theorem~\ref*{thm:radial-correction} (correction by the distance from a base point)}\label{subsec:radial-preservation}
Williamson and Janos used the pseudometric
$(x,y)\mapsto\abs{f(x)-f(y)}$
associated with a continuous exhaustion function
$f$
to construct a proper metric (\cite[proof of Theorem~1, p.~568]{WilliamsonJanos}).
To extend a single proper metric one can also extend the distance from a base point to a proper function (\cite[proof of Theorem~3.9]{IshikiExtendingProper}).
To retain isometry,
we use a single correction for all inputs at finite extended supremum distance from one another.

\begin{theorem}\label{thm:radial-correction}
Let
$X$
be a second countable locally compact Hausdorff space and let
$A$
be a nonempty closed subset of
$X$.
Fix a base point
$a\in A$.
Let
$\InitialExt\colon\CPM(A)\to\CPM(X)$
be any isometric extension operator taking compatible metrics to compatible metrics.
For each equivalence class
$\DistanceClass$
in
$\CPM(A)$
containing a proper compatible metric,
choose such a metric
$q_{\DistanceClass}\in \DistanceClass$
and a proper compatible extension
$w_{\DistanceClass}\in\Met(X)$.
For
$x\in X$
define
\[
 \RadialCorrection{\DistanceClass}(x)=\max\set{w_{\DistanceClass}(a,x)-\InitialExt(q_{\DistanceClass})(a,x),0}.
\]
For the other classes put
$\RadialCorrection{\DistanceClass}=0$.
Then the map
$\PseudoExt\colon\CPM(A)\to\CPM(X)$
defined for
$p\in\CPM(A)$
and
$x,y\in X$
by
\[
 \PseudoExt(p)(x,y)=\InitialExt(p)(x,y)+\abs{\RadialCorrection{\yopclq{p}}(x)-\RadialCorrection{\yopclq{p}}(y)}
\]
is an isometric extension operator taking compatible metrics to compatible metrics and preserving properness.
For each
$q\in\Met(A)$,
if
$\InitialExt(q)$
is complete,
then so is
$\PseudoExt(q)$.
\end{theorem}
\begin{proof}
The second countable locally compact Hausdorff space
$X$
is metrizable and
$\sigma$-compact.
Thus by \NamedRef{Theorem}{lem:proper-extension} we can choose each
$w_{\DistanceClass}$.
Since both
$w_{\DistanceClass}$
and
$\InitialExt(q_{\DistanceClass})$
extend
$q_{\DistanceClass}$,
the function
$\RadialCorrection{\DistanceClass}$
is continuous and vanishes on
$A$.
Hence
$\PseudoExt(p)$
is a continuous pseudometric extending
$p$.

If
$p,r\in\CPM(A)$
belong to the same equivalence class,
then the correction terms coincide,
so
\[
 \PseudoExt(p)-\PseudoExt(r)=\InitialExt(p)-\InitialExt(r),\qquad
 \yometdis{X}(\PseudoExt(p),\PseudoExt(r))=\yometdis{A}(p,r).
\]
If they belong to distinct classes,
then restriction to
$A^2$
implies
$\infty=\yometdis{A}(p,r)\le\yometdis{X}(\PseudoExt(p),\PseudoExt(r))$.
Thus
$\PseudoExt$
is isometric.
For
$q\in\Met(A)$,
it follows from
$\PseudoExt(q)\ge \InitialExt(q)$
and \NamedRef{Lemma}{lem:domination} and \NamedRef{Corollary}{cor:domination-preserves} that
$\PseudoExt(q)$
is a compatible metric and that if
$\InitialExt(q)$
is complete,
then so is
$\PseudoExt(q)$.

In a class
$\DistanceClass$
containing a proper metric we have
$\RadialCorrection{\DistanceClass}(a)=0$
and hence for each
$x\in X$
we obtain
\[
 \PseudoExt(q_{\DistanceClass})(a,x)=\max\set{\InitialExt(q_{\DistanceClass})(a,x),w_{\DistanceClass}(a,x)}.
\]
Take
$z\in X$
and
$r\ge0$.
By the triangle inequality we have
\[
 \yoclosedball{z}{r}{\PseudoExt(q_{\DistanceClass})}
 \subseteq \yoclosedball{a}{\PseudoExt(q_{\DistanceClass})(a,z)+r}{w_{\DistanceClass}}.
\]
Both metrics induce the same topology and the ball on the right is compact by properness of
$w_{\DistanceClass}$.
Thus the ball on the left is compact as well,
so
$\PseudoExt(q_{\DistanceClass})$
is proper.
For each
$q\in \DistanceClass\cap\Met(A)$
properness follows from
$\yometdis{X}(\PseudoExt(q),\PseudoExt(q_{\DistanceClass}))=\yometdis{A}(q,q_{\DistanceClass})<\infty$
and \NamedRef{Corollary}{cor:proper-component}.
\end{proof}

\begin{corollary}\label{cor:proper-complete-extensor}
Let
$X$
be a second countable locally compact Hausdorff space and let
$A$
be a closed subset of
$X$.
Then there exists an isometric extension operator for continuous pseudometrics taking compatible metrics to compatible metrics and preserving both completeness and properness.
\end{corollary}
\begin{proof}
By \NamedRef{Theorem}{lit:proper},
choose a proper compatible metric
$w$
on
$X$.
Then
$w$
is complete.
If
$A\ne\EmptySet$,
choose by \NamedRef{Lemma}{lem:isometric-input} an operator
$\InitialExt$
preserving completeness and apply \NamedRef{Theorem}{thm:radial-correction}.
If
$A=\EmptySet$,
put
$\PseudoExt(0_\EmptySet)=w$.
\end{proof}

\subsection{Proof of Corollary~\ref*{cor:question-5-4} (Answer to Question~5.4)}\label{subsec:proof-question}
If
$A$
is noncompact,
then for each bounded compatible metric
$q$
the correction
$\RadialCorrection{\yopclq{q}}$
vanishes.
Thus we can preserve boundedness as well as completeness and properness.

\begin{proof}[\hypertarget{proof:q54}{}Proof of \NamedRef{Corollary}{cor:question-5-4}]
Assume \ref{item:q54-metrics} and fix such an operator
$\MetricPart$.
If
$A$
is compact,
then every
$q\in\Met(A)$
is bounded and proper.
For
$A=\EmptySet$
take
$q=0_\EmptySet$.
Since
$\MetricPart(q)$
is bounded and proper,
$X$
is compact.
This proves \ref{item:q54-compactness}.

Conversely,
assume \ref{item:q54-compactness}.
If
$X$
is compact,
then all compatible metrics are bounded,
complete and proper,
so we may restrict the operator of \NamedRef{Corollary}{cor:proper-complete-extensor} to
$\Met(A)$.
If
$X$
is noncompact,
then so is
$A$.
Choose
$\InitialExt$
of \NamedRef{Lemma}{lem:isometric-input} preserving boundedness and completeness and apply \NamedRef{Theorem}{thm:radial-correction}.
For a bounded metric
$q\in\Met(A)$
all compatible metrics in its class are bounded by \NamedRef{Lemma}{lem:finite-distance} and none is proper since
$A$
is noncompact.
Thus
$\RadialCorrection{\yopclq{q}}=0$
and
$\PseudoExt(q)=\InitialExt(q)$
is bounded.
Hence
$\MetricPart=\PseudoExt\restr\Met(A)$
satisfies \ref{item:q54-metrics}.

Take any
$\MetricPart$
satisfying \ref{item:q54-metrics}.
By \NamedRef{Proposition}{prop:unique-pseudometric-extension} there exists a unique isometric extension operator
$\PseudoExt\colon\CPM(A)\to\CPM(X)$
such that
$\PseudoExt\restr\Met(A)=\MetricPart$.
By \NamedRef{Lemma}{lem:metric-image} we have
$\MetricPart(\Met(A))=\PseudoExt(\CPM(A))\cap\Met(X)$.
Since
$\MetricPart$
is nonexpansive,
it follows from \NamedRef{Proposition}{prop:image-closed} that
$\MetricPart(\Met(A))$
is closed.
This proves \ref{item:q54-pseudometrics}.
Conversely,
restricting
$\PseudoExt$
of \ref{item:q54-pseudometrics} to
$\Met(A)$
proves \ref{item:q54-metrics}.
\end{proof}

Even for pairs satisfying this existence criterion,
a particular isometric operator may fail to preserve any of the three properties.

\begin{example}\label{ex:product-extensor}
Let
$X=\R\times(0,\infty)$
and
$A=\R\times\set{1}$.
There exists an isometric extension operator
$\ProductExt\colon\CPM(A)\to\CPM(X)$
taking compatible metrics to compatible metrics and preserving none of boundedness,
completeness and properness.
\end{example}
\begin{proof}
Identify
$A$
with
$\R$
by projection.
For
$p\in\CPM(A)$
and
$(x,s),(y,t)\in X$
put
\[
 \ProductExt(p)((x,s),(y,t))=p(x,y)+\abs{s-t}.
\]
This continuous pseudometric extends
$p$
and induces the product topology if
$p\in\Met(A)$.
Since
$\abs{s-t}$
cancels in differences,
$\ProductExt$
is isometric.

Even for the bounded metric
$\BoundedRealMetric$
of \NamedRef{Example}{ex:finite-distance-completeness},
$\ProductExt(\BoundedRealMetric)((0,1),(0,t))=\abs{1-t}$
is unbounded in
$t$.
For the complete proper metric
$q(x,y)=\abs{x-y}$,
the sequence
$\set{(0,2^{-n})}_{n\in\Nzero}$
is Cauchy with respect to
$\ProductExt(q)$
but has no limit in
$X$
since
$0\notin(0,\infty)$.
Thus
$\ProductExt(q)$
is neither complete nor proper.
\end{proof}
\section{Open questions on ordinary metrics}\label{sec:questions}
Throughout this section let
$\MetricSpace{X}{d}$
be a metric space and let
$A$
be a nonempty closed subset of
$X$.
We ask first whether we can replace the bound
$2$
in \NamedRef{Theorem}{thm:anchored-two} by
$1$.
By restriction to
$A^2$,
any such operator would be isometric.

\begin{question}\label{qu:anchor-isometry}
Can we choose an isometric extension operator fixing
$d$?
\end{question}
If
$d$
is proper and \ref{item:criterion} holds,
then by \NamedRef{Corollary}{cor:four-transfer} with
$L=1$
an affirmative answer would also allow us to preserve all four properties.

\begin{question}\label{qu:guard-bound}
Assume that
$d$
is proper.
Does there exist a monotone pointwise continuous isometric extension operator
$\CandidateExt\colon\CPM(A)\to\CPM(X)$
preserving completeness and properness and satisfying
$\CandidateExt(d\restr A^2)\le \CandidateBound d$
for some
$1\le\CandidateBound<\infty$?
\end{question}
When
$\MetricSpace{X}{d}$
has finite Nagata dimension,
we may take
$\CandidateExt=\GuardExt$
and
$\CandidateBound=\GuardBound$
by \NamedRef{Proposition}{prop:complete-proper-guard} and \NamedRef{Lemma}{lem:guard-bound}.
The estimate would extend the construction in \NamedRef{Theorem}{thm:calibrated-upgrade} to all proper metric spaces.

\begin{question}\label{qu:best-constant}
Assume that
$X$
admits a proper compatible metric and that \ref{item:anchor-implications} of \NamedRef{Theorem}{thm:all-anchors} holds.
Among metric extension operators fixing
$d$
and preserving all four properties,
what is the infimum of the Lipschitz constants?
When is it attained?
\end{question}
In \NamedRef{Example}{ex:bounded-lower-bound} the minimum can be any prescribed
$M\ge1$.

\begin{question}\label{qu:global-order}
When can a metric extension operator fix
$d$,
preserve all four properties and be monotone or pointwise continuous on all of
$\Met(A)$,
including both bounded and unbounded inputs?
\end{question}
\clearpage
\part{Non-Archimedean analogues}\label{part:ultrametric}
\begin{quote}
\small
\noindent\textbf{Abstract.}
Let $0\in R\subseteq[0,\infty)$, let $\MetricSpace{X}{d}$ be an $R$-valued ultrametric space and let $A$ be a nonempty closed subset of $X$. We construct an operator extending compatible $R$-valued ultrametrics on $A$ to $X$ that fixes the anchor $d$ and preserves the extended non-Archimedean distance. We characterize when the operator can preserve completeness or properness. If $X$ admits a proper compatible $R$-valued ultrametric, we also characterize simultaneous preservation of the two properties. When every point has a nearest point in $A$, we obtain an explicit formula for an operator that is also isometric for the usual extended supremum distance. For interpolation of ultrametrics prescribed on a discrete family of closed sets, let $\InterpolationGap$ be the supremum of the displacements on the individual sets. The minimum displacement from the anchor equals the infimum of the elements of $R\cup\set{\infty}$ greater than or equal to $\InterpolationGap$. For closed $R$ we construct an isometric extension operator preserving finite pointwise maxima. For a nonclosed range set we exhibit an example in which no monotone extension operator fixes the anchor.
\par\smallskip
\noindent\textbf{Keywords.} Ultrametric, isometric extension operator, nonexpansive retraction, complete ultrametric, proper ultrametric.\par
\noindent\textbf{2020 Mathematics Subject Classification.} Primary 54E35. Secondary 54C20, 54E50.\par
\end{quote}
\section{Introduction}\label{sec:ultra-introduction}
In \NamedRef{Question}{qu:anchor-isometry} we asked whether an extension operator for metrics on a closed subset can fix a prescribed anchor and preserve the extended supremum distance between inputs.
For ultrametrics,
if we measure distance by the scales above which the two ultrametrics agree,
we obtain an isometric extension operator for every anchor.

Throughout this part let
$0\in R\subseteq[0,\infty)$.
For
$u,v\in[0,\infty]$
we write
$u\vee v=\max\set{u,v}$
and
$u\wedge v=\min\set{u,v}$,
taking maxima and minima of functions pointwise.
We call a pseudometric
$q$
on a set
$Y$
a \emph{pseudo-ultrametric} if for all
$x,y,z\in Y$
it satisfies the \emph{strong triangle inequality}
$q(x,z)\le q(x,y)\vee q(y,z)$.
A pseudo-ultrametric that is a metric is called an \emph{ultrametric}.
An ultrametric taking values in
$R$
is called an \emph{$R$-valued ultrametric}.
An ultrametric inducing the topology of a topological space
$Y$
is called a \emph{compatible ultrametric}.
We denote the set of all compatible
$R$-valued
ultrametrics on
$Y$
by
$\UMet{Y}{R}$.
If
$\UMet{Y}{R}\ne\EmptySet$,
we say that
$Y$
is \emph{$R$-ultrametrizable}.

For
$q,s\in\UMet{Y}{R}$
we call
$t\in R\cup\set{\infty}$
an \emph{admissible threshold} for
$q,s$
if
$q\le s\vee t$
and
$s\le q\vee t$.
Equivalently,
for all
$x,y\in Y$
with
$q(x,y)\ne s(x,y)$
we have
$q(x,y)\vee s(x,y)\le t$.
We call the infimum of the admissible thresholds
\[
 \umetdis_Y^R(q,s)=\inf\set{t\in R\cup\set{\infty}\mid q\le s\vee t,\ s\le q\vee t}
\]
the \emph{extended non-Archimedean distance}.
The function
$\umetdis_Y^R$
is an ultrametric allowing infinite values (\cite[p.~119, just before Remark~1.8]{IshikiUltrametricInterpolation}).

Let
$\MetricSpace{X}{d}$
be an
$R$-valued
ultrametric space and let
$A$
be a nonempty closed subset of
$X$.
Put
$\AnchorRestriction=d\restr A^2$.
We call a map
$\GluedExt\colon\UMet{A}{R}\to\UMet{X}{R}$
an \emph{ultrametric extension operator} if for each
$q\in\UMet{A}{R}$
we have
$\GluedExt(q)\restr A^2=q$.
The first main theorem of Part~II corresponds to \NamedRef{Theorem}{thm:anchored-two}.

\begin{theorem}[Isometric extension fixing an anchor]\label{thm:ultra-general}
Let
$\MetricSpace{X}{d}$
be an
$R$-valued
ultrametric space and let
$A$
be a nonempty closed subset of
$X$.
Put
$\AnchorRestriction=d\restr A^2$.
Then there exists an ultrametric extension operator
$\GluedExt\colon\UMet{A}{R}\to\UMet{X}{R}$
such that for all
$q,s\in\UMet{A}{R}$
we have
\begin{equation}\label{eq:ultra-isometry}
 \GluedExt(\AnchorRestriction)=d,\qquad
 \umetdis_X^R(\GluedExt(q),\GluedExt(s))=\umetdis_A^R(q,s).
\end{equation}
\end{theorem}

For each input
$q\in\UMet{A}{R}$
put
$\GlueRadius{q}=\umetdis_A^R(q,\AnchorRestriction)$.
In Section~\ref{subsec:proof-ultra-general} we use
$\GlueRadius{q}$
to determine where the extension may differ from
$d$.
For
$a,b\in A$
satisfying
$d(a,b)>\GlueRadius{q}$
we have
$q(a,b)=d(a,b)$.
When
$0<\GlueRadius{q}<\infty$,
we extend
$q$
within each closed ball of radius
$\GlueRadius{q}$
meeting
$A$
and retain
$d$
between distinct balls.
If
$\GlueRadius{q}=\infty$,
we treat
$X$
as a single class.
If
$\GlueRadius{q}=0$,
then
$q=\AnchorRestriction$.
We require neither closedness of the range set
$R$
nor the existence of nearest points in
$A$.

The second main theorem corresponds to \NamedRef{Theorem}{thm:general-preservation}.
Fixing the anchor forces the extension of
$\AnchorRestriction$
to be
$d$.
Thus to preserve completeness,
for instance,
we must require that if
$\AnchorRestriction$
is complete,
then so is
$d$.

\begin{theorem}[Preservation of completeness or properness]\label{thm:ultra-sharp}
Let
$\MetricSpace{X}{d}$
be an
$R$-valued
ultrametric space and let
$A$
be a nonempty closed subset of
$X$.
Put
$\AnchorRestriction=d\restr A^2$.
Consider either of the following choices of a property
$\MetricProperty$
and a hypothesis on
$X$.
\begin{conditions}{V}
\item\label{item:ultra-complete} Let
$\MetricProperty$
be completeness and assume that
$X$
is completely metrizable.
\item\label{item:ultra-proper} Let
$\MetricProperty$
be properness and assume that
$X$
admits a proper compatible
$R$-valued
ultrametric.
\end{conditions}
Then there exists an ultrametric extension operator
$\GluedExt\colon\UMet{A}{R}\to\UMet{X}{R}$
fixing the anchor
$d$
and preserving
$\MetricProperty$
such that for all
$q,s\in\UMet{A}{R}$
we have
\[
 \umetdis_X^R(\GluedExt(q),\GluedExt(s))=\umetdis_A^R(q,s)
\]
if and only if the following implication holds.
If
$\MetricSpace{A}{\AnchorRestriction}$
has
$\MetricProperty$,
then
$\MetricSpace{X}{d}$
has
$\MetricProperty$.
\end{theorem}

In \ref{item:ultra-proper} the proper ultrametric on
$X$
may differ from the anchor
$d$.
The two necessary conditions also suffice for a single operator to preserve both completeness and properness.

\begin{corollary}\label{cor:ultra-joint}
Let
$\MetricSpace{X}{d}$
be an
$R$-valued
ultrametric space and let
$A$
be a nonempty closed subset of
$X$.
Put
$\AnchorRestriction=d\restr A^2$.
Assume that
$X$
admits a proper compatible
$R$-valued
ultrametric.
Then there exists an ultrametric extension operator
$\GluedExt$
satisfying \eqref{eq:ultra-isometry} and preserving completeness and properness simultaneously if and only if both of the following implications hold.
If
$\AnchorRestriction$
is complete,
then
$d$
is complete.
If
$\AnchorRestriction$
is proper,
then
$d$
is proper.
\end{corollary}

In Section~\ref{subsec:proof-ultra-sharp} we prove \NamedRef{Theorem}{thm:ultra-sharp} and \NamedRef{Corollary}{cor:ultra-joint}.
For a complete input
$q\ne\AnchorRestriction$
we choose complete extensions on balls meeting
$A$
and complete compatible ultrametrics on the remaining balls.
To preserve properness when
$\GlueRadius{q}<\infty$,
we use an isometric extension operator fixing the anchor
$d$.
When
$\GlueRadius{q}=\infty$,
we use nearest points for a separately chosen proper ultrametric.

\medskip\noindent\textbf{Organization of Part~II.}
In Section~\ref{sec:ultra-nearest} we construct an operator preserving both the extended supremum distance and the extended non-Archimedean distance when each point has a nearest point in
$A$.
In Section~\ref{sec:ultra-general} we prove the two main theorems.
In Section~\ref{sec:ultra-interpolation} we determine the minimum displacement under interpolation of ultrametrics prescribed on a discrete family of closed sets.
In Section~\ref{sec:ultra-order} we study preservation of finite maxima and monotonicity.
We prove \NamedRef{Proposition}{prop:ultra-closed-max} for closed range sets in Appendix~\ref{sec:one-point}.

\medskip\noindent\textbf{Conventions and notation.}
We retain the notation of Part~I for the extended supremum distance
$\yometdis{Y}$.
In Part~II an isometric ultrametric extension operator preserves
$\umetdis_Y^R$
unless we specify another distance.
All maxima of ultrametrics are taken pointwise.
\section{Ultrametric extensions using nearest points}\label{sec:ultra-nearest}
We compare extending a single prescribed ultrametric on a closed subset
$A$
with extending all ultrametrics on
$A$
by a single operator.
For a single ultrametric the existence of a complete extension is also known.

\begin{theorem}[{Extension of ultrametrics, Ishiki \cite[Theorem~1.2]{IshikiUltrametricInterpolation}}]\label{lit:ultra-extension}
Let
$X$
be an
$R$-ultrametrizable
space,
let
$A$
be a closed subset of
$X$
and let
$q\in\UMet{A}{R}$.
Then there exists
$p\in\UMet{X}{R}$
such that
$p\restr A^2=q$.
If
$X$
is completely metrizable and
$q$
is complete,
then we may choose
$p$
to be complete.
\end{theorem}

In simultaneous extension from a maximal separated subset,
we can ensure that the image of the restriction of the anchor lies at finite distance from the anchor.
\begin{theorem}[{Ishiki and Uda \cite[Lemma~4.5]{IshikiUdaBorel}}]\label{lit:separated}
Assume that
$0$
is an accumulation point of
$R\setminus\set{0}$.
Let
$\MetricSpace{X}{d}$
be a nonempty
$R$-valued
ultrametric space and let
$\varepsilon\in R\setminus\set{0}$.
Let
$A$
be maximal under inclusion among the subsets whose distinct points are at distance at least
$\varepsilon$.
Put
$\AnchorRestriction=d\restr A^2$.
Then there exist an ultrametric extension operator
$\SeparatedExt\colon\UMet{A}{R}\to\UMet{X}{R}$
isometric with respect to
$\umetdis_A^R$
and
$\umetdis_X^R$
and a number
$t_0\in R$
such that
\[
 \umetdis_X^R(\SeparatedExt(\AnchorRestriction),d)\le t_0<\infty.
\]
\end{theorem}

In \NamedRef{Theorem}{thm:ultra-general} we require
$\GluedExt(\AnchorRestriction)=d$
for every nonempty closed subset
$A$.
We first recover
$d$
by a nonexpansive retraction when every point has a nearest point in
$A$.

Let
$d\in\UMet{X}{R}$
and let
$A$
be a nonempty closed subset of
$X$.
Put
$\AnchorRestriction=d\restr A^2$
and
$\DistToA(x)=\dist_d(x,A)$.
To collapse the closed set
$A$
to a point we use the pseudo-ultrametric defined for
$x,y\in X$
by
\begin{equation}\label{eq:ultra-collapse}
 \UltraCollapse(x,y)=d(x,y)\wedge(\DistToA(x)\vee\DistToA(y)).
\end{equation}

\begin{theorem}[{Artico and Moresco, as stated by Ishiki \cite[Proposition~2.29, Theorem~3.3]{IshikiHighPower}}]\label{lit:retraction}
Let
$\MetricSpace{X}{d}$
be an ultrametric space and let
$A$
be a nonempty closed subset of
$X$.
Then every
$x\in X$
has a nearest point in
$A$
if and only if there exists a nonexpansive retraction
$\Retraction\colon\MetricSpace{X}{d}\to\MetricSpace{A}{\AnchorRestriction}$.
\end{theorem}

\begin{theorem}[{Ishiki \cite[Definition~4.3, Lemma~4.2 for real values]{IshikiHighPower}}]\label{lit:ultra-formula}
Let
$\MetricSpace{X}{d}$
be a real-valued ultrametric space and let
$A$
be a nonempty closed subset of
$X$.
Put
$\AnchorRestriction=d\restr A^2$.
If
$\Retraction\colon\MetricSpace{X}{d}\to\MetricSpace{A}{\AnchorRestriction}$
is a uniformly continuous retraction,
then for every compatible ultrametric
$q$
on
$A$
the function defined for
$x,y\in X$
by
\[
 h(x,y)=q(\Retraction(x),\Retraction(y))\vee\UltraCollapse(x,y)
\]
is an ultrametric extending
$q$.
\end{theorem}

If nearest points exist,
then
$\DistToA$
takes values in
$R$.
Thus
$\UltraCollapse$
of \eqref{eq:ultra-collapse} also takes values in
$R$.
In Section~\ref{subsec:proof-ultra-anchor} we use the existence of nearest points to prove the following theorem.
\begin{theorem}\label{thm:ultra-anchor}
Let
$\MetricSpace{X}{d}$
be an
$R$-valued
ultrametric space and let
$A$
be a nonempty closed subset of
$X$.
Put
$\AnchorRestriction=d\restr A^2$.
If for every
$x\in X$
there exists
$a\in A$
satisfying
$d(x,a)=\DistToA(x)$,
then there exists a nonexpansive retraction
$\Retraction\colon\MetricSpace{X}{d}\to\MetricSpace{A}{\AnchorRestriction}$
such that for
$q\in\UMet{A}{R}$
and
$x,y\in X$
the formula
\begin{equation}\label{eq:ultra-retraction}
 \NearestExt(q)(x,y)=q(\Retraction(x),\Retraction(y))\vee \UltraCollapse(x,y)
\end{equation}
defines a map
$\NearestExt\colon\UMet{A}{R}\to\UMet{X}{R}$
which is a monotone extension operator fixing
$d$.
It is isometric with respect to both
$\yometdis{A},\yometdis{X}$
and
$\umetdis_A^R,\umetdis_X^R$
and preserves pointwise maxima of finitely many inputs.
\end{theorem}

\subsection{Proof of Theorem~\ref*{thm:ultra-anchor} (preserving two distances)}\label{subsec:proof-ultra-anchor}
We first determine which pairs of points
$\UltraCollapse$
of \eqref{eq:ultra-collapse} separates.
We also use this fact in Appendix~\ref{sec:one-point}.
We then show that
$h$
of \NamedRef{Theorem}{lit:ultra-formula} induces the topology of
$X$.
\begin{lemma}\label{lem:ultra-collapse}
Let
$\MetricSpace{X}{d}$
be an ultrametric space and let
$A$
be a nonempty closed subset of
$X$.
Then the function
$\UltraCollapse$
in \eqref{eq:ultra-collapse} is a real-valued pseudo-ultrametric that vanishes on
$A^2$
and separates any two distinct points at least one of which lies outside
$A$.
\end{lemma}
\begin{proof}
For all
$x,y\in X$
we have
$\UltraCollapse(x,y)=0$
precisely when
$x=y$
or
$x,y\in A$.
Fix
$x,y,z\in X$
and put
$t=\UltraCollapse(x,y)\vee\UltraCollapse(y,z)$.
If
$\DistToA(x)\vee\DistToA(z)\le t$,
then
$\UltraCollapse(x,z)\le t$.
Otherwise,
interchanging
$x,z$
if necessary,
we may assume that
$\DistToA(x)>t$.
By \eqref{eq:ultra-collapse} we have
$d(x,y)\le t<\DistToA(x)$,
so for every
$a\in A$
we have
$d(y,a)=d(x,a)$.
Thus
$\DistToA(y)>t$
and again by \eqref{eq:ultra-collapse} we have
$d(y,z)\le t$.
Hence
$\UltraCollapse(x,z)\le d(x,z)\le t$.
\end{proof}

\begin{lemma}\label{lem:ultra-topology}
Let
$\MetricSpace{X}{d}$
be an ultrametric space,
let
$A$
be a nonempty closed subset of
$X$
and let
$q$
be a compatible ultrametric on
$A$.
Put
$\AnchorRestriction=d\restr A^2$.
If
$\Retraction\colon\MetricSpace{X}{d}\to\MetricSpace{A}{\AnchorRestriction}$
is a uniformly continuous retraction,
then the ultrametric
$h$
of \NamedRef{Theorem}{lit:ultra-formula} induces the topology of
$X$.
\end{lemma}
\begin{proof}
Take a sequence
$\set{x_n}_{n\in\Nzero}$
and a point
$x\in X$.
If
$d(x_n,x)\to0$,
then by continuity of
$\Retraction$
and the inequality
$\UltraCollapse\le d$
we have
$h(x_n,x)\to0$.
Conversely,
assume that
$h(x_n,x)\to0$.
If
$x\notin A$,
then for all sufficiently large
$n$
we have
$\UltraCollapse(x_n,x)<\DistToA(x)$,
so
$d(x_n,x)=\UltraCollapse(x_n,x)\to0$.
Next assume that
$x\in A$.
For each
$n\in\Nzero$
choose
$a_n\in A$
such that
$d(x_n,a_n)<\DistToA(x_n)+2^{-n}$.
Since
$\DistToA(x_n)=\UltraCollapse(x_n,x)\to0$,
we have
$d(x_n,a_n)\to0$.
By
$\Retraction(a_n)=a_n$
and uniform continuity of
$\Retraction$
we obtain
$d(\Retraction(x_n),a_n)\to0$.
Moreover,
$q(\Retraction(x_n),x)\le h(x_n,x)\to0$.
Since both
$q$
and
$\AnchorRestriction$
induce the topology of
$A$,
we have
$d(\Retraction(x_n),x)\to0$.
Thus
\[
 d(x_n,x)\le d(x_n,a_n)\vee d(a_n,\Retraction(x_n))\vee d(\Retraction(x_n),x)\longrightarrow0.
\]
\end{proof}

\begin{proof}[Proof of \NamedRef{Theorem}{thm:ultra-anchor}]
By \NamedRef{Theorem}{lit:retraction},
choose a nonexpansive retraction
$\Retraction\colon\MetricSpace{X}{d}\to\MetricSpace{A}{\AnchorRestriction}$.
For each
$x\in X$
and
$a\in A$
we have
$\Retraction(a)=a$,
so
\[
 d(x,\Retraction(x))\le d(x,a)\vee d(\Retraction(a),\Retraction(x))\le d(x,a).
\]
Thus
$d(x,\Retraction(x))=\DistToA(x)\in R$.
Fix
$q\in\UMet{A}{R}$.
Since
$\Retraction$
is uniformly continuous,
it follows from \NamedRef{Theorem}{lit:ultra-formula} and \NamedRef{Lemma}{lem:ultra-topology} that
$\NearestExt(q)$
in \eqref{eq:ultra-retraction} is a compatible ultrametric extending
$q$.
By \eqref{eq:ultra-collapse},
the function
$\UltraCollapse$
takes values in
$R$.
Since
$q$
also takes values in
$R$,
the ultrametric
$\NearestExt(q)$
takes values in
$R$.

For
$x,y\in X$,
by nonexpansiveness of
$\Retraction$
and the strong triangle inequality we have
\[
 \AnchorRestriction(\Retraction(x),\Retraction(y))\le d(x,y)\le \AnchorRestriction(\Retraction(x),\Retraction(y))\vee\DistToA(x)\vee\DistToA(y).
\]
Taking the minimum of each side with
$d(x,y)$
and using \eqref{eq:ultra-collapse},
we obtain
\[
 d(x,y)=\AnchorRestriction(\Retraction(x),\Retraction(y))\vee \UltraCollapse(x,y)
       =\NearestExt(\AnchorRestriction)(x,y).
\]
Thus the operator fixes the anchor
$d$.

Fix
$q,s\in\UMet{A}{R}$.
For all
$x,y\in X$
it follows from \eqref{eq:ultra-retraction} that
\[
 \abs{\NearestExt(q)(x,y)-\NearestExt(s)(x,y)}
 \le\abs{q(\Retraction(x),\Retraction(y))-s(\Retraction(x),\Retraction(y))}
 \le\yometdis{A}(q,s).
\]
For every
$t\in R\cup\set{\infty}$,
if
$q\le s\vee t$,
then
$\NearestExt(q)\le\NearestExt(s)\vee t$.
If
$s\le q\vee t$,
then
$\NearestExt(s)\le\NearestExt(q)\vee t$
as well.
Thus every admissible threshold for
$q,s$
is admissible for
$\NearestExt(q),\NearestExt(s)$.
The reverse distance estimates follow by restriction to
$A^2$.
Hence
$\NearestExt$
is isometric for both distances.
The function
$q\vee s$
satisfies the strong triangle inequality.
For
$a\in A$
and
$t>0$
we have
\[
 \yoopenball{a}{t}{q\vee s}=\yoopenball{a}{t}{q}\cap\yoopenball{a}{t}{s}.
\]
These intersections are open in
$A$
and form a neighborhood base at
$a$.
Hence
$q\vee s\in\UMet{A}{R}$.
By \eqref{eq:ultra-retraction} we have
$\NearestExt(q\vee s)=\NearestExt(q)\vee\NearestExt(s)$,
so
$\NearestExt$
preserves finite maxima.
If
$q\le s$,
then
$q\vee s=s$
implies
$\NearestExt(q)\le\NearestExt(s)$.
\end{proof}

For which range sets
$R$
can we use \eqref{eq:ultra-retraction} in every
$R$-valued
ultrametric space?
\begin{proposition}\label{prop:ultra-nearest-range}
Let
$0\in R\subseteq[0,\infty)$.
Consider the following property of the range set.
For every
$R$-valued
ultrametric space
$\MetricSpace{X}{d}$,
every nonempty closed subset
$A\subseteq X$
and each
$x\in X$,
there exists
$a\in A$
with
$d(x,a)=\DistToA(x)$.
This property holds if and only if every nonempty subset of
$R$
with a positive lower bound has a least element.
\end{proposition}
\begin{proof}
Assume that every nonempty subset of
$R$
with a positive lower bound has a least element.
Fix
$\MetricSpace{X}{d}$,
$A$
and
$x$
as in the statement.
If
$x\notin A$,
then by closedness the set
$\set{d(x,a)\mid a\in A}$
has a positive lower bound.
By the condition on the range set there exists
$a_0\in A$
such that
$d(x,a_0)=\min_{a\in A}d(x,a)$.
If
$x\in A$,
then
$x$
itself is a nearest point.

For the converse we argue by contraposition.
Take a nonempty set
$R'\subseteq R$
with a positive lower bound and no least element.
Equip
$X=\set{0}\cup R'$
with the ultrametric
$d$
defined for distinct points
$s,t$
by
$d(s,t)=s\vee t$
(\cite[Definition~2.14]{IshikiHighPower}).
The space
$X$
is discrete since
$\inf R'>0$.
Thus
$R'$
is closed,
but the distance from
$0$
to
$R'$,
namely
$\inf R'$,
is never attained.
\end{proof}
We next use Cauchy sequences and closed balls for the output metric to study when the operator
$\NearestExt$
of \eqref{eq:ultra-retraction} preserves completeness and properness.

\begin{proposition}\label{prop:ultra-preservation}
Under the hypotheses of \NamedRef{Theorem}{thm:ultra-anchor},
let
$\NearestExt$
be the extension operator in \eqref{eq:ultra-retraction}.
If
$\MetricSpace{X}{d}$
is complete,
then
$\NearestExt$
preserves completeness.
\end{proposition}

\begin{proof}
Let
$\MetricSpace{A}{q}$
be complete and let
$\set{x_n}_{n\in\Nzero}$
be a Cauchy sequence with respect to
$\NearestExt(q)$.
By \eqref{eq:ultra-retraction},
the sequence
$\set{\Retraction(x_n)}_{n\in\Nzero}$
is Cauchy in
$\MetricSpace{A}{q}$
and hence converges to some
$a\in A$.
Since
$q$
and
$\AnchorRestriction$
induce the topology of
$A$,
we have
$\AnchorRestriction(\Retraction(x_n),a)\to0$.
By
$\UltraCollapse\le\NearestExt(q)$
and
$d=\NearestExt(\AnchorRestriction)$,
as
$i,j\to\infty$
we obtain
\[
 d(x_i,x_j)=\AnchorRestriction(\Retraction(x_i),\Retraction(x_j))\vee\UltraCollapse(x_i,x_j)\longrightarrow0.
\]
By completeness of
$\MetricSpace{X}{d}$
there exists
$x\in X$
such that
$d(x_n,x)\to0$.
Since
$\NearestExt(q)$
induces the topology of
$X$,
we have
$\NearestExt(q)(x_n,x)\to0$.
\end{proof}

\begin{proposition}\label{prop:ultra-proper}
Under the hypotheses of \NamedRef{Theorem}{thm:ultra-anchor},
let
$\NearestExt$
be the extension operator in \eqref{eq:ultra-retraction}.
If
$\MetricSpace{X}{d}$
is proper,
then
$\NearestExt$
preserves properness.
\end{proposition}
\begin{proof}
Assume that
$\MetricSpace{A}{q}$
is proper.
For
$x\in X$
and
$t\ge0$
put
$D=\yoclosedball{x}{t}{\NearestExt(q)}$.
By \eqref{eq:ultra-retraction} the set
$\Retraction(D)$
lies in the compact closed ball
$\yoclosedball{\Retraction(x)}{t}{q}$
and hence is bounded with respect to
$\AnchorRestriction$.
For each
$y\in D$
we have
\[
 d(x,y)=\AnchorRestriction(\Retraction(x),\Retraction(y))\vee\UltraCollapse(x,y)
 \le\AnchorRestriction(\Retraction(x),\Retraction(y))\vee t.
\]
Thus
$D$
is bounded with respect to
$d$
as well.
Since
$\NearestExt(q)$
and
$d$
induce the same topology,
the closed ball
$D$
is also closed in
$\MetricSpace{X}{d}$.
By properness of
$d$
the set
$D$
is compact.
\end{proof}

\begin{lemma}\label{lem:proper-nearest}
Let
$\MetricSpace{X}{d}$
be a proper metric space and let
$A$
be a nonempty closed subset of
$X$.
Then every
$x\in X$
has a nearest point in
$A$.
\end{lemma}
\begin{proof}
Fix
$x\in X$.
Take
$a_0\in A$
and put
$K=A\cap\yoclosedball{x}{d(x,a_0)}{d}$.
Since
$K$
is nonempty and compact,
there exists
$a\in K$
at which
$d(x,\cdot)$
attains its minimum on
$K$.
If
$b\in A\setminus K$,
then
$d(x,b)>d(x,a_0)\ge d(x,a)$.
Thus
$a$
is a nearest point in
$A$
to
$x$.
\end{proof}

Consequently,
if
$\MetricSpace{X}{d}$
is a proper ultrametric space,
we can use \eqref{eq:ultra-retraction} for every nonempty closed subset.
Moreover,
for any
$q\in\UMet{A}{R}$
the set
$A$
is closed in
$\MetricSpace{X}{\NearestExt(q)}$
and
$\NearestExt(q)\restr A^2=q$.
Hence completeness and properness of the output each pass to the input.
\section{Isometric extensions of ultrametrics fixing an anchor}\label{sec:ultra-general}
Throughout the proofs of \NamedRef{Theorems}{thm:ultra-general} and \ref{thm:ultra-sharp} and \NamedRef{Corollary}{cor:ultra-joint},
let
$\MetricSpace{X}{d}$
be an
$R$-valued
ultrametric space and let
$A$
be a nonempty closed subset of
$X$.
Put
$\AnchorRestriction=d\restr A^2$.
For each input
$q\in\UMet{A}{R}$
put
\[
 \GlueRadius{q}=\umetdis_A^R(q,\AnchorRestriction).
\]

\subsection{Proof of Theorem~\ref*{thm:ultra-general} (extension on closed balls)}\label{subsec:proof-ultra-general}
If
$0<\GlueRadius{q}<\infty$,
we need a single extension operator from
$A\cap B$
to
$B$
for each closed ball
$B$
of radius
$\GlueRadius{q}$
meeting
$A$.
If
$\GlueRadius{q}=\infty$,
we use
$B=X$.
We first state a theorem for range sets containing arbitrarily small positive numbers.

\begin{theorem}[{Extension of ultrametrics by products, Ishiki \cite[Theorem~4.7(1)--(5), (N1)]{IshikiFactorization}}]\label{lit:ultra-factor}
Let
$0\in R'\subseteq[0,\infty)$
and assume that
$0$
is an accumulation point of
$R'\setminus\set{0}$.
Let
$Y$
be an
$R'$-ultrametrizable
space and let
$Z$
be a nonempty closed subset of
$Y$.
Then there exist a retraction
$\Retraction\colon Y\to Z$
and an
$R'$-valued
pseudo-ultrametric
$v$
on
$Y$
vanishing on
$Z^2$
such that the map
$\LocalExt\colon\UMet{Z}{R'}\to\UMet{Y}{R'}$
defined for
$q\in\UMet{Z}{R'}$
and
$x,y\in Y$
by
\[
 \LocalExt(q)(x,y)=q(\Retraction(x),\Retraction(y))\vee v(x,y)
\]
is an ultrametric extension operator isometric with respect to
$\umetdis_Z^{R'}$
and
$\umetdis_Y^{R'}$.
The operator
$\LocalExt$
is monotone and preserves pointwise maxima.
If
$Y$
is completely metrizable,
then we can arrange for
$\LocalExt$
to preserve completeness by a suitable choice of
$\Retraction$
and
$v$.
\end{theorem}

\begin{proof}[Proof of \NamedRef{Theorem}{thm:ultra-general}]
Fix
$q\in\UMet{A}{R}$.
If
$a,b\in A$
and
$q(a,b)\ne d(a,b)$,
then
$q(a,b)\vee d(a,b)$
is at most every admissible threshold for
$q,\AnchorRestriction$.
Thus even if
$\GlueRadius{q}\notin R$
we have for all
$a,b\in A$
\begin{equation}\label{eq:ultra-changed-pair}
 q(a,b)\ne d(a,b)\quad\Longrightarrow\quad
 q(a,b)\vee d(a,b)\le\GlueRadius{q}.
\end{equation}

Let
$0\in R'\subseteq[0,\infty)$.
For an
$R'$-ultrametrizable
space
$Y$
and a nonempty closed subset
$Z$
of
$Y$,
choose a local extension operator
$\LocalExt\colon\UMet{Z}{R'}\to\UMet{Y}{R'}$
as follows.
If
$0$
is an accumulation point of
$R'\setminus\set{0}$,
use \NamedRef{Theorem}{lit:ultra-factor}.
If
$R'\setminus\set{0}$
is nonempty and has a positive lower bound,
then
$Y$
is discrete.
Choose
$c\in R'\setminus\set{0}$
and set the distance between all distinct points equal to
$c$.
Every point then has a nearest point in
$Z$
and we use the operator of \NamedRef{Theorem}{thm:ultra-anchor}.
If
$R'=\set{0}$,
then
$Y=Z$
is a singleton and we use the identity map.
Each such
$\LocalExt$
takes the maximum of the pullback by a retraction and a pseudo-ultrametric independent of the input.
Consequently,
for all
$q,s\in\UMet{Z}{R'}$
and
$t\ge0$
we have
\begin{equation}\label{eq:ultra-local-threshold}
 q\le s\vee t\quad\Longrightarrow\quad
 \LocalExt(q)\le\LocalExt(s)\vee t.
\end{equation}
In particular,
$t$
need not belong to
$R'$.

For each
$0<r\le\infty$
partition
$X$
into the equivalence classes defined by
$d(x,y)\le r$.
If
$r<\infty$,
then each class is a closed ball of radius
$r$
that is also open.
If
$r=\infty$,
then the only class is
$X$.
For each class
$B$
put
$\BallTrace{B}=A\cap B$.
When
$\BallTrace{B}\ne\EmptySet$,
take
$Y=B$,
$Z=\BallTrace{B}$
and
$R'=R\cap[0,r]$
and fix one extension operator
$\LocalBallExt{r}{B}$.
We choose
$\LocalBallExt{r}{B}$
once for each pair
$(r,B)$,
independently of the input
$q$
with
$\GlueRadius{q}=r$.

Put
$\GluedExt(\AnchorRestriction)=d$.
If
$q\ne\AnchorRestriction$,
put
$r=\GlueRadius{q}>0$.
By \eqref{eq:ultra-changed-pair},
for each class
$B$
meeting
$A$
the restriction
$q\restr\BallTrace{B}^2$
takes values in
$R\cap[0,r]$,
and on pairs of points of
$A$
in distinct classes we have
$q=d$.
For
$x,y\in X$
define
\begin{equation}\label{eq:ultra-glued}
 \GluedExt(q)(x,y)=
 \begin{cases}
 \LocalBallExt{r}{B}(q\restr\BallTrace{B}^2)(x,y),
      & x,y\in B,\ \BallTrace{B}\ne\EmptySet,\\
 d(x,y),& \text{otherwise}
 \end{cases}.
\end{equation}
Distances within a class are at most
$r$.
Distances between distinct classes exceed
$r$
and are independent of the representatives.
Thus for three points in exactly two classes the two longer sides are equal.
For three points in three distinct classes the strong triangle inequality follows from that for
$d$.
Each class is also open for
$\GluedExt(q)$
and the topology within each class is unchanged.
Thus
$\GluedExt(q)$
extends
$q$
and is a compatible
$R$-valued
ultrametric.

Finally we prove isometry for
$q,s\in\UMet{A}{R}$.
First assume that
$\GlueRadius{q}=\GlueRadius{s}=r>0$
and let
$t\in R\cup\set{\infty}$
be an admissible threshold for
$q,s$.
If
$t=\infty$,
it is also admissible for the outputs.
If
$t<\infty$,
then in each class
$B$
with
$\BallTrace{B}\ne\EmptySet$
we used the same
$\LocalBallExt{r}{B}$
on the two restrictions,
so we can apply \eqref{eq:ultra-local-threshold} in both directions.
Within classes with
$\BallTrace{B}=\EmptySet$
and between distinct classes both outputs agree with
$d$.
Thus
$t$
is an admissible threshold for
$\GluedExt(q),\GluedExt(s)$.
If both radii are
$0$,
then
$q=s=\AnchorRestriction$.

Now assume that
$\GlueRadius{q}\ne\GlueRadius{s}$.
If
$\GlueRadius{q}=0$,
then
$\GluedExt(q)=d$.
If
$\GlueRadius{q}>0$,
then by \eqref{eq:ultra-glued},
for all
$x,y\in X$
with
$\GluedExt(q)(x,y)\ne d(x,y)$
both values are at most
$\GlueRadius{q}$.
Thus every admissible threshold for
$q,\AnchorRestriction$
is also admissible for
$\GluedExt(q),d$
and hence
$\umetdis_X^R(\GluedExt(q),d)\le\GlueRadius{q}$.
We also have
$\umetdis_X^R(\GluedExt(s),d)\le\GlueRadius{s}$,
so the strong triangle inequality implies
\[
 \umetdis_X^R(\GluedExt(q),\GluedExt(s))
 \le\GlueRadius{q}\vee\GlueRadius{s}=\umetdis_A^R(q,s).
\]
The last equality follows from the fact that in an ultrametric triangle with two unequal sides the third side has the length of the longer one.
In each case the reverse inequality follows by restricting
$\GluedExt(q),\GluedExt(s)$
to
$A^2$.
\end{proof}

\subsection{Proofs of Theorem~\ref*{thm:ultra-sharp} and Corollary~\ref*{cor:ultra-joint} (preservation of completeness and properness)}\label{subsec:proof-ultra-sharp}
To preserve completeness we modify the choice of local operators on closed balls meeting
$A$.
For closed balls disjoint from
$A$
we use the following theorem.

\begin{theorem}[{Ishiki \cite[Proposition~2.18]{IshikiUltrametricInterpolation}}]\label{lit:ultra-complete}
Let
$0\in R'\subseteq[0,\infty)$.
A topological space
$Y$
admits a complete compatible
$R'$-valued
ultrametric if and only if
$Y$
is completely metrizable and
$R'$-ultrametrizable.
\end{theorem}

\begin{lemma}\label{lem:ultra-positive-complete}
Let
$\MetricSpace{X}{d}$,
$A$
and
$\AnchorRestriction$
be as in \NamedRef{Theorem}{thm:ultra-general}.
If
$X$
is completely metrizable,
then we can choose an extension operator
$\GluedExt$
satisfying \eqref{eq:ultra-isometry} such that for every complete input
$q$
distinct from
$\AnchorRestriction$
the output
$\GluedExt(q)$
is complete.
\end{lemma}
\begin{proof}
In \eqref{eq:ultra-glued},
for each
$0<r\le\infty$
and each class
$B$
put
$R'=R\cap[0,r]$.
Since
$B$
is closed in
$X$,
it is completely metrizable.
Assume first that
$\BallTrace{B}\ne\EmptySet$.
If
$0$
is an accumulation point of
$R'\setminus\set{0}$,
then by \NamedRef{Theorem}{lit:ultra-factor} we can choose
$\LocalBallExt{r}{B}$
to preserve completeness.
Otherwise every Cauchy sequence for an
$R'$-valued
ultrametric is eventually constant.
If
$\BallTrace{B}=\EmptySet$,
replace
$d\restr B^2$
by a fixed complete compatible
$R'$-valued
ultrametric on
$B$
obtained from \NamedRef{Theorem}{lit:ultra-complete}.
We retain
$\GluedExt(\AnchorRestriction)=d$.
Take
$q,s\in\UMet{A}{R}$
and assume that
$\GlueRadius{q}=\GlueRadius{s}=r>0$.
In each class with
$\BallTrace{B}\ne\EmptySet$
we use the same
$\LocalBallExt{r}{B}$
and apply \eqref{eq:ultra-local-threshold} in both directions.
In classes with
$\BallTrace{B}=\EmptySet$
both outputs agree with the same complete metric and between distinct classes both agree with
$d$.
Thus every admissible threshold for
$q,s$
is admissible for the outputs.
For each input
$q\ne\AnchorRestriction$,
the values of
$\GluedExt(q)$
and
$d$
can differ only on pairs in the same class of radius
$\GlueRadius{q}$,
where both values are at most
$\GlueRadius{q}$.
Thus every admissible threshold for
$q,\AnchorRestriction$
is also admissible for
$\GluedExt(q),d$.
Taking infima yields
$\umetdis_X^R(\GluedExt(q),d)\le\GlueRadius{q}$.
For
$q=\AnchorRestriction$
both sides vanish.
For inputs with distinct radii the strong triangle inequality yields the upper bound as in the proof of \NamedRef{Theorem}{thm:ultra-general}.
Restriction to
$A^2$
proves the reverse inequality.

Let
$q\in\UMet{A}{R}$
be complete with
$q\ne\AnchorRestriction$
and put
$r=\GlueRadius{q}>0$.
If
$\BallTrace{B}\ne\EmptySet$,
then
$\BallTrace{B}$
is closed in
$A$,
so
$q\restr\BallTrace{B}^2$
is complete.
Hence its extension by
$\LocalBallExt{r}{B}$
is complete.
If
$\BallTrace{B}=\EmptySet$,
we already chose a complete ultrametric on
$B$.
If
$r=\infty$,
then
$B=X$
and
$\GluedExt(q)$
is complete on
$X$.
If
$0<r<\infty$,
then distances between distinct classes exceed
$r$.
Hence every Cauchy sequence with respect to
$\GluedExt(q)$
eventually lies in one class and converges there.
\end{proof}

\begin{proof}[Proof of \NamedRef{Theorem}{thm:ultra-sharp}]
If
$\GluedExt$
preserves
$\MetricProperty$
and
$\MetricSpace{A}{\AnchorRestriction}$
has
$\MetricProperty$,
then since
$\GluedExt(\AnchorRestriction)=d$
the space
$\MetricSpace{X}{d}$
has
$\MetricProperty$
as well.
Conversely,
assume that if
$\MetricSpace{A}{\AnchorRestriction}$
has
$\MetricProperty$,
then
$\MetricSpace{X}{d}$
has
$\MetricProperty$.

In \ref{item:ultra-complete} use the operator
$\GluedExt$
of \NamedRef{Lemma}{lem:ultra-positive-complete}.
If the remaining input
$q=\AnchorRestriction$
is complete,
then by hypothesis
$\GluedExt(\AnchorRestriction)=d$
is complete as well.

In \ref{item:ultra-proper} choose a proper compatible
$R$-valued
ultrametric
$\ProperAnchor$
on
$X$.
By \NamedRef{Lemma}{lem:proper-nearest}, \NamedRef{Theorem}{thm:ultra-anchor}, and \NamedRef{Proposition}{prop:ultra-proper},
for
$\ProperAnchor$
the operator
$\NearestExt$
in \eqref{eq:ultra-retraction} preserves properness.
For
$d$
take the operator
$\GluedExt$
of \NamedRef{Theorem}{thm:ultra-general}.
Put
$\youcclq{\AnchorRestriction}=\set{q\in\UMet{A}{R}\mid\GlueRadius{q}<\infty}$
and for
$q\in\UMet{A}{R}$
define
\begin{equation}\label{eq:ultra-proper-switch}
 \ProperExt(q)=
 \begin{cases}
  \GluedExt(q),&q\in\youcclq{\AnchorRestriction},\\
  \NearestExt(q),&q\notin\youcclq{\AnchorRestriction}
 \end{cases}.
\end{equation}
Since
$\AnchorRestriction\in\youcclq{\AnchorRestriction}$,
we have
$\ProperExt(\AnchorRestriction)=d$.
If
$q\in\youcclq{\AnchorRestriction}$
and
$s\notin\youcclq{\AnchorRestriction}$,
then
$\GlueRadius{q}<\infty=\GlueRadius{s}$.
By the strong triangle inequality and restriction to
$A^2$
we have
\[
 \infty=\umetdis_A^R(q,s)\le\umetdis_X^R(\ProperExt(q),\ProperExt(s)).
\]
If both inputs belong to
$\youcclq{\AnchorRestriction}$,
use the isometry of
$\GluedExt$.
If neither does,
use the isometry of
$\NearestExt$.
Thus
$\ProperExt$
is isometric.

To prove preservation of properness,
let
$Y$
be an
$R$-ultrametrizable
space.
For any
$p,s\in\UMet{Y}{R}$
we have
$\yometdis{Y}(p,s)\le\umetdis_Y^R(p,s)$.
Indeed,
if
$t$
is an admissible threshold for
$p,s$,
then on pairs where the values differ both are at most
$t$.
Thus
$\yometdis{Y}(p,s)\le t$
and we take the infimum over
$t$.

Take a proper input
$q\in\youcclq{\AnchorRestriction}$.
Since
$\yometdis{A}(q,\AnchorRestriction)\le\GlueRadius{q}<\infty$,
it follows from \NamedRef{Corollary}{cor:proper-component} that
$\AnchorRestriction$
is proper.
By hypothesis
$d$
is proper as well.
Moreover,
\[
 \yometdis{X}(\GluedExt(q),d)\le\umetdis_X^R(\GluedExt(q),d)=\GlueRadius{q}<\infty.
\]
Thus by \NamedRef{Corollary}{cor:proper-component} again,
$\ProperExt(q)=\GluedExt(q)$
is proper.
Outside
$\youcclq{\AnchorRestriction}$
the operator
$\NearestExt$
preserves properness.
\end{proof}

\begin{proof}[Proof of \NamedRef{Corollary}{cor:ultra-joint}]
If
$\GluedExt$
satisfies \eqref{eq:ultra-isometry} and preserves both properties,
then
$\GluedExt(\AnchorRestriction)=d$
implies that each property of
$\AnchorRestriction$
passes to
$d$.
Conversely,
assume that if
$\AnchorRestriction$
is complete,
then
$d$
is complete,
and that if
$\AnchorRestriction$
is proper,
then
$d$
is proper.
Since
$X$
admits a proper compatible ultrametric,
it is completely metrizable.
Choose a proper compatible
$R$-valued
ultrametric
$\ProperAnchor$
on
$X$
and take
$\NearestExt$
in \eqref{eq:ultra-retraction} for this anchor.
In \eqref{eq:ultra-proper-switch} take for
$\GluedExt$
the operator fixing
$d$
obtained in \NamedRef{Theorem}{thm:ultra-sharp} under \ref{item:ultra-complete}.
Since
$\ProperAnchor$
is complete,
it follows from \NamedRef{Proposition}{prop:ultra-preservation} that
$\NearestExt$
also preserves completeness.
Thus if a complete input
$q$
belongs to
$\youcclq{\AnchorRestriction}$,
then
$\ProperExt(q)=\GluedExt(q)$
is complete.
Otherwise
$\ProperExt(q)=\NearestExt(q)$
is complete.
Since
$\GluedExt$
remains isometric and
$\GluedExt(\AnchorRestriction)=d$,
the proof of preservation of properness also applies to
$\ProperExt$.
\end{proof}
\section{Interpolation of ultrametrics on a discrete family}\label{sec:ultra-interpolation}
When we replace the restriction of an anchor
$d$
on each member of a discrete family of closed sets by another ultrametric,
how small can the displacement from
$d$
on the whole space be?

Let
$\MetricSpace{X}{d}$
be an
$R$-valued
ultrametric space,
let
$\IndexSet$
be a nonempty set and let
$\set{A_i}_{i\in\IndexSet}$
be a discrete family of nonempty closed subsets of
$X$.
That is,
every point of
$X$
has a neighborhood meeting at most one
$A_i$.
For each
$i\in\IndexSet$
prescribe
$q_i\in\UMet{A_i}{R}$.
We call
$p\in\UMet{X}{R}$
an \emph{interpolation} of
$\set{q_i}_{i\in\IndexSet}$
if for every
$i\in\IndexSet$
we have
$p\restr A_i^2=q_i$.
We denote the set of all interpolations by
$\Interpolants$.
For
$i\in\IndexSet$
let
$\LocalGap{i}$
denote the \emph{displacement} on
$A_i$,
and let
$\InterpolationGap$
denote the supremum of these displacements.
Namely,
\[
 \LocalGap{i}=\umetdis_{A_i}^R(q_i,d\restr A_i^2),\qquad
 \InterpolationGap=\sup_{i\in\IndexSet}\LocalGap{i}.
\]

Let
$1\le C<\infty$.
If for each nonempty bounded set
$R'\subseteq R$
there exists
$u\in R$
with
$\sup R'\le u\le C\sup R'$,
then we say that
$R$
is \emph{$C$-quasi-complete} (\cite[p.~120, just before Theorem~1.4]{IshikiUltrametricInterpolation}).
The author obtained the following estimate under
$C$-quasi-completeness.

\begin{theorem}[{Ishiki \cite[Theorem~1.4, displacement estimate]{IshikiUltrametricInterpolation}}]\label{lit:ultra-interpolation}
If
$R$
is
$C$-quasi-complete,
then the inequality
\[
 \InterpolationGap\le\umetdis_X^R(p,d)\le C\InterpolationGap
\]
holds for some interpolation
$p\in\Interpolants$.
\end{theorem}

Without assuming
$C$-quasi-completeness,
we need to determine how closely we can approximate
$\InterpolationGap$
from above by elements of
$R$.
For
$0\le t\le\infty$
put
\[
 \RangeBound{t}=\inf\bigl(\set{u\in R\mid t\le u}\cup\set{\infty}\bigr).
\]
The number
$\RangeBound{t}$
need not belong to
$R$.
To construct an interpolation we use the following theorem on disjoint sums of ultrametric spaces.

\begin{theorem}[{Ishiki \cite[Lemma~5.3]{IshikiUltrametricInterpolation}}]\label{lit:ultra-sum}
Let
$0\in S\subseteq[0,\infty)$
and
$c\in S\setminus\set{0}$.
Let
$\set{\MetricSpace{Y_i}{s_i}}_{i\in\IndexSet}$
be a family of pairwise disjoint
$S$-valued
ultrametric spaces.
Then the topological sum
$Y=\coprod_{i\in\IndexSet}Y_i$
admits a compatible
$S$-valued
ultrametric
$h$
extending each
$s_i$
such that if
$i\ne j$,
$x\in Y_i$
and
$y\in Y_j$,
then
$h(x,y)\ge c$.
\end{theorem}

We apply \NamedRef{Theorem}{lit:ultra-sum} within the classes determined by the displacement
$\InterpolationGap$.
The minimum need not be a value in
$R$.
\begin{theorem}[Minimum displacement under interpolation]\label{thm:ultra-min-displacement}
Let
$0\in R\subseteq[0,\infty)$
and let
$\MetricSpace{X}{d}$
be an
$R$-valued
ultrametric space.
Let
$\IndexSet\ne\EmptySet$
and let
$\set{A_i}_{i\in\IndexSet}$
be a discrete family of nonempty closed subsets of
$X$.
For each
$i\in\IndexSet$
prescribe
$q_i\in\UMet{A_i}{R}$.
Then the set
$\Interpolants$
of interpolations is nonempty and
\begin{equation}\label{eq:ultra-min-displacement}
 \min_{p\in\Interpolants}\umetdis_X^R(p,d)=\RangeBound{\InterpolationGap}.
\end{equation}
\end{theorem}
\begin{proof}
For an interpolation
$p$
and the anchor
$d$,
every admissible threshold
$t$
is also admissible,
by restriction to each
$A_i^2$,
for
$q_i$
and
$d\restr A_i^2$.
Hence for every
$i$
we have
$t\ge\LocalGap{i}$,
so
$t\ge\InterpolationGap$.
Since
$t\in R\cup\set{\infty}$,
taking the infimum over admissible thresholds yields
$\umetdis_X^R(p,d)\ge\RangeBound{\InterpolationGap}$.

If
$\InterpolationGap=0$,
then
$p=d$
attains the minimum.
Assume that
$\InterpolationGap>0$.
We first construct an interpolation on
$Y=\bigcup_{i\in\IndexSet}A_i$.
The set
$Y$
is closed by discreteness of the family (\cite[Proposition~5.5]{IshikiUltrametricInterpolation}).
Partition
$Y$
into the equivalence classes
$B$
defined by
$d(x,y)\le\InterpolationGap$
and put
$S=R\cap[0,\InterpolationGap]$.
If
$\InterpolationGap=\infty$,
then
$B=Y$.
For
$i\in\IndexSet$
and
$x,y\in A_i$,
applying \eqref{eq:ultra-changed-pair} to
$q_i$
and
$d\restr A_i^2$
yields
\[
 q_i(x,y)\ne d(x,y)
 \quad\Longrightarrow\quad q_i(x,y)\vee d(x,y)\le\LocalGap{i}\le\InterpolationGap.
\]
Thus
$q_i$
restricted to
$A_i\cap B$
takes values in
$S$
and on pairs of points of
$A_i$
in distinct classes it agrees with
$d$.
Since
$\InterpolationGap>0$,
at least one
$A_i$
contains a pair with
$q_i(x,y)\ne d(x,y)$,
so
$S$
contains a positive element
$c$.

Each class
$B$
is the topological sum of the nonempty intersections
$A_i\cap B$.
Indeed,
by discreteness of the family each
$A_i$
is clopen in
$Y$.
Apply \NamedRef{Theorem}{lit:ultra-sum} with range set
$S$
and positive number
$c$
to obtain
$\PieceMetric{B}\in\UMet{B}{S}$
extending each
$q_i\restr(A_i\cap B)^2$.
In particular,
points of
$B$
in distinct members of the family are at distance at least
$c$
with respect to
$\PieceMetric{B}$.
For
$x,y\in Y$
define
\[
 q_Y(x,y)=
 \begin{cases}
  \PieceMetric{B}(x,y),&x,y\text{ belong to the same class }B,\\
  d(x,y),&x,y\text{ belong to distinct classes}
 \end{cases}.
\]
Each class
$B$
has diameter at most
$\InterpolationGap$
with respect to
$\PieceMetric{B}$.
The distance with respect to
$d$
between distinct classes exceeds
$\InterpolationGap$
and is independent of the representatives by the strong triangle inequality.
Thus for three points in exactly two classes the two longer sides are equal,
and for points in three distinct classes
$q_Y$
agrees with
$d$.
Each class is open for both
$d$
and
$q_Y$.
Since
$\PieceMetric{B}$
induces the topology of
$B$,
we obtain
$q_Y\in\UMet{Y}{R}$.

Fix
$i\in\IndexSet$
and let
$x,y\in A_i$.
If a single class
$B$
contains
$x,y$,
then
$q_Y(x,y)=\PieceMetric{B}(x,y)=q_i(x,y)$.
If the points lie in distinct classes,
then
$q_Y(x,y)=d(x,y)=q_i(x,y)$.
On pairs where
$q_Y$
and
$d\restr Y^2$
differ,
both values are at most
$\InterpolationGap$.
Thus every element of
$R\cup\set{\infty}$
at least
$\InterpolationGap$
is an admissible threshold.

Finally,
apply \NamedRef{Theorem}{thm:ultra-general} to the closed subset
$Y\subseteq X$
with anchor
$d$.
Then
$p=\GluedExt(q_Y)$
is an interpolation.
By
$\GluedExt(d\restr Y^2)=d$
and isometry we obtain
\[
 \umetdis_X^R(p,d)=\umetdis_Y^R(q_Y,d\restr Y^2)\le\RangeBound{\InterpolationGap}.
\]
Together with the lower bound this proves \eqref{eq:ultra-min-displacement}.
\end{proof}

\begin{corollary}\label{cor:ultra-min-complete}
Under the hypotheses of \NamedRef{Theorem}{thm:ultra-min-displacement},
assume that
$X$
is completely metrizable and every
$q_i$
is complete.
Then a complete interpolation attains the minimum in \eqref{eq:ultra-min-displacement} if and only if
$\InterpolationGap>0$
or
$d$
is complete.
\end{corollary}
\begin{proof}
Assume that
$\InterpolationGap>0$.
Use the positive number
$c\in R\cap[0,\InterpolationGap]$
and the ultrametric space
$\MetricSpace{Y}{q_Y}$
chosen in the proof of \NamedRef{Theorem}{thm:ultra-min-displacement}.
Take a Cauchy sequence
$\set{x_n}_{n\in\Nzero}$
in
$\MetricSpace{Y}{q_Y}$.
Choose
$k\in\Nzero$
such that whenever
$j,n\ge k$
we have
$q_Y(x_j,x_n)<c$.
Since distances between distinct classes exceed
$\InterpolationGap$,
for
$n\ge k$
the point
$x_n$
belongs to the class
$B$
containing
$x_k$.
Within
$B$
any two points in distinct sets
$A_i$
are at distance at least
$c$,
so
$\set{x_n\mid n\ge k}$
lies in a single intersection
$A_i\cap B$.
Since
$A_i\cap B$
is closed in
$\MetricSpace{A_i}{q_i}$
and
$q_i$
is complete,
the sequence converges.
Hence
$q_Y$
is complete.
Since
$\InterpolationGap>0$,
we have
$q_Y\ne d\restr Y^2$.
Using the operator
$\GluedExt$
of \NamedRef{Lemma}{lem:ultra-positive-complete},
we obtain a complete interpolation
$\GluedExt(q_Y)$
attaining the minimum by isometry.

When
$\InterpolationGap=0$,
the minimum in \eqref{eq:ultra-min-displacement} is
$0$
and only
$d$
attains it.
\end{proof}

In \cite[end of Theorem~1.4]{IshikiUltrametricInterpolation} the author states that if
$X$
is completely metrizable and each
$q_i$
is complete,
then one can choose a complete interpolation satisfying the estimate in \NamedRef{Theorem}{lit:ultra-interpolation}.
When
$\InterpolationGap=0$,
however,
the upper bound is zero,
forcing
$p=d$.
As in the metric case (\NamedRef{Example}{ex:metric-zero-displacement}),
if the anchor
$d$
is incomplete,
no complete interpolation satisfies this estimate.

\begin{example}\label{ex:ultra-zero-displacement}
When
$\InterpolationGap=0$,
even if
$X$
is completely metrizable and each
$q_i$
is complete,
there need not exist a complete interpolation satisfying the estimate in \NamedRef{Theorem}{lit:ultra-interpolation}.
\end{example}
\begin{proof}
Let
$R=[0,\infty)$
and
$X=\Nzero$.
For
$i\in\Nzero$
put
$d(i,i)=0$
and for
distinct
$i,j\in\Nzero$
put
$d(i,j)=2^{-i}\vee 2^{-j}$.
Then
$R$
is
$1$-quasi-complete.
Since for each
$i\in\Nzero$
we have
$\yoopenball{i}{2^{-i}}{d}=\set{i}$,
the space
$X$
is discrete and hence completely metrizable.
For
$n\in\Nzero$
put
$x_n=n$.
For
$i,j\ge n$
we have
$d(x_i,x_j)\le2^{-n}$,
so
$\set{x_n}_{n\in\Nzero}$
is Cauchy with respect to
$d$.
Every point is isolated,
so the sequence fails to converge.
For the family consisting only of
$A_0=\set{0,1}$
prescribe
$q_0=d\restr A_0^2$.
Then
$q_0$
is complete and
$\InterpolationGap=0$.
By \NamedRef{Corollary}{cor:ultra-min-complete} no complete interpolation has displacement
$0$.
\end{proof}

\begin{corollary}\label{cor:ultra-attained}
If for some
$j\in\IndexSet$
we have
$\LocalGap{j}=\InterpolationGap$,
then the minimum displacement under interpolation is
$\InterpolationGap$.
In particular,
for a finite family the minimum equals
$\InterpolationGap$
for every range set.
\end{corollary}
\begin{proof}
Fix
$j\in\IndexSet$
such that
$\LocalGap{j}=\InterpolationGap$.
All admissible thresholds for
$q_j$
and
$d\restr A_j^2$
are at least
$\InterpolationGap$
and their infimum is
$\InterpolationGap$.
Thus
$\InterpolationGap\le\RangeBound{\InterpolationGap}\le\LocalGap{j}=\InterpolationGap$
and we can apply \NamedRef{Theorem}{thm:ultra-min-displacement}.
\end{proof}

\begin{example}\label{ex:ultra-gap}
For
$R=[0,1)$
there exist an
$R$-valued
ultrametric space
$\MetricSpace{X}{d}$,
a discrete family of countably many two-point sets and prescribed compatible
$R$-valued
ultrametrics on these sets such that
$\InterpolationGap=1$,
yet for every interpolation
$p$
we have
$\umetdis_X^R(p,d)=\infty$.
\end{example}
\begin{proof}
Let
$X=\Nzero\times\set{0,1}$
and let
$d$
be the ultrametric for which all distinct points are at distance
$1/2$.
For each
$n\in\Nzero$
put
$A_n=\set{n}\times\set{0,1}$
and prescribe on
$A_n$
the distance
$q_n((n,0),(n,1))=1-2^{-(n+2)}$.
Then
$X$
is discrete and
$\LocalGap{n}=1-2^{-(n+2)}$
implies
$\InterpolationGap=1$.
Since
$R$
has no element greater than or equal to
$1$,
the right-hand side of \eqref{eq:ultra-min-displacement} is
$\RangeBound{1}=\infty$.
\end{proof}

In \NamedRef{Example}{ex:ultra-gap} no finite
$C$
satisfies the estimate of \NamedRef{Theorem}{lit:ultra-interpolation}.
We next fix the factor
$C$
and determine the condition on the range set required for all discrete families.

\begin{proposition}\label{prop:ultra-range-criterion}
Let
$0\in R\subseteq[0,\infty)$
and
$1\le C<\infty$.
Consider the following requirement.
For every
$R$-valued
ultrametric space
$\MetricSpace{X}{d}$,
every discrete family
$\set{A_i}_{i\in\IndexSet}$
of nonempty closed subsets with
$\IndexSet\ne\EmptySet$
and every choice of
$q_i\in\UMet{A_i}{R}$,
there exists an interpolation
$p$
satisfying
$\umetdis_X^R(p,d)\le C\InterpolationGap$.
This requirement holds if and only if for every nonempty bounded set
$R'\subseteq R$
we have
\begin{equation}\label{eq:ultra-range-criterion}
 \RangeBound{\sup R'}\le C\sup R'.
\end{equation}
\end{proposition}
\begin{proof}
First assume \eqref{eq:ultra-range-criterion}.
If
$\InterpolationGap=\infty$,
then by \NamedRef{Theorem}{thm:ultra-min-displacement} an interpolation exists and every interpolation satisfies the estimate.
Let
$\InterpolationGap<\infty$.
If some
$\LocalGap{i}$
equals
$\InterpolationGap$,
we can apply \NamedRef{Corollary}{cor:ultra-attained}.
Assume that for every
$i$
we have
$\LocalGap{i}<\InterpolationGap<\infty$.
For each
$i\in\IndexSet$,
the admissible thresholds for
$q_i$
and
$d\restr A_i^2$
have infimum
$\LocalGap{i}<\InterpolationGap$.
Choose such a threshold
$u_i\in R$
with
$\LocalGap{i}\le u_i<\InterpolationGap$.
Put
$R'=\set{u_i\mid i\in\IndexSet}$.
Since
$\LocalGap{i}\le u_i<\InterpolationGap$
for every
$i$,
we have
$\sup R'=\InterpolationGap$.
By \eqref{eq:ultra-min-displacement} and \eqref{eq:ultra-range-criterion},
\[
 \min_{p\in\Interpolants}\umetdis_X^R(p,d)=\RangeBound{\sup R'}\le C\sup R'=C\InterpolationGap.
\]
Thus some interpolation satisfies the required bound.

Conversely,
assume that for every discrete family we can achieve displacement at most
$C\InterpolationGap$.
Take a nonempty bounded set
$R'\subseteq R$
and put
$t=\sup R'$.
If
$t\in R$,
then
$\RangeBound{t}=t$.
If
$t\notin R$,
we can choose from
$R'$
a positive number
$s$
and a sequence
$\set{r_n}_{n\in\Nzero}$
such that
$s<r_0<r_1<\cdots$
and
$r_n\to t$.
Equip
$X=\Nzero\times\set{0,1}$
with the ultrametric
$d$
having constant distance
$s$
between distinct points.
For each
$n\in\Nzero$
put
$A_n=\set{n}\times\set{0,1}$
and prescribe
$q_n((n,0),(n,1))=r_n$.
Since
$X$
is discrete,
$\set{A_n}_{n\in\Nzero}$
is a discrete family of closed sets.
By
$\LocalGap{n}=r_n$
we have
$\InterpolationGap=t$,
so the hypothesis and \eqref{eq:ultra-min-displacement} imply
$\RangeBound{t}\le Ct$.
\end{proof}

\begin{example}\label{ex:ultra-strict}
For every
$1\le C<\infty$
the condition \eqref{eq:ultra-range-criterion} is strictly weaker than
$C$-quasi-completeness.
\end{example}
\begin{proof}
Fix
$1\le C<\infty$.
If
$R$
is
$C$-quasi-complete,
then for every nonempty bounded subset
$R'\subseteq R$
we can choose
$u\in R$
with
$\sup R'\le u\le C\sup R'$.
Hence
$\RangeBound{\sup R'}\le u\le C\sup R'$.
Now put
$R=[0,1)\cup(C,\infty)$.
For any nonempty bounded subset
$R'\subseteq R$,
either
$\sup R'\in R$
or
$\sup R'=1$.
In the former case
$\RangeBound{\sup R'}=\sup R'$,
and in the latter
$\RangeBound{1}=C$.
Thus \eqref{eq:ultra-range-criterion} holds.
For
$R'=[0,1)$
we have
$\sup R'=1$
and
$R\cap[1,C]=\EmptySet$,
so
$R$
fails to be
$C$-quasi-complete.
\end{proof}
\section{Preservation of finite maxima and monotonicity}\label{sec:ultra-order}
The operator
$\NearestExt$
of \NamedRef{Theorem}{thm:ultra-anchor} satisfies
$\NearestExt(q\vee s)=\NearestExt(q)\vee\NearestExt(s)$
for any two inputs
$q,s$.
In the proof of \NamedRef{Theorem}{thm:ultra-general},
when
$\GlueRadius{q}\ne\GlueRadius{s}$
we chose the extensions separately on balls of different radii.
If the range set
$R$
is closed,
we can preserve finite maxima without assuming the existence of nearest points.

\begin{proposition}\label{prop:ultra-closed-max}
Let
$R$
be a closed subset of
$[0,\infty)$
containing
$0$,
let
$\MetricSpace{X}{d}$
be an
$R$-valued
ultrametric space and let
$A$
be a nonempty closed subset of
$X$.
Then there exists an ultrametric extension operator
$\MaxExt\colon\UMet{A}{R}\to\UMet{X}{R}$
fixing
$d$,
isometric with respect to
$\umetdis_A^R$
and
$\umetdis_X^R$
and preserving the pointwise maximum of every nonempty finite family of inputs.
In particular,
$\MaxExt$
is monotone.
If
$\MetricSpace{X}{d}$
is complete,
then we can choose
$\MaxExt$
to preserve completeness.
If
$\MetricSpace{X}{d}$
is proper,
then we can choose
$\MaxExt$
to preserve both completeness and properness.
\end{proposition}
We prove \NamedRef{Proposition}{prop:ultra-closed-max} in Appendix~\ref{sec:one-point},
Section~\ref{subsec:proof-closed-max}.
We partition
$X\setminus A$
into open balls.
In \NamedRef{Lemmas}{lem:ultra-one-point} and \ref{lem:ultra-simultaneous} we extend the input ultrametrics to one representative of each ball and then to all of
$X$.

When the range set fails to be closed,
fixing the anchor can be incompatible with monotonicity.
\begin{proposition}\label{prop:ultra-order-obstruction}
Let
$0\in R\subseteq[0,\infty)$
and assume that
$R\setminus\set{0}\ne\EmptySet$.
If
$\RangeInf=\inf(R\setminus\set{0})>0$
and
$\RangeInf\notin R$,
then there exist a bounded complete
$R$-valued
ultrametric space
$\MetricSpace{X}{d}$
and a clopen subset
$A$
with a one-point complement for which no monotone ultrametric extension operator
$\UMet{A}{R}\to\UMet{X}{R}$
fixes
$d$.
\end{proposition}
\begin{proof}
Take
$\alpha\in R\setminus\set{0}$
and choose a strictly decreasing sequence
$\set{u_n}_{n\in\Nzero}$
in
$R$
satisfying
$\RangeInf<u_n<\alpha$
and
$u_n\downarrow \RangeInf$.
Equip
$X=\set{0,\alpha}\cup\set{u_n\mid n\in\Nzero}$
with the ultrametric defined for distinct points
$s,t$
by
$d(s,t)=s\vee t$
(see the proof of \NamedRef{Proposition}{prop:ultra-nearest-range}).
All positive distances lie between
$\RangeInf$
and
$\alpha$,
so
$\MetricSpace{X}{d}$
is discrete,
bounded and complete.

Let
$A=X\setminus\set{0}$
and define
$f\colon A\to X$
by
$f(\alpha)=0$
and
$f(u_n)=u_n$
for
$n\in\Nzero$.
For
$a,b\in A$
put
$q(a,b)=d(f(a),f(b))$.
Since
$f$
is injective and
$X$
is discrete,
$q\in\UMet{A}{R}$.
Put
$\AnchorRestriction=d\restr A^2$.
For
$i,j\in\Nzero$
we have
$q(u_i,u_j)=\AnchorRestriction(u_i,u_j)$,
and for
$n\in\Nzero$
we have
$q(\alpha,u_n)=u_n<\alpha=\AnchorRestriction(\alpha,u_n)$.
Hence
$q\le\AnchorRestriction$.
For the sake of contradiction,
suppose that there exists a monotone extension operator fixing
$d$.
Denote it by
$\GluedExt$
and put
$p=\GluedExt(q)$.
By monotonicity and the anchor condition,
$p\le\GluedExt(\AnchorRestriction)=d$.
By the strong triangle inequality and
$p\restr A^2=q$,
for all
$n\in\Nzero$
we have
\[
 p(0,\alpha)\le p(0,u_n)\vee q(u_n,\alpha)\le u_n.
\]
Since
$R\cap[0,\RangeInf]=\set{0}$,
we conclude that
$p(0,\alpha)=0$,
a contradiction.
\end{proof}

For example,
$R=\set{0}\cup\set{1+2^{-n}\mid n\in\Nzero}$
satisfies the hypotheses of \NamedRef{Proposition}{prop:ultra-order-obstruction}.
By \NamedRef{Theorem}{thm:ultra-general} there exists an isometric extension operator fixing the anchor.
In the example of \NamedRef{Proposition}{prop:ultra-order-obstruction} no such operator is monotone.
\appendix
\section{An ultrametric extension preserving finite maxima}\label{sec:one-point}\label{sec:ultra-one-point}
We prove \NamedRef{Proposition}{prop:ultra-closed-max} for a closed range set.
When adjoining a point we truncate distances at a level determined by the anchor
$d$.
Choosing this level independently of the input
$q$
makes the one-point extension commute with binary maxima.

\begin{lemma}\label{lem:ultra-one-point}
Let
$R$
be a closed subset of
$[0,\infty)$
containing
$0$.
Let
$\MetricSpace{Y\cup\set{x}}{d}$
be an
$R$-valued
ultrametric space with
$Y$
closed,
$x\notin Y$
and
$\EmptySet\ne W\subseteq Y$.
For
$b\in Y$
put
$d_x(b)=d(x,b)$.
Put
$\PointHeight{Y}=\inf_{b\in Y}d_x(b)$
and
$\PointHeight{W}=\inf_{c\in W}d_x(c)$.
Let
$q$
be an
$R$-valued
ultrametric on
$Y$
satisfying
$q\restr W^2\le d\restr W^2$.
We do not require
$q$
to induce the topology of
$Y$.
For
$D\in\set{Y,W}$
and
$a\in Y$
put
\[
 \PointSup{D}(q,a)=\sup\bigl(\set{q(z,a)\mid z\in D,\ q(z,a)>d_x(z)}\cup\set{0}\bigr).
\]
We take the supremum in
$[0,\infty]$.
Put
$\widehat q\restr Y^2=q$
and
$\widehat q(x,x)=0$
and for
$a\in Y$
define
\begin{equation}\label{eq:ultra-one-point-profile}
 \widehat q(x,a)=\widehat q(a,x)=\NewPointDistance{q}(a)
 =\PointHeight{Y}\vee\bigl(\PointHeight{W}\wedge \PointSup{Y}(q,a)\bigr)\vee \PointSup{W}(q,a).
\end{equation}
Then
$\widehat q$
extends
$q$
to an
$R$-valued
ultrametric on
$Y\cup\set{x}$.
For
$\AnchorRestriction_Y=d\restr Y^2$
we have
$\widehat{\AnchorRestriction_Y}=d$.
For each
$c\in W$
we have
$\widehat q(x,c)\le d_x(c)$.
The map
$q\mapsto\widehat q$
preserves binary maxima.
Moreover,
for any two inputs
$q,s$
and any
$t\ge0$,
if
$q\le s\vee t$,
then
$\widehat q\le\widehat s\vee t$.
\end{lemma}
\begin{proof}
Since
$Y$
is closed,
we have
$0<\PointHeight{Y}\le\PointHeight{W}$.
Fix
$a\in Y$
and
$c_0\in W$.
For each
$c\in W$
we have
$q(c,c_0)\le d(c,c_0)$
and hence
\[
 q(c,a)\le q(c,c_0)\vee q(c_0,a)\le d_x(c)\vee d_x(c_0)\vee q(c_0,a).
\]
Thus the supremum
$\PointSup{W}(q,a)$
formed from the terms satisfying
$q(c,a)>d_x(c)$
is at most
$d_x(c_0)\vee q(c_0,a)$.
Even if
$\PointSup{Y}(q,a)=\infty$,
we have
$\PointHeight{W}\wedge\PointSup{Y}(q,a)=\PointHeight{W}<\infty$.
Since
$R$
is closed,
all finite suprema and infima in the definition belong to
$R$
and hence
$\NewPointDistance{q}(a)\in R\setminus\set{0}$.

We prove the strong triangle inequality for triples containing
$x$.
Let
$a,b\in Y$
and
$D\in\set{Y,W}$.
Take
$z\in D$
such that
$q(z,a)>d_x(z)$.
If
$q(z,a)>q(a,b)$,
then the strong triangle inequality for
$q$
implies
$q(z,b)=q(z,a)>d_x(z)$
and hence
$q(z,a)\le\PointSup{D}(q,b)$.
Thus
\[
 \PointSup{D}(q,a)\le q(a,b)\vee\PointSup{D}(q,b),\qquad
 \NewPointDistance{q}(a)\le q(a,b)\vee\NewPointDistance{q}(b).
\]
Interchanging
$a,b$
yields
$\NewPointDistance{q}(b)\le q(a,b)\vee\NewPointDistance{q}(a)$.

It remains to prove
$q(a,b)\le\NewPointDistance{q}(a)\vee\NewPointDistance{q}(b)$.
Put
$t=q(a,b)$.
If
$t\le\PointHeight{Y}$,
then
$\PointHeight{Y}\le\NewPointDistance{q}(a)$
in \eqref{eq:ultra-one-point-profile} yields
$t\le\NewPointDistance{q}(a)$.
If
$\PointHeight{Y}<t\le\PointHeight{W}$,
choose
$z\in Y$
such that
$d_x(z)<t$.
Since
$q(z,a)\vee q(z,b)\ge t$,
we have
\[
 \PointHeight{W}\wedge\bigl(\PointSup{Y}(q,a)\vee\PointSup{Y}(q,b)\bigr)\ge t.
\]
If
$t>\PointHeight{W}$,
choose
$z\in W$
such that
$d_x(z)<t$.
Then
$\PointSup{W}(q,a)\vee\PointSup{W}(q,b)\ge t$.
In each case \eqref{eq:ultra-one-point-profile} implies the required inequality.

For
$c,z\in W$
we have
$q(z,c)\le d_x(z)\vee d_x(c)$.
Thus
$\PointSup{W}(q,c)\le d_x(c)$
and hence
$\NewPointDistance{q}(c)\le d_x(c)$.
Next,
for
$a,z\in Y$
we have
$d(z,a)\le d_x(z)\vee d_x(a)$,
so
\[
 \PointSup{W}(\AnchorRestriction_Y,a)\le\PointSup{Y}(\AnchorRestriction_Y,a)\le d_x(a).
\]
Since also
$\PointHeight{Y}\le d_x(a)$,
we have
$\NewPointDistance{\AnchorRestriction_Y}(a)\le d_x(a)$.
If
$d_x(a)>\PointHeight{Y}$,
take
$z\in Y$
such that
$d_x(z)<d_x(a)$.
Then
$\NewPointDistance{\AnchorRestriction_Y}(z)\le d_x(z)<d(z,a)=d_x(a)$,
so the strong triangle inequality for
$\widehat{\AnchorRestriction_Y}$
implies
$\NewPointDistance{\AnchorRestriction_Y}(a)=d_x(a)$.
Equality also holds when
$d_x(a)=\PointHeight{Y}$.

For each
$z\in Y$
and
$v\ge0$,
if
$v>d_x(z)$,
put
$\ThresholdMap{z}(v)=v$,
and if
$v\le d_x(z)$,
put
$\ThresholdMap{z}(v)=0$.
For each
$z\in Y$
the function
$\ThresholdMap{z}$
is monotone and preserves binary maxima.
Let
$q,s$
be two inputs,
let
$t\ge0$
and fix
$D\in\set{Y,W}$
and
$a\in Y$.
Since
$\PointSup{D}(q,a)=\sup_{z\in D}\ThresholdMap{z}(q(z,a))$,
we have
$\PointSup{D}(q\vee s,a)=\PointSup{D}(q,a)\vee\PointSup{D}(s,a)$.
If
$q\le s\vee t$,
then
$\ThresholdMap{z}(t)\le t$
implies
$\PointSup{D}(q,a)\le\PointSup{D}(s,a)\vee t$.
In \eqref{eq:ultra-one-point-profile},
taking the minimum with
$\PointHeight{W}$
and then the maximum of the terms yields
$\NewPointDistance{q\vee s}(a)=\NewPointDistance{q}(a)\vee\NewPointDistance{s}(a)$
and,
whenever
$q\le s\vee t$,
the inequality
$\NewPointDistance{q}(a)\le\NewPointDistance{s}(a)\vee t$.
\end{proof}

\begin{lemma}\label{lem:ultra-simultaneous}
Let
$\MetricSpace{X}{d}$
and
$A$
be as in \NamedRef{Proposition}{prop:ultra-closed-max} and put
$\AnchorRestriction=d\restr A^2$
and
$\DistToA(x)=\dist_d(x,A)$.
For
$x\notin A$
let
$\ExteriorBall{x}=\yoopenball{x}{\DistToA(x)}{d}$
and put
$\ExteriorBalls=\set{\ExteriorBall{x}\mid x\in X\setminus A}$.
Then we can choose a point
$a_x\in A$
for each
$x\in X$
and assign to each
$q\in\UMet{A}{R}$
an
$R$-valued
pseudo-ultrametric extension
$\MaxExt(q)$
with the following properties.
\begin{conditions}{U}
\item\label{item:ultra-representatives} For
$x\in A$
we have
$a_x=x$.
For
$x\notin A$
the point
$a_x$
depends only on the ball
$\ExteriorBall{x}$
and satisfies
$d(x,a_x)<2\DistToA(x)$.
\item\label{item:ultra-control} We have
$\MaxExt(\AnchorRestriction)=d$
and for all
$q\in\UMet{A}{R}$
we have
$\UltraCollapse\le\MaxExt(q)$.
For every
$q\in\UMet{A}{R}$
and
$x\in X$
we have
$\MaxExt(q)(x,a_x)\le d(x,a_x)$.
For every
$B\in\ExteriorBalls$
we have
$\MaxExt(q)\restr B^2\le d\restr B^2$.
\item\label{item:ultra-max} For all
$q,s\in\UMet{A}{R}$
we have
$\MaxExt(q\vee s)=\MaxExt(q)\vee \MaxExt(s)$.
Moreover,
for every
$t\ge0$,
if
$q\le s\vee t$,
then
$\MaxExt(q)\le \MaxExt(s)\vee t$.
\end{conditions}
\end{lemma}
\begin{proof}
Fix
$x\in X\setminus A$.
If
$y\in\ExteriorBall{x}$,
then for all
$a\in A$
we have
$d(x,y)<\DistToA(x)\le d(x,a)$
and hence
$d(y,a)=d(x,a)$.
Thus
$\DistToA(y)=\DistToA(x)$
and
$\ExteriorBall{y}=\ExteriorBall{x}$.
Consequently,
$\ExteriorBalls$
partitions
$X\setminus A$.
For each
$B\in\ExteriorBalls$
take a representative
$z_B$
and choose
$c_B\in A$
such that
$d(z_B,c_B)<2\DistToA(z_B)$.
Putting
$a_x=c_B$
for
$x\in B$
and
$a_x=x$
for
$x\in A$,
we obtain \ref{item:ultra-representatives}.

Fix a well-ordering of
$\ExteriorBalls$
of order type
$\kappa$.
For every
$q\in\UMet{A}{R}$
we adjoin the representatives in this fixed order.
Put
$Y_0=A$
and
$q^{(0)}=q$.
Let
$\xi<\kappa$
and let
$z_B$
be the next point to be adjoined.
Since
$A\subseteq Y_\xi$
and
$Y_\xi\cap B=\EmptySet$,
we have
$\dist_d(z_B,Y_\xi)=\DistToA(z_B)>0$.
Hence
$Y_\xi$
is closed in
$Y_\xi\cup\set{z_B}$.
Put
$W=\set{c_B}$.
On
$W^2$
both
$q^{(\xi)}$
and
$d$
vanish.
Thus we can apply \NamedRef{Lemma}{lem:ultra-one-point} with
$Y=Y_\xi$
and
$x=z_B$
to define
\[
 Y_{\xi+1}=Y_\xi\cup\set{z_B},\qquad
 q^{(\xi+1)}=\widehat{q^{(\xi)}}.
\]
For a nonzero limit ordinal
$\lambda\le\kappa$
put
\[
 Y_\lambda=\bigcup_{\xi<\lambda}Y_\xi,\qquad
 q^{(\lambda)}=\bigcup_{\xi<\lambda}q^{(\xi)}.
\]
If
$\xi<\nu<\lambda$,
then
$q^{(\nu)}\restr Y_\xi^2=q^{(\xi)}$.
Thus the union defines a function on
$Y_\lambda^2$.
Any three points belong to some
$Y_\xi$,
so
$q^{(\lambda)}$
satisfies the strong triangle inequality.
Put
$Z=Y_\kappa=A\cup\set{z_B\mid B\in\ExteriorBalls}$
and
$q_Z=q^{(\kappa)}$.
At each successor stage \NamedRef{Lemma}{lem:ultra-one-point} shows that the extension fixes the restriction of the anchor and preserves binary maxima and the threshold inequality.
At a limit stage each pair of points already belongs to a common earlier stage,
so all three assertions pass to the union.
Thus for all
$q,s\in\UMet{A}{R}$
and
$t\ge0$
we have
\[
 \AnchorRestriction_Z=d\restr Z^2,\qquad
 (q\vee s)_Z=q_Z\vee s_Z,\qquad
 q\le s\vee t\ \Longrightarrow\ q_Z\le s_Z\vee t.
\]
For each
$B\in\ExteriorBalls$
the estimate at the stage where we adjoined
$z_B$
also implies
$q_Z(z_B,c_B)\le d(z_B,c_B)$.

Define
$\Retraction_Z\colon X\to Z$
to be the identity on
$A$
and constant on each
$B\in\ExteriorBalls$
with value
$z_B$.
Using
$\UltraCollapse$
of \eqref{eq:ultra-collapse},
for each
$q\in\UMet{A}{R}$
and
$x,y\in X$
put
\begin{equation}\label{eq:ultra-max-pullback}
 \MaxExt(q)(x,y)=q_Z(\Retraction_Z(x),\Retraction_Z(y))\vee \UltraCollapse(x,y).
\end{equation}
Since
$R$
is closed,
we have for each
$x\in X$
$\DistToA(x)\in R$.
By \NamedRef{Lemma}{lem:ultra-collapse},
the function
$\UltraCollapse$
is an
$R$-valued
pseudo-ultrametric vanishing on
$A^2$.
Thus
$\MaxExt(q)$
extends
$q$
and is an
$R$-valued
pseudo-ultrametric.

We verify \ref{item:ultra-control}.
For any
$B\in\ExteriorBalls$,
if
$x,y\in B$,
then
$\Retraction_Z(x)=\Retraction_Z(y)$
and
$\UltraCollapse(x,y)=d(x,y)$,
so
$\MaxExt(q)(x,y)=d(x,y)$.

Next assume that no ball in
$\ExteriorBalls$
contains both of the distinct points
$x,y$.
For each
$u\in\set{x,y}\setminus A$
we have
$d(u,\Retraction_Z(u))<\DistToA(u)\le d(x,y)$,
and for
$u\in A$
we have
$\Retraction_Z(u)=u$.
The strong triangle inequality implies
$d(\Retraction_Z(x),\Retraction_Z(y))=d(x,y)$.
Thus
$\AnchorRestriction_Z=d\restr Z^2$
and
$\UltraCollapse\le d$
yield
$\MaxExt(\AnchorRestriction)=d$.
Moreover,
for
$B\in\ExteriorBalls$
and
$x\in B$
we have
\[
 \MaxExt(q)(x,a_x)=q_Z(z_B,c_B)\vee\DistToA(x)
 \le d(z_B,c_B)=d(x,a_x).
\]
For
$x\in A$
we have
$\MaxExt(q)(x,a_x)=0$.
Finally,
in \eqref{eq:ultra-max-pullback} both
$\Retraction_Z$
and
$\UltraCollapse$
are independent of the input.
Thus preservation of binary maxima and the threshold inequality by
$q\mapsto q_Z$
implies preservation by
$\MaxExt$.
This proves \ref{item:ultra-max}.
\end{proof}

\subsection{Proof of Proposition~\ref*{prop:ultra-closed-max} (preservation of finite maxima)}\label{subsec:proof-closed-max}
To prove that
$\MaxExt(q)$
constructed in \NamedRef{Lemma}{lem:ultra-simultaneous} induces the topology of
$X$,
we reduce the question to convergence of sequences in
$A$.
\begin{proof}[Proof of \NamedRef{Proposition}{prop:ultra-closed-max}]
If
$\MetricSpace{X}{d}$
is proper,
then by \NamedRef{Lemma}{lem:proper-nearest}, \NamedRef{Theorem}{thm:ultra-anchor}, and \NamedRef{Propositions}{prop:ultra-preservation} and \ref{prop:ultra-proper} we may take
$\MaxExt=\NearestExt$.
This proves the proposition in the proper case.
In the remaining case take
$\MaxExt$
of \NamedRef{Lemma}{lem:ultra-simultaneous}.
Fix
$q\in\UMet{A}{R}$.
We have
$\MaxExt(q)\restr A^2=q$.
Any two distinct points at least one of which lies outside
$A$
are separated by
$\UltraCollapse\le\MaxExt(q)$
and \NamedRef{Lemma}{lem:ultra-collapse}.
Thus
$\MaxExt(q)$
is an ultrametric.
By \ref{item:ultra-control} we have
$\MaxExt(\AnchorRestriction)=d$.
By \ref{item:ultra-max} the operator
$\MaxExt$
preserves finite maxima and is monotone.
Moreover,
$\MaxExt$
preserves admissible thresholds,
and every admissible threshold for the outputs is admissible for the inputs by restriction to
$A^2$.
Thus
$\MaxExt$
is isometric.

To prove compatibility,
for
$x,y\in X$
put
$\ComparisonMetric{q}(x,y)=q(a_x,a_y)\vee\UltraCollapse(x,y)$.
We first prove that for all
$x,y\in X$
\begin{equation}\label{eq:ultra-comparison}
 \tfrac12\ComparisonMetric{q}(x,y)\le\MaxExt(q)(x,y)\le2\ComparisonMetric{q}(x,y).
\end{equation}
If
$x,y$
belong to a single ball
$B\in\ExteriorBalls$,
then
$a_x=a_y$
and
$\MaxExt(q)(x,y)=\UltraCollapse(x,y)=d(x,y)$.
If no ball in
$\ExteriorBalls$
contains both
$x,y$,
then
$\UltraCollapse(x,y)=\DistToA(x)\vee\DistToA(y)$.
By \ref{item:ultra-representatives} and \ref{item:ultra-control},
both
$\MaxExt(q)(x,a_x)$
and
$\MaxExt(q)(y,a_y)$
are at most
$2\UltraCollapse(x,y)$.
Applying the strong triangle inequality to
$x,a_x,a_y,y$,
we obtain
\[
 \begin{aligned}
 \MaxExt(q)(x,y)&\le 2\UltraCollapse(x,y)\vee q(a_x,a_y),\\
 q(a_x,a_y)&\le 2\UltraCollapse(x,y)\vee\MaxExt(q)(x,y)
 \end{aligned}.
\]
Since
$\UltraCollapse\le\MaxExt(q)$,
we obtain \eqref{eq:ultra-comparison}.

Let
$y\in X$.
By \eqref{eq:ultra-comparison},
a sequence
$\set{x_n}_{n\in\Nzero}$
converges with respect to
$\MaxExt(q)$
to
$y$
if and only if
$\UltraCollapse(x_n,y)\to0$
and
$q(a_{x_n},a_y)\to0$.
Since both
$q$
and
$\AnchorRestriction$
induce the topology of
$A$,
the condition
$q(a_{x_n},a_y)\to0$
is equivalent to
$\AnchorRestriction(a_{x_n},a_y)\to0$.
Applying \eqref{eq:ultra-comparison} also to
$\AnchorRestriction$,
we see that
$\MaxExt(q)$
and
$\MaxExt(\AnchorRestriction)=d$
have the same convergent sequences with the same limits.
Thus
$\MaxExt(q)$
induces the topology of
$X$.

Finally assume that
$d,q$
are complete and take a Cauchy sequence
$\set{x_n}_{n\in\Nzero}$
with respect to
$\MaxExt(q)$.
By the left inequality of \eqref{eq:ultra-comparison} the sequence
$\set{a_{x_n}}_{n\in\Nzero}$
is Cauchy in
$\MetricSpace{A}{q}$.
Hence for some
$a\in A$
we have
$q(a_{x_n},a)\to0$.
Since
$q$
is compatible,
$\AnchorRestriction(a_{x_n},a)\to0$.
Thus
$\set{a_{x_n}}_{n\in\Nzero}$
is also Cauchy with respect to
$\AnchorRestriction$.
By
$\UltraCollapse\le\MaxExt(q)$
and the right inequality of \eqref{eq:ultra-comparison},
as
$i,j\to\infty$
we have
\[
 d(x_i,x_j)\le 2\ComparisonMetric{\AnchorRestriction}(x_i,x_j)
 =2\bigl(\AnchorRestriction(a_{x_i},a_{x_j})\vee\UltraCollapse(x_i,x_j)\bigr)\longrightarrow0.
\]
By completeness of
$\MetricSpace{X}{d}$
the sequence
$\set{x_n}_{n\in\Nzero}$
converges to some point of
$X$.
By compatibility it converges with respect to
$\MaxExt(q)$
as well.
\end{proof}


\begin{thebibliography}{99}
\small
\raggedright
\setlength{\itemsep}{.15\baselineskip}

\bibitem{BanakhRegular}
T.~Banakh.
\textit{On regular operators extending (pseudo)metrics}.
2025.
arXiv: \href{https://arxiv.org/abs/2511.20374v1}{\nolinkurl{2511.20374v1}} [\texttt{math.FA}].

\bibitem{BanakhBessaga}
T.~Banakh and C.~Bessaga.
\textit{On linear operators extending [pseudo]metrics}.
Bulletin of the Polish Academy of Sciences. Mathematics~48.1 (2000), pp.~35--49.
Numbered results are cited from the arXiv author manuscript.
arXiv: \href{https://arxiv.org/abs/1202.1381v1}{\nolinkurl{1202.1381v1}} [\texttt{math.GN}].

\bibitem{BassoExplicit}
G.~Basso.
\textit{Lipschitz extension theorems with explicit constants}.
Analysis and Geometry in Metric Spaces~12.1, 20240010 (2024).
\textsc{doi}: \href{https://doi.org/10.1515/agms-2024-0010}{\nolinkurl{10.1515/agms-2024-0010}}.
arXiv: \href{https://arxiv.org/abs/2310.13554v3}{\nolinkurl{2310.13554v3}} [\texttt{math.MG}].

\bibitem{BessagaPseudometrics}
C.~Bessaga.
\textit{On linear operators and functors extending pseudometrics}.
Fundamenta Mathematicae~142.2 (1993), pp.~101--122.
\textsc{doi}: \href{https://doi.org/10.4064/fm-142-2-101-122}{\nolinkurl{10.4064/fm-142-2-101-122}}.

\bibitem{DugundjiTietze}
J.~Dugundji.
\textit{An extension of {Tietze}'s theorem}.
Pacific Journal of Mathematics~1.3 (1951), pp.~353--367.
\textsc{doi}: \href{https://doi.org/10.2140/pjm.1951.1.353}{\nolinkurl{10.2140/pjm.1951.1.353}}.

\bibitem{GibbsSuProbabilityMetrics}
A.~L.~Gibbs and F.~E.~Su.
\textit{On Choosing and Bounding Probability Metrics}.
International Statistical Review~70.3 (2002), pp.~419--435.
\textsc{doi}: \href{https://doi.org/10.1111/j.1751-5823.2002.tb00178.x}{\nolinkurl{10.1111/j.1751-5823.2002.tb00178.x}}.

\bibitem{GutevLipschitz}
V.~Gutev.
\textit{Lipschitz extensions and approximations}.
Journal of Mathematical Analysis and Applications~491.1, 124242 (2020).
\textsc{doi}: \href{https://doi.org/10.1016/j.jmaa.2020.124242}{\nolinkurl{10.1016/j.jmaa.2020.124242}}.
arXiv: \href{https://arxiv.org/abs/2002.07205v1}{\nolinkurl{2002.07205v1}} [\texttt{math.GN}].

\bibitem{HausdorffMetricExtension1930}
F.~Hausdorff.
\textit{Erweiterung einer Hom{\"o}omorphie}.
Fundamenta Mathematicae~16 (1930), pp.~353--360.
\textsc{doi}: \href{https://doi.org/10.4064/fm-16-1-353-360}{\nolinkurl{10.4064/fm-16-1-353-360}}.

\bibitem{IshikiUltrametricInterpolation}
Y.~Ishiki.
\textit{An embedding, an extension, and an interpolation of ultrametrics}.
p-Adic Numbers, Ultrametric Analysis and Applications~13 (2021), pp.~117--147.
\textsc{doi}: \href{https://doi.org/10.1134/S2070046621020023}{\nolinkurl{10.1134/S2070046621020023}}.
arXiv: \href{https://arxiv.org/abs/2008.10209v2}{\nolinkurl{2008.10209v2}}.

\bibitem{IshikiFactorization}
Y.~Ishiki.
\textit{A factorization of metric spaces}.
Colloquium Mathematicum~174.1 (2023), pp.~101--119.
\textsc{doi}: \href{https://doi.org/10.4064/cm9066-6-2023}{\nolinkurl{10.4064/cm9066-6-2023}}.
arXiv: \href{https://arxiv.org/abs/2212.13409v3}{\nolinkurl{2212.13409v3}}.

\bibitem{IshikiExtendingProper}
Y.~Ishiki.
\textit{Extending proper metrics}.
Topology and its Applications~325, 108387 (2023).
\textsc{doi}: \href{https://doi.org/10.1016/j.topol.2022.108387}{\nolinkurl{10.1016/j.topol.2022.108387}}.
arXiv: \href{https://arxiv.org/abs/2207.12905v4}{\nolinkurl{2207.12905v4}} [\texttt{math.MG}].

\bibitem{IshikiHighPower}
Y.~Ishiki.
\textit{Simultaneous extensions of metrics and ultrametrics of high power}.
Topology and its Applications~336, 108624 (2023).
\textsc{doi}: \href{https://doi.org/10.1016/j.topol.2023.108624}{\nolinkurl{10.1016/j.topol.2023.108624}}.
arXiv: \href{https://arxiv.org/abs/2206.10778v6}{\nolinkurl{2206.10778v6}}.

\bibitem{IshikiIsometricExtensor}
Y.~Ishiki.
\textit{An isometric extensor of metrics}.
2024.
arXiv: \href{https://arxiv.org/abs/2407.03030v4}{\nolinkurl{2407.03030v4}} [\texttt{math.MG}].

\bibitem{IshikiBaire}
Y.~Ishiki.
\textit{Spaces of metrics are {Baire}}.
Topology and its Applications~369, 109408 (2025).
\textsc{doi}: \href{https://doi.org/10.1016/j.topol.2025.109408}{\nolinkurl{10.1016/j.topol.2025.109408}}.
arXiv: \href{https://arxiv.org/abs/2402.04565v3}{\nolinkurl{2402.04565v3}} [\texttt{math.MG}].

\bibitem{IshikiMetricInterpolation}
Y.~Ishiki.
\textit{An interpolation of metrics and spaces of metrics}.
Topology and its Applications~388, 109856 (2026).
Numbered results are cited from version 3.
\textsc{doi}: \href{https://doi.org/10.1016/j.topol.2026.109856}{\nolinkurl{10.1016/j.topol.2026.109856}}.
arXiv: \href{https://arxiv.org/abs/2003.13227v3}{\nolinkurl{2003.13227v3}} [\texttt{math.MG}].

\bibitem{IshikiUdaBorel}
Y.~Ishiki and T.~Uda.
\textit{Borelness of moduli spaces of metrics implies separability}.
2026.
arXiv: \href{https://arxiv.org/abs/2608.19618v2}{\nolinkurl{2608.19618v2}}.

\bibitem{KoshinoMetricTopologies}
K.~Koshino.
\textit{Recognizing the topologies of spaces of metrics with the topology of uniform convergence}.
Bulletin of the Polish Academy of Sciences. Mathematics~70.2 (2022), pp.~165--171.
\textsc{doi}: \href{https://doi.org/10.4064/ba220523-18-4}{\nolinkurl{10.4064/ba220523-18-4}}.

\bibitem{LangSchlichenmaier}
U.~Lang and T.~Schlichenmaier.
\textit{{Nagata} dimension, quasisymmetric embeddings, and {Lipschitz} extensions}.
2004.
Numbered results are cited from version 1.
arXiv: \href{https://arxiv.org/abs/math/0410048v1}{\nolinkurl{math/0410048v1}} [\texttt{math.MG}].

\bibitem{MazurConvexHull}
S.~Mazur.
\textit{Über die kleinste konvexe Menge, die eine gegebene kompakte Menge enthält}.
Studia Mathematica~2 (1930), pp.~7--9.
\textsc{doi}: \href{https://doi.org/10.4064/sm-2-1-7-9}{\nolinkurl{10.4064/sm-2-1-7-9}}.

\bibitem{McShane1934}
E.~J.~McShane.
\textit{Extension of range of functions}.
Bulletin of the American Mathematical Society~40 (1934), pp.~837--842.
\textsc{doi}: \href{https://doi.org/10.1090/S0002-9904-1934-05978-0}{\nolinkurl{10.1090/S0002-9904-1934-05978-0}}.

\bibitem{TymchatynZarichnyiPartial}
E.~D.~Tymchatyn and M.~Zarichnyi.
\textit{On simultaneous linear extensions of partial (pseudo)metrics}.
Proceedings of the American Mathematical Society~132.9 (2004), pp.~2799--2807.
\textsc{doi}: \href{https://doi.org/10.1090/S0002-9939-04-07413-1}{\nolinkurl{10.1090/S0002-9939-04-07413-1}}.
arXiv: \href{https://arxiv.org/abs/math/0211215v2}{\nolinkurl{math/0211215v2}} [\texttt{math.GN}].

\bibitem{VillaniTransport}
C.~Villani.
\textit{Optimal Transport: Old and New}.
Grundlehren der mathematischen Wissenschaften~338.
Berlin: Springer, 2009.
\textsc{doi}: \href{https://doi.org/10.1007/978-3-540-71050-9}{\nolinkurl{10.1007/978-3-540-71050-9}}.

\bibitem{WilliamsonJanos}
R.~Williamson and L.~Janos.
\textit{Constructing metrics with the {Heine}--{Borel} property}.
Proceedings of the American Mathematical Society~100.3 (1987), pp.~567--573.
\textsc{doi}: \href{https://doi.org/10.1090/S0002-9939-1987-0891165-X}{\nolinkurl{10.1090/S0002-9939-1987-0891165-X}}.
\end{thebibliography}
\end{document}